\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[expansion=false]{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
 pdftitle={Classical infinite divisibility, self-decomposability and bell-shape of free stable laws},
 pdfsubject={ID, extended GGC, SD and selected bell-shape results},
 pdfkeywords={free stable distribution, infinite divisibility, self-decomposability, generalized gamma convolution, bell-shape}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ID}{\mathrm{ID}}
\newcommand{\SD}{\mathrm{SD}}
\newcommand{\GGC}{\mathrm{GGC}}

\newcommand{\astID}{\alpha_{\mathrm{ID}}}
\newcommand{\astSD}{\alpha_{\mathrm{SD}}}
\newcommand{\Law}{\mathcal L}

\DeclareMathOperator{\Arg}{Arg}
\title[Classical properties of free stable laws]{Classical infinite divisibility, self-decomposability\newline
and bell-shape of free stable laws}
\author{Min Wang}
\thanks{School of Mathematics and Statistics, Wuhan University of Technology, Wuhan, 430063, China.
Email: \texttt{minwangmath@whut.edu.cn}.}
\date{}
\begin{document}
\begin{abstract}
We determine the classical infinite divisibility, self-decomposability
and extended Thorin regions of the strictly free stable family.
Above index one, infinite divisibility and self-decomposability hold
on two extremal skewness intervals, with distinct maximal indices
$\alpha_{\mathrm{ID}}=1.5240739610\ldots$ and
$\alpha_{\mathrm{SD}}=1.4283571142\ldots$.
Below one, every law is self-decomposable, whereas the Thorin region
is a central interval; the optimal uniform bound is $4/5$.
We characterize the boundaries by global contact conditions and
derive their different asymptotic scales at index one.
A common phase representation also gives an exact bell-shape test,
strictly bell-shaped examples outside the Thorin class, and an unbounded
number of skewness components near one. The exceptional free one-stable
family admits an explicit integer criterion.
The proofs combine analytic estimates with finite interval certificates.
The bell-shape results do not constitute a full parameter classification.
\end{abstract}
\maketitle
\section{Introduction and main results}\label{sec:introduction}

Free stability does not imply stability under classical convolution.
This distinction leads to a natural question: which free stable laws
are classically infinitely divisible, self-decomposable, or generalized
gamma convolutions? We answer these three questions and study the
related bell-shape problem.

Bercovici and Pata established the role of free stable laws in free
limit theory, with their density geometry and duality developed in
Biane's appendix \cite{BP}. Explicit Mellin and characteristic
transforms were obtained by Hasebe and Kuznetsov
\cite[Theorems 1--3]{HK}. Hasebe, Simon and Wang proved classical
infinite divisibility for indices at most one, excluded symmetric
laws above one, and proved the extended Thorin property for indices
at most $3/4$ \cite[Theorems 1 and 2]{HSWjournal}.
They conjectured the optimal Thorin bound $4/5$ and discussed the
possible exclusion of all indices above one from classical infinite
divisibility. We prove the former and disprove the latter. In fact,
Proposition~\ref{idanchor} gives an analytic ID region above one
before any finite certificate is used.

\subsection{Normalization and terminology}

Write $G_\mu(z)=\int_\R(z-x)^{-1}\mu(\dd x)$ and
$F_\mu=1/G_\mu$. The Voiculescu transform is
$\phi_\mu(z)=F_\mu^{-1}(z)-z$, initially on a suitable domain near
infinity in the upper half-plane. We use the normalization in
\cite[Introduction]{HSW}: $X_{\alpha,\rho}$ has transform
\begin{equation}\label{eq:voiculescu}
 \phi_{\alpha,\rho}(z)=-e^{i\pi\alpha\rho}z^{1-\alpha},
 \qquad \Ima z>0,
\end{equation}
with admissible parameters
\begin{equation}\label{eq:admissible}
 \mathcal A=\{0<\alpha\le1,\ 0\le\rho\le1\}
 \cup\{1<\alpha\le2,\ 1-1/\alpha\le\rho\le1/\alpha\}.
\end{equation}
Reflection replaces $\rho$ by $1-\rho$. All these laws are freely
infinitely divisible. Throughout the paper, however, ID and SD refer
to \emph{classical additive convolution}, denoted by $*$.

\begin{definition}[Classical convolution classes]\label{def:classes}
A probability law $\mu$ is infinitely divisible (ID) if, for every
$n\ge1$, it can be written as $\mu=\mu_n^{*n}$ for a probability
law $\mu_n$. It is self-decomposable (SD) if for every $c\in(0,1)$
there is a probability law $\mu_c$ such that
$\mu=D_c\mu*\mu_c$, where $D_c\mu$ is the law of $cX$ when
$X$ has law $\mu$; see \cite[Sections 7 and 15]{SatoBook}.
An ID law belongs to the extended Thorin class, abbreviated GGC,
when its L\'evy measure has the form
\begin{equation}\label{eq:levy-kernels}
 \nu(\dd x)=\frac{k_+(x)}x\mathbf1_{\{x>0\}}\dd x
       +\frac{k_-(-x)}{|x|}\mathbf1_{\{x<0\}}\dd x
\end{equation}
with completely monotone kernels $k_+,k_-$ on $(0,\infty)$.
Here complete monotonicity means
$(-1)^nf^{(n)}(x)\ge0$ for every $n\ge0$ and $x>0$.
We allow translations and Gaussian factors, as in
\cite[Chapter 7, (7.1.5)]{Bondesson}.
\end{definition}

For an ID law with the representation \eqref{eq:levy-kernels},
the SD criterion is that both kernels are nonnegative and
nonincreasing \cite[Theorem 15.10]{SatoBook}.
Thus GGC implies SD, and SD implies ID. The GGC notation here
includes two-sided laws; point masses satisfy all three properties.

\subsection{The three classification theorems}

The ID and SD regions above one consist of intervals adjoining the
two extremal skewnesses. Their inner boundaries are different, as
are their maximal indices. Below one, the GGC region is instead
central. The following theorems give exact implicit classifications;
Section~\ref{sec:classification} defines their boundaries through
explicit analytic transforms.
\begin{theorem}[Classical infinite divisibility]\label{thm:mainID}
There is a unique maximal ID index $\astID$, with
\begin{equation}\label{eq:mainIDcutoff}
 1.52407396102878875153<\astID<1.52407396102878875155.
\end{equation}
Every admissible $X_{\alpha,\rho}$ with $\alpha\le1$ is ID.
For $1<\alpha\le\astID$, ID holds exactly when
\begin{equation}\label{eq:mainIDregion}
 \rho\in[1-1/\alpha,1-r(\alpha)]\cup[r(\alpha),1/\alpha].
\end{equation}
Here $r$ is continuous, $1/2<r(\alpha)<1/\alpha$ below the cutoff,
$r(\astID)=1/\astID$, and $r(\alpha)\to1/2$ as $\alpha\downarrow1$.
There are no ID laws for $\alpha>\astID$.
The curve $r$ has the global first-contact description
\eqref{eq:main-contact-ID}; it is computable to arbitrary positive
rational accuracy at every computable $\alpha\in(1,\astID)$.
\end{theorem}

\begin{theorem}[Extended generalized gamma convolutions]\label{thm:mainGGC}
Every admissible skewness is GGC for $0<\alpha\le4/5$ and for
$\alpha=1$. No admissible law with $\alpha>1$ is GGC.
For $4/5<\alpha<1$, the exact GGC section is
\begin{equation}\label{eq:mainGGCregion}
                    [g(\alpha),1-g(\alpha)].
\end{equation}
The function $g$ is continuous on $(0,1]$, on setting $g=0$ for
$\alpha\le4/5$ and at $\alpha=1$, and is locally Lipschitz on
$(4/5,1)$. On that interval $0<g(\alpha)<1/2$.
Its global first-angular-contact description is
\eqref{eq:main-contact-GGC}, and $g(\alpha)$ is computable to
arbitrary positive rational accuracy for every computable such $\alpha$.
Thus $4/5$ is the optimal bound for GGC at \emph{all} skewnesses.
\end{theorem}

\begin{theorem}[Classical self-decomposability]\label{thm:mainSD}
Every admissible law with $0<\alpha\le1$ is SD. There is a unique
maximal SD index $\astSD$, satisfying
\begin{equation}\label{eq:mainSDcutoff}
             1.4283571142<\astSD<1.4283571143,
\end{equation}
such that the SD section for $1<\alpha\le\astSD$ is exactly
\begin{equation}\label{eq:mainSDregion}
 [1-1/\alpha,1-s(\alpha)]\cup[s(\alpha),1/\alpha].
\end{equation}
The function $s$ is continuous, computable at computable indices below
the cutoff, and satisfies
\[
 r(\alpha)<s(\alpha)<1/\alpha\quad(1<\alpha<\astSD),
 \qquad s(\astSD)=1/\astSD.
\]
It is the global first-contact curve of the derivative transform
$-z\mathcal F_\alpha'(z)$ defined in Section~\ref{sec:classification}.
No law with $\alpha>\astSD$ is SD. Near index one,
\begin{equation}\label{eq:mainSDasymptotic}
 s(1+\varepsilon)=\frac12+
 \sqrt{\frac{3\sqrt3}{4\pi}}\,\sqrt\varepsilon
 +o(\sqrt\varepsilon).
\end{equation}
\end{theorem}

\subsection{Bell-shape}

\begin{definition}[Bell-shape and whale-shape]\label{def:shape}
A smooth probability density on $\R$ is strictly bell-shaped (BS)
if it tends to zero at both infinities and its $n$th derivative has
exactly $n$ changes of sign for every $n\ge0$.
A probability law is weakly bell-shaped if convolution with every
nondegenerate Gaussian has a strictly bell-shaped density.
These are the conventions of \cite[Introduction]{KS}; they do not
require all derivative zeros to be simple.
A density on a half-line is whale-shaped if it is smooth in the
interior, vanishes at both ends, and each derivative of positive
order has exactly one zero in the interior, as in
\cite[Introduction, definition preceding Theorem 4]{HSW}.
\end{definition}

Smooth weakly bell-shaped densities are strictly bell-shaped
\cite[Theorems 1.1 and 1.3]{KS}. Their transform characterization
replaces the derivative conditions by restrictions on crossings of
integer phase levels. It permits bell-shape even when the phase
itself is not monotone, and hence beyond the Thorin region.

\begin{theorem}[Selected bell-shape results]\label{thm:mainBS}
The following statements hold.
\begin{enumerate}
\item No admissible law with $\alpha>1$ is even weakly bell-shaped.
At $\alpha=1$, every interior-skewness density is a drifted Cauchy
density and is strictly bell-shaped.
\item For $0<\alpha<1$ and $0<\rho<1$, strict bell-shape is
equivalent to the two integer-level conditions in
\eqref{eq:mainBScriterion}. The GGC region satisfies these conditions,
but there are nonempty open sets of strictly bell-shaped laws outside
the GGC region.
\item For every fixed $0<\alpha<1$, the strictly bell-shaped
skewness set is a finite union of intervals, closed relative to $(0,1)$,
and possibly isolated points. It contains a central interval and
intervals next to both endpoints. The endpoint laws themselves are
whale-shaped and weakly bell-shaped, but are not strictly bell-shaped.
The number of components tends to infinity as $\alpha\uparrow1$.
\item Let $C$ be standard Cauchy and let $T$ be the exceptional free
one-stable law with Voiculescu transform $-\log z$. For $A>0$,
$B\ne0$, the law of $AC+BT$ is strictly bell-shaped if and only if
\begin{equation}\label{eq:integer-exceptional}
                         \frac{A}{\pi|B|}\in\N.
\end{equation}
For $A=0$, it is weakly bell-shaped and whale-shaped.
All these exceptional laws are SD, and they are GGC exactly when $B=0$.
\end{enumerate}
The full bell-shape parameter set is not determined by these statements.
\end{theorem}

The sums in the exceptional family can be realized with independent
classical summands: convolution by a Cauchy law agrees with free
convolution by that Cauchy law. The case $B=0$, $A>0$ is simply Cauchy;
$A=B=0$ is a point mass. It must be kept separate from the strictly
stable family $X_{1,\rho}$.

\subsection{Method of proof and organization}

Two analytic representations govern the classifications. Above one,
a signed L\'evy representation reduces ID to positivity of one kernel
and SD to positivity of its negative logarithmic derivative.
Below one, Cauchy subordination expresses the L\'evy densities through
a single analytic phase. GGC asks that this phase be nondecreasing;
bell-shape only restricts its integer-level crossings.
Section~\ref{sec:framework} gives the common criteria, and
Sections~\ref{sec:classification}--\ref{sec:bell} apply them to the
free stable family.

In each boundary problem, estimates at zero and infinity reduce
the remaining sign questions to compact domains. Finite interval
certificates then provide the required signs on whole parameter
boxes. This distinction is essential: a local double-root equation
does not identify a global boundary. Theorem~\ref{IDcrossover}
exhibits competing global ID contacts. Our boundary algorithms
give any prescribed positive error; they do not decide equality
to an arbitrary computable real input.

Section~\ref{sec:certificates} compares the boundary scales and records
the computational dependencies. Appendices~\ref{sec:technical}--\ref{app:asymptotics}
contain the longer estimates and the specifications needed to reproduce
the finite checks. All theorem statements include their boundary cases.
The remaining bell-shape questions are stated at the end of
Section~\ref{sec:certificates}.

We use $\N=\{1,2,\ldots\}$ and use $a$ interchangeably with $\alpha$
in proofs. Complex powers take their principal values unless a
continued boundary branch is specified. A computable real is one
for which rational approximations with any prescribed rational error
can be produced by an algorithm. All terminating decimals in
certificate inputs denote exact rational numbers.

\section{Analytic criteria}\label{sec:framework}

The proofs use two reductions: harmonic interpolation for signed
L\'evy kernels, and a phase representation for Cauchy subordination.
We state them separately to make clear which properties are used
above and below index one.

\subsection{A sector principle for signed L\'evy kernels}

\begin{lemma}[Sector interpolation]\label{lem:sector-framework}
Let $F$ be holomorphic in a neighborhood of a sector
$\theta_0\le\arg z\le\theta_1$, $z\ne0$, whose opening is $w$.
Suppose that, for some $p<\pi/w$, uniformly on that sector,
\[
       |F(z)|\le C(|z|^p+|z|^{-p}).
\]
If $\Rea F\ge0$ on its two boundary rays, then $\Rea F\ge0$
throughout the sector. Unless $\Rea F$ is identically zero, it is
strictly positive in the interior.
The same assertion holds with $F$ replaced by $-zF'(z)$ when the
growth assumption holds on a slightly larger sector.
\end{lemma}
\begin{proof}
Choose $p<q<\pi/w$ and write $\theta_m=(\theta_0+\theta_1)/2$.
The harmonic function
\[
 (r^q+r^{-q})\cos(q(\theta-\theta_m))
\]
is positive on the closed sector. Add $\epsilon$ times this function
to $\Rea F$. It dominates a possible negative value on both circular
edges of a sufficiently large truncated annular sector. The minimum
principle, followed by the radial limits and then $\epsilon\downarrow0$,
proves nonnegativity. The strong minimum principle gives strictness.
Cauchy's derivative bound on disks of radius proportional to $|z|$
gives the stated growth for $zF'(z)$ on the smaller sector.
\end{proof}

Suppose a family has a signed L\'evy representation, with nonnegative
Gaussian coefficient and
$\int_\R(1\wedge x^2)|\nu|(\dd x)<\infty$, whose only possibly
negative kernel is $K_\theta(x)=\Rea F(xe^{i\theta})$, while the other
kernel is completely monotone. Uniqueness of the signed L\'evy
representation makes ID equivalent to $K_\theta\ge0$. If
$K_\theta(x)\to0$ at infinity, then SD is equivalent to
\[
             -xK_\theta'(x)=\Rea[-zF'(z)]\ge0,
             \qquad z=xe^{i\theta}.
\]
Indeed nonincreasingness and the zero limit already force $K_\theta\ge0$.
Lemma~\ref{lem:sector-framework} therefore proves interval convexity
of both admissible ray sets whenever the intervening sectors satisfy
its hypotheses. This conclusion alone gives neither nonemptiness nor
inclusion of an extremal ray. Those are separate global requirements.

\subsection{A common phase for Cauchy subordination}

\begin{definition}[Complete Bernstein and Stieltjes functions]\label{def:CBF}
A complete Bernstein function is a nonnegative function on $(0,\infty)$
with a holomorphic continuation to $\C\setminus(-\infty,0]$ whose
imaginary part is nonnegative in the upper half-plane. We use the
equivalent analytic characterization in \cite[Theorem 6.2]{SSV}.
A Stieltjes function has a representation
\[
 G(z)=c+d/z+\int_{(0,\infty)}(z+t)^{-1}\sigma(\dd t),
 \qquad c,d\ge0,\quad \int_{(0,\infty)}(1+t)^{-1}\sigma(\dd t)<\infty,
\]
where $\sigma$ is positive; see \cite[Definition 2.1]{SSV}.
\end{definition}

Let $Y\ge0$ have Laplace transform $L(z)=e^{-\psi(z)}$, with
$\psi$ a complete Bernstein function and $\psi(0)=0$.
Assume also,
on every closed proper slit sector,
\begin{equation}\label{eq:framework-origin}
             \psi(z)=O(|z|^\gamma)\quad(z\to0)
\end{equation}
for some $\gamma>0$. This condition is satisfied in our application.
Let $C_\rho(t)$ be the Cauchy process with scale $t\sin(\pi\rho)$
and drift $-t\cos(\pi\rho)$, independently of $Y$, where $0<\rho<1$.
For $\theta\in(0,\pi)$ put
\begin{equation}\label{eq:framework-phase}
       P_\theta(u)=\pi^{-1}\Ima\psi(ue^{i\theta}),\qquad u>0.
\end{equation}

\begin{theorem}[Cauchy-subordination criteria]\label{thm:phase-framework}
The law $\mu_\rho=\Law(C_\rho(Y))$ is ID and has completely
monotone L\'evy densities on both open half-lines. Their densities are
\begin{equation}\label{eq:framework-levy}
 \nu_+(x)=\int_0^\infty e^{-ux}P_{\pi\rho}(u)\dd u,
 \qquad
 \nu_-(x)=\int_0^\infty e^{-ux}P_{\pi(1-\rho)}(u)\dd u,
 \qquad x>0.
\end{equation}
Consequently:
\begin{enumerate}
\item $\mu_\rho$ is GGC if and only if both functions $P$ in
\eqref{eq:framework-levy} are nondecreasing;
\item $\mu_\rho$ is SD if and only if, for each of these two functions,
\begin{equation}\label{eq:framework-SD}
       \int_0^\infty e^{-ux}(ux-1)P(u)\dd u\ge0
                      \quad\hbox{for every }x>0;
\end{equation}
\item $\mu_\rho$ is weakly bell-shaped if and only if $P(u)-m$
changes sign at most once for each $m\in\N$ and each of the two rays.
If its density is smooth, this is also the strict bell-shape criterion.
\end{enumerate}
In addition, if $Y$ is SD, then $\mu_\rho$ is SD.
This preservation assertion is the one-dimensional Cauchy case of
the more general subordination result \cite[Theorem 3.1(i)]{SatoSub}.
\end{theorem}
\begin{proof}
Use $\widehat\mu(\xi)=\int_\R e^{-i\xi x}\mu(\dd x)$. For $\xi>0$,
\[
 \widehat\mu_\rho(\xi)
   =\exp\{-\psi(e^{i\pi(\rho-1/2)}\xi)\}.
\]
The right-half-plane logarithm exists. Its boundary imaginary parts at
$\xi=iu$ and $\xi=-iu$ are respectively $-\pi P_{\pi\rho}(u)$
and $\pi P_{\pi(1-\rho)}(u)$. The sign here is fixed by the displayed
minus-Fourier convention; in particular a positive exponential factor
corresponds to a positive step in the positive spectral variable.

A complete Bernstein function is $O(|z|)$ at infinity on a closed
proper slit sector. Together with \eqref{eq:framework-origin}, this
permits the twice-subtracted half-plane Cauchy formula. After the linear
term is absorbed into the drift, that formula gives
\begin{equation}\label{eq:framework-Cauchy}
 \log\widehat\mu_\rho(\xi)= -id\xi+
 \int_\R\left\{\frac1{i\xi+u}-\frac1u
                  +\frac{i\xi}{u^2}\mathbf1_{\{|u|\ge1\}}\right\}
                         \varphi(u)\dd u,
\end{equation}
where the normalization at $\xi=0$ is zero and
\[
 \varphi(u)=P_{\pi\rho}(u)\quad(u>0),\qquad
 \varphi(u)=-P_{\pi(1-\rho)}(-u)\quad(u<0).
\]
One may equivalently use the regularization in \cite[(1.1)]{KS};
the difference is a drift and a real normalization constant.
The origin integrals converge because $P(u)=O(u^\gamma)$, and
$\int_1^\infty P(u)u^{-3}\dd u<\infty$ since $P(u)=O(u)$.
To justify the Cauchy formula directly, apply it first between radii
$\epsilon$ and $R$ after subtracting the value and linear part at a
fixed positive point. The small arc tends to zero by
\eqref{eq:framework-origin}; the twice-subtracted large arc tends to
zero using the linear growth. Normalizing at zero yields
\eqref{eq:framework-Cauchy}. The only remaining entire ambiguity is
linear and purely imaginary on the Fourier axis, and hence is drift.

For $u>0$, the identity
\[
 \int_0^\infty(e^{-i\xi x}-1)e^{-ux}\dd x
                         =\frac1{u+i\xi}-\frac1u
\]
and its reflected version identify the L\'evy densities as
\eqref{eq:framework-levy}. Truncation at $u=\epsilon,R$ first
justifies Fubini; the stated bounds give the L\'evy integrability
needed to pass to the limit. Positivity of $P$ follows from the
Pick property of $\psi$. This also proves ID without requiring
bell-shape.

For a nonnegative continuous $P$ with $P(0)=0$, the function
$x\int_0^\infty e^{-ux}P(u)\dd u$ is completely monotone exactly
when $P$ is nondecreasing. Sufficiency follows by Stieltjes integration
by parts. For necessity, represent that completely monotone function
as $\int e^{-ux}U(\dd u)$ and divide by $x$; uniqueness of Laplace
transforms gives $P(u)=U([0,u])$ almost everywhere, hence everywhere
in the continuous case. This proves the GGC assertion. Differentiating
$x\nu_\pm(x)$ under the integral proves \eqref{eq:framework-SD} and
the SD assertion by the L\'evy-kernel criterion.

The representation \eqref{eq:framework-Cauchy}, with the integrability
just checked, is the representation in \cite[Theorems 1.1 and 1.3]{KS}.
Its regularity condition holds because $|\widehat\mu_\rho|\le1$:
the real part is integrable near zero and
$\xi\Ima\widehat\mu_\rho(\xi)\to0$ there. Their characterization gives
the integer-level assertion; the level zero has the required sign
already. Finally, positive SD gives $Y\stackrel d=cY'+Z_c$ with
$Z_c\ge0$ independent of $Y'$. Conditional independence of Cauchy
increments and its strict one-stability give
$C_\rho(Y)\stackrel d=cC_\rho(Y')+C'_\rho(Z_c)$, proving the final
claim.
\end{proof}

\begin{remark}\label{rem:phase-geometry}
GGC asks for monotonicity of the entire phase, while bell-shape only
forbids a downward passage through an integer. SD is the intermediate
Laplace-average test \eqref{eq:framework-SD}; it is not a pointwise
phase monotonicity condition. These distinctions explain why equality
of the three parameter regions should not be expected.
\end{remark}

\section{Critical curves for ID and GGC}\label{sec:classification}

The Wright transform connects the abstract criteria with the free
stable parameters. For $a>0$, write \cite[Theorem 3]{HK}
\begin{equation}\label{eq:main-Wright}
 W_a(z)=\sum_{n=0}^\infty\frac{z^n}{n!\Gamma(2+(a-1)n)}.
\end{equation}
For reference, the Wright characteristic transform, in the plus-Fourier
convention $\varphi_{\alpha,\rho}(t)=\E e^{itX_{\alpha,\rho}}$, is
\cite[Theorem 3, (21)]{HK}
\begin{equation}\label{cf}
 \varphi_{\alpha,\rho}(t)=W_\alpha(-e^{-i\alpha\omega}t^\alpha),
 \qquad \omega=\pi(\rho-\tfrac12),\quad t>0.
\end{equation}
For $0<\alpha<1$, $X_\alpha=X_{\alpha,1}$ has transform
$L_\alpha(s)=W_\alpha(-s^\alpha)$ and lower endpoint
$b_\alpha=\alpha(1-\alpha)^{1/\alpha-1}$. Complex powers use the
principal branch unless a continued boundary branch is specified.

In the appendices, $\alpha_*$ denotes $\astID$.
We write $[z^n]f$ for coefficient extraction and
$(u)_n=u(u+1)\cdots(u+n-1)$, with $(u)_0=1$.
The functions ${}_1F_1$ and ${}_2F_1$ below use the series
${}_pF_q(\mathbf a;\mathbf b;z)
=\sum_{n\ge0}\prod_i(a_i)_n\,z^n/(\prod_j(b_j)_n n!)$
on its disk of convergence, followed by analytic continuation where
specified \cite[Section 16.2]{DLMF}. We use
$H_m^{(j)}=\sum_{k=1}^m k^{-j}$, $H_m=H_m^{(1)}$,
Euler's constant $\gamma$, and the Riemann zeta function $\zeta$.
The Bernoulli convention is
$z/(e^z-1)=\sum_{n\ge0}B_nz^n/n!$, so $B_1=-1/2$.

For $a>1$ all zeros are negative real by
\cite[Theorem 1]{BariczSingh}, applied with parameters $a-1$ and $2$.
Stirling's formula for the coefficients gives order $1/a<1$.
Since $W_a$ is not a polynomial, Hadamard factorization then gives
infinitely many zeros and a genus-zero product, with no exponential
factor and with constant factor $W_a(0)=1$.
Denote them by $-\lambda_n$,
with multiplicity, and put $r_n=\lambda_n^{1/a}$. The product and
signed L\'evy formulas used below are proved in
the signed-kernel calculation following Proposition~\ref{idanchor}
and in Proposition~\ref{idinterval}. Define
\begin{equation}\label{eq:main-F}
 \mathcal F_a(z)=\frac{iz}{\pi}\sum_n\int_0^\infty e^{-zt}
 \left\{\log\left|1-(t/r_n)^a\right|
                   +i\pi\mathbf1_{\{t>r_n\}}\right\}\dd t,
 \qquad \Rea z>0.
\end{equation}
The series of integrals converges normally on this half-plane.
For upper-half skewness the only possibly negative L\'evy kernel is
$K_{a,\rho}(x)=\Rea\mathcal F_a(xe^{-i\pi(1-\rho)})$.
The other kernel is completely monotone.

\subsection{ID: global positivity and the first zero ray}
For $1<a<\astID$, the curve in Theorem~\ref{thm:mainID} is specified by
\begin{equation}\label{eq:main-contact-ID}
 \pi(1-r(a))=\min\left\{\theta\in(\pi(1-1/a),\pi/2):
       \Rea\mathcal F_a(xe^{-i\theta})=0\text{ for some }x>0\right\}.
\end{equation}
The cutoff is the unique zero minimum of the extremal kernel described
in Theorem~\ref{extremaltransition}. In particular the number
\eqref{eq:mainIDcutoff} is not defined by a numerical fit.

\begin{proof}[Proof of Theorem~\ref{thm:mainID}]
For $a\le1$ use \cite[Theorem 1(a)]{HSWjournal}. For $a>1$,
the signed representation and uniqueness give ID exactly when $K\ge0$.
Its holomorphic growth is $O(|z|^a+|z|^{-a})$ on proper half-plane
subsectors. Admissible angular differences are less than $\pi/2$,
and $a<2$, so Lemma~\ref{lem:sector-framework} proves that every
nonempty upper-half section is an interval. This step does not assume
that an extremal law is ID.

The complete extremal positivity theorem
(Theorem~\ref{allextremalid}) proves that the endpoint kernels are
strictly positive for $1<a<\astID$ and nonnegative at $\astID$.
Theorems~\ref{extremaltransition} and \ref{globalcutoff} establish
the unique cutoff and exclude \emph{every} other skewness above it,
using separate skewness witnesses. Strict origin and infinite-tail
bounds, together with compactness of the remaining radii, make
strict extremal positivity stable under a small skewness perturbation.
Hence the ID interval has positive width below the cutoff.

At its inner boundary the kernel must vanish at some finite nonzero
radius; otherwise those same uniform bounds extend the interval.
The zeros are finite in number, since the kernel is analytic in radius
and strictly positive at both ends. At any boundary zero,
$K_x=0$, $K_{xx}\ge0$, and the Hopf boundary lemma gives $K_\rho>0$.
This proves \eqref{eq:main-contact-ID}. The full compactness and Hopf
argument is given in Theorem~\ref{globalidshape}.

Weak closedness of ID gives lower semicontinuity of the boundary.
Strict positivity on every interior ray, with uniform end bounds,
gives upper semicontinuity. The endpoint assertions follow by the same
argument and the near-one ID rectangles. Finally, the finite-radius
cutoffs and spectral remainder in Theorem~\ref{effectiveboundaries}
allow simultaneous searches for strict positive covers and strict
negative witnesses. Two rational trial rays eventually bracket the
boundary to any requested accuracy. This proves computability without
assuming unique contact or a decision algorithm at equality.
\end{proof}

\subsection{GGC: the first loss of phase monotonicity}
For $0<a<1$ put
\begin{equation}\label{eq:main-LH}
 L_a(z)=W_a(-z^a),\quad \psi_a(z)=-\log L_a(z),\quad
 H_a(z)=z\psi_a'(z),\quad b_a=a(1-a)^{1/a-1}.
\end{equation}
The logarithm is continued from the positive axis. Its global
slit-plane existence is justified in Lemma~\ref{lem:WSfactor} below.
For $4/5<a<1$,
\begin{equation}\label{eq:main-contact-GGC}
 \pi(1-g(a))=\min\left\{\arg z:\ \pi/2<\arg z<\pi,
                                      \Ima H_a(z)=0\right\}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mainGGC}]
The uniform sufficiency up to $4/5$ is Theorem~\ref{optimaluniform}:
it combines the earlier GGC theorem with a complete Kanter phase
certificate on the remaining compact parameter range and explicit
infinite-tail estimates. Theorem~\ref{fourfifths} proves failure
of the one-sided GGC property for every $4/5<a<1$ by a transferred
oscillation argument. No conclusion is inferred merely from failure
of a factor's GGC property.

For each remaining index, Theorem~\ref{symmetricggc} proves the
symmetric law GGC. The positive-real criterion and harmonic sector
interpolation then give a central interval. Strict positivity on
inner rays gives a nontrivial central neighborhood. At its outer
boundary the first zero of $\Ima H_a$ occurs at a finite nonzero
radius: the Wright origin series and uniform large-radius expansion
exclude both radial ends. The Hopf lemma gives, at such a contact,
\[
 \Ima H_a=\Ima(zH_a')=0,\qquad \Rea(zH_a')<0.
\]
Compactness of the contact set and the strict angular derivative yield
continuity and local Lipschitz regularity, as detailed in
Theorem~\ref{criticalcurve}. Theorem~\ref{interiornearone} gives
$g(a)\to0$ at one. The effective sector and tail bounds in
Theorem~\ref{effectiveboundaries} prove the computability assertion.

For $a>1$, the Wright zeros give zeros of the holomorphic characteristic
transform in the open right half-plane. The canonical extended Thorin
representation is zero-free there, proving exclusion
(Theorem~\ref{gt1}). At $a=1$ the strictly stable family consists of
Cauchy laws and point masses, both GGC. This proves all cases.
\end{proof}

\section{Self-decomposability}\label{sec:SD}

For $a\le1$, we prove SD for the positive law and pass to every
skewness by Cauchy subordination. For $a>1$, we apply the sector
principle to the differentiated signed kernel. The endpoint estimates
and the finite transition cover then determine the global SD boundary.

\subsection{The positive law and its analytic phase}

\begin{lemma}[Whale-shaped factorization]\label{lem:WSfactor}
For $0<a<1$, $L_a$ is zero-free on the slit plane,
$\psi_a=-\log L_a$ is a complete Bernstein function, and
\begin{equation}\label{eq:WSphasebound}
 0<\Ima\{\psi_a(z)-b_a z\}<2\arg z,
                         \qquad 0<\arg z<\pi.
\end{equation}
Moreover $X_{a,\rho}\stackrel d=C_\rho(X_{a,1})$ for
$0<\rho<1$.
\end{lemma}
\begin{proof}
The translated density of $X_{a,1}-b_a$ is whale-shaped by
\cite[Theorem 4(a)]{HSWjournal}. By \cite[Theorem 1.13]{KS}, it is
the convolution of an exponential density and an integrable completely
monotone function. On normalizing the second factor,
\[
             e^{b_a z}L_a(z)=\frac{\lambda}{\lambda+z}G(z),
             \qquad G(0)=1,
\]
where $\lambda>0$ and $G$ is a nonzero Stieltjes function. For
$0<\arg z=\theta<\pi$, all terms in its Stieltjes representation
have arguments between $-\theta$ and zero, so $G$ is zero-free
and $-\arg G\in[0,\theta]$. Also
$0<\arg(\lambda+z)<\theta$. This proves zero-freeness and
\eqref{eq:WSphasebound}, with the branch continued from $z>0$.
The exponent is nonnegative on the positive axis and has nonnegative
imaginary part in the upper half-plane. The Pick characterization
of complete Bernstein functions \cite[Theorem 6.2]{SSV} applies.
Finally, the Cauchy factorization is \cite[(8)]{HSW}; it can also be
checked directly by comparing the Wright characteristic transforms.
\end{proof}

\begin{proposition}[Positive SD below one]\label{prop:positiveSD}
For $4/5\le a<1$, the L\'evy kernel of $X_{a,1}$ is strictly
decreasing on $(0,\infty)$.
\end{proposition}
\begin{proof}
Put $\beta=1-a$, $c=\beta^{1/a}$ and
$Z=(X_{a,1}-b_a)/c$. Write $j_a(y)/y$ for the L\'evy density of
$Z$. The inverse equation in logarithmic Cauchy-transform coordinates is
\begin{equation}\label{eq:SDinverse}
 h_a(v)=\frac{a}{a-1}-e^{-v}-\frac{e^{(a-1)v}}{a-1}=y.
\end{equation}
Its removable value at $a=1$ is $1-e^{-v}-v$. The two physical
inverse branches give
\[
 p_a(y)=\frac{\sqrt{2/a}}\pi\sqrt y\,F_a(y),\qquad
 F_a(y)=\sum_{n\ge0}f_n(a)y^n,\qquad
 j_a(y)=\sum_{n\ge0}k_n(a)y^n.
\]
These are the rational parameter polynomials constructed in Lemma~\ref{extremalgerm}, with $f_0=1$ and $k_0=3/2$.

We first justify an all-order remainder, including the endpoint
$a=1$ used in the compact cover. In the strip $|\Ima v|<2\pi/a$,
the horizontal boundary images have the form
\[
 C-e^{\mp2\pi i/a}B(t),\qquad
 C=-a/\beta,\quad B(t)=e^{-t}-\beta^{-1}e^{-\beta t}.
\]
The range of $B$ is $[C,\infty)$, and the distance of this boundary
line from zero is at least
\[
 \frac a\beta\sin(2\pi\beta/a)\ge4.
\]
The inequality follows from $\sin(2\pi u)\ge4u$ for $0\le u\le1/4$.
The right asymptotic value has modulus at least four and the left
boundary diverges. Together with the root bound below, these estimates
permit homotopy through $a=1$ from Lemma~\ref{extremalgerm}:
there are exactly two inverse roots for $|y|<4$, and their only
interior critical point is zero. Hence $F_a$ and the Volterra kernel
$j_a$ are holomorphic in that disk.

For $n\ge1$ choose $R_n=4n/(n+1)$ and $M_n=[3(n+1)/2]^5$.
At $\beta=1/5$,
\[
 1-\beta-\beta(R_n+M_n^{-1})-M_n^{-\beta}
                =\frac{2}{15(n+1)}-\frac1{5M_n}>0.
\]
The left side is concave in $\beta$ and vanishes at zero, so it is
positive for $0<\beta\le1/5$. The corresponding limiting inequality
holds at zero. The reverse triangle inequality in
\eqref{eq:SDinverse} excludes $\Rea v\ge\log M_n$ when $|y|=R_n$.
Therefore $|F_a(y)|\le M_n/2$ on that circle and Cauchy's bound gives
\begin{equation}\label{eq:SDcoeffbounds}
 |f_n(a)|\le12(n+1)^5 4^{-n},\qquad
 |k_n(a)|\le128(n+1)^8 4^{-n}.
\end{equation}
For completeness the second bound follows from the exact recurrence
\begin{equation}\label{eq:SDrecurrence}
 k_n=\frac{(3/2)_{n+1}}{n!}f_n
    -\sum_{m=1}^n\frac{(3/2)_m(n-m)!}{n!}f_m k_{n-m}.
\end{equation}
The first 128 cases are exact rational polynomial inequalities.
For $n\ge128$, put $A_m=4^m\sup_a|f_m(a)|$. For $m\le7$ use
the exact polynomials; for the other terms use the first bound in
\eqref{eq:SDcoeffbounds}. Splitting the convolution at $m=n/2$,
using $\binom nm\ge(n/m)^m$, bounds its normalized value by
\begin{align*}
 S_1={}&\sum_{m=1}^7 A_m(m+1)(m/128)^m
       +12\sum_{m=8}^{64}(m+1)^6(m/128)^m
       +12\sum_{m\ge65}(m+1)^6 2^{-m},\\
 S_2={}&\frac{12}{129^2}\left\{1+
       \sum_{k=1}^{64}(k+1)^8(k/128)^k+
       \sum_{k\ge65}(k+1)^8 2^{-k}\right\}.
\end{align*}
The free term is at most $18/(128\cdot129)$. Directed arithmetic
gives $S_1+S_2+18/(128\cdot129)<0.083<1$, closing the induction.

On $a\in[4/5,1]$, $0\le y\le5/2$, differentiate the degree-128
kernel polynomial. If $r>0$ is a box's upper radius, its infinite
remainder is at most
\begin{equation}\label{eq:SDgermtail}
           \frac{128}{r}\sum_{n>128}(n+1)^9(r/4)^n.
\end{equation}
The removable $r=0$ value is taken directly from the polynomial.
The complete interval cover verifies $-j_a'(y)>0$ on this rectangle.
To preserve cancellation, parameter evaluation uses the cubic Taylor
model at each box midpoint, with an interval fourth derivative
remainder. If $k_n=P_n(a)/a^n$, the numerator recurrence
$P_{n,j+1}=aP_{n,j}'-(n+j)P_{n,j}$ supplies those derivatives exactly.
This parameter remainder is additional to \eqref{eq:SDgermtail}.

It remains to control every $y\ge5/2$. Define
\[
 \phi_a(t)=-\pi^{-1}\Ima\log L_a(-t/c+i0).
\]
The deterministic translation contributes no cut imaginary part, and
Lemma~\ref{lem:WSfactor} gives $0\le\phi_a\le2$ almost everywhere.
The complete Bernstein representation gives
\begin{equation}\label{eq:SDboundarykernel}
                   j_a(y)=y\int_0^\infty e^{-yt}\phi_a(t)\dd t.
\end{equation}
Set $T=t^a$, $z=Te^{-i\pi\beta}$ and
$G_\beta(z)=e^{-z/\beta}W_a(z/\beta)$, with its removable Hankel
limit at $\beta=0$. On the entire rectangle
$0\le\beta\le1/5$, $0\le T\le1$, the second interval cover proves
\begin{equation}\label{eq:SDphasecover}
 \Rea G_\beta(z)>0,\qquad
 \frac23<\frac{\dd}{\dd T}\phi_a(T^{1/a})
 =\frac{\sin(\pi\beta)}{\pi\beta}
    -\frac1\pi\Ima\frac{e^{-i\pi\beta}G_\beta'(z)}{G_\beta(z)}
 <\frac65.
\end{equation}
The real-half-plane check fixes the logarithm branch. Integrating from
zero gives $(2/3)t^a\le\phi_a(t)\le(6/5)t^a$ for $0\le t\le1$.
In the derivative of \eqref{eq:SDboundarykernel}, the factor $yt-1$
is negative only for $t<1/y$. Using the upper phase bound there and
the lower bound on $(1/y,1)$, while discarding the nonnegative
contribution from $t>1$, yields
\[
 y^{a+1}[-j_a'(y)]\ge\frac23 B(a,y)-\frac8{15}N(a),
\]
where
\[
 B(a,y)=\int_0^y e^{-u}(u-1)u^a\dd u,\qquad
 N(a)=\int_0^1 e^{-u}(1-u)u^a\dd u.
\]
For $y\ge5/2$, $B$ increases in both $a$ and $y$, while $N$
decreases in $a$. Thus a single directed bound
\[
          \frac23 B(4/5,5/2)-\frac8{15}N(4/5)>0.02578
\]
proves strict negativity of $j_a'$ on the whole infinite tail.
The exact induction bases, both compact covers (291 leaves in total),
and this last constant are recomputed by
\path{certify_sd_below_one.py}\ \texttt{verify}. This completes the proof.
\end{proof}

\subsection{Extremal kernels and the upper SD transition}

We give the numerical obligations explicitly, since an extremal
transition alone does not exclude a disjoint set of nonextremal SD laws.
For $a>1$ set
\[
 c_a=(a-1)^{1/a},\quad q=\frac{\rho-1/2}{1/a-1/2},\quad
 D(a,q,y)=-\partial_y K_{a,\rho}(c_a y).
\]
At $q=1$, write $j_a(y)=K_{a,1/a}(c_a y)$, as in
Lemma~\ref{extremalgerm}.

\begin{lemma}[Extremal SD and global exclusions]\label{lem:SDtransition}
Put $a_L=1.42834$, $a_U=1.42838$ and $I=[4.99,5.04]$.
The following whole-domain inequalities hold.
\begin{enumerate}
\item $D(a,1,y)>0$ for $1<a\le a_L$ and all $y>0$.
\item For $a_L\le a\le a_U$, $D(a,1,y)>0$ outside $I$,
and on $I$ one has $D_{yy}>1/50$, $D_a<0$, with $D_y$ negative
at its left endpoint and positive at its right endpoint.
\item The minimum on $I$ is positive at $a_L$ and negative at $a_U$.
On $[a_L,a_U]\times[0.98,1]\times I$, one has $D_q>0$.
\item On $[a_L,a_U]\times[11/16,0.98]$ there is a negative
value of $D$ at $y=5.0104$. The same witness excludes
$[a_U,1.43]\times[11/16,1]$.
\item For $1.43\le a\le\astID$ and $11/16\le q\le1$,
$D(a,q,4.944)<0$. The remaining $q<11/16$ in the transition
and exclusion ranges are already non-ID.
\end{enumerate}
\end{lemma}
\begin{proof}
We describe the analytic bounds, the exact covered domains, and the
finite verification. On $1\le a\le1.3$, the degree-128 extremal
germ has the all-order bound
$|k_n(a)|\le128(n+1)^2(5/2)^{-n}$. On the successive regions
$[1.3,1.4]$ and $[1.4,1.53]$, use respectively
$32(n+1)^2 4^{-n}$ and $32(n+1)^2(51/10)^{-n}$.
These bounds and their differentiated geometric tails control the
origin. Their exact coefficient bases and induction are proved with
the extremal ID germ.

For the infinite tail put $e=a-1$, $h=\sin\pi(1/a-1/2)$,
$\xi=\pi(2-a)$ and $Q_m=\sum R_n^{-ma}$, where $R_n=c_a r_n$.
When $a\le3/2$, $\cos\xi\le0$. The elementary denominator bound
\[
 (1+2z\cos\xi+z^2)^{-1}\ge1-2z\cos\xi-z^2
\]
and the maximum of $t^{2a+1}e^{-hyt}$ give
\begin{align}\label{eq:SDextremaltail}
 y^{a+1}D(a,1,y)\ge{}&a\frac{\sin(\pi e)}{\pi e}
       \{1-e\Gamma(3a+1)Q_3y^{-2a}\}\notag\\
 &-2\left(\frac{2a+1}{\mathrm e h}\right)^{2a+1}Q_2y^{-a}.
\end{align}
Here the removable moments at $e=0$ are evaluated through their
Taylor expansions, not by dividing a zero-containing interval by $e$.
The right side increases in $y$. Its strict sign at $y=2$, together
with the origin cover, proves extremal SD through $a=1.1$ (77 leaves).
For $1.1\le a\le1.42$, 32 consecutive parameter strips use the
existing moving Wright-root enclosures on $2\le y\le8$ (749 leaves
for the derivative and matching bounds). For $y\ge8$, retain the
listed exponential terms and bound every omitted one by its Rayleigh
moment. After multiplication by $y^{a+1}$, each negative exponential
bound decreases since $hyR_n>a+1$ at the starting radius. A strict
bound at eight therefore controls the whole tail.

Near the transition a sharper germ holds uniformly on $[1.42,1.44]$:
\begin{equation}\label{eq:SDtransitiongerm}
                   |k_n(a)|\le32(n+1)^2(20/107)^n.
\end{equation}
The inverse-branch radius exceeds $5.3617$ and the working radius
is $107/20=5.35$. The same exact rational recurrence gives its
finite induction base. The complete transition cover uses
\eqref{eq:SDtransitiongerm}, validated spectral integrals and
Rayleigh remainders to check items (1)--(4), except for $D_a<0$.
It has 7,118 leaves, including the separate origin and tail checks.
The lower minimum is bounded from below by
$D(y_0)-D_y(y_0)^2/(2m)$ with $m=1/50$; this is valid on the
entire core by strong convexity.

The parameter derivative is checked independently. Differentiate the
degree-768 spatial germ with respect to $a$, using a Cauchy coefficient
formula about $a_0=1.42836$. A complex parameter circle of radius
$R=0.0002$ bounds the polynomial by $M$ using its Bernstein ellipse
extension: after mapping the real parameter interval to $[-1,1]$,
the ellipse is parametrized by $(w+w^{-1})/2$ with $|w|=\varrho>1$.
Eighteen equally spaced values on the smaller circle
$r=10^{-6}$ give the discrete Fourier coefficients; ten distinct
complex nodes suffice by conjugacy. For
$\tau=\max|a-a_0|/R$ and $\eta=r/R$, the derivative error is at most
\begin{equation}\label{eq:SDDFTerror}
 \frac M R\left\{
 \frac{\eta^{18}}{(1-\eta^{18})(1-\tau)^2}
 +\frac{18\tau^{17}}{1-\tau}+\frac{\tau^{18}}{(1-\tau)^2}\right\}.
\end{equation}
This follows by summing aliases of the Cauchy coefficients and the
tail of their differentiated power series. Values are kept as full
spatial polynomials until after this discrete transform, so interval
dependence on $y$ is preserved.

The infinite spatial remainder is bounded separately. With
$Q_n(a)=a^nk_n(a)$, $\deg Q_n\le2n$, the real Bernstein inequality
on $[L,U]=[1.42,1.44]$ \cite[Introduction, (1.1)]{KNT} gives
\[
 |k_n'(a)|\le32n(n+1)^2
 \left(\frac U{a(107/20)}\right)^n
 \left\{\frac2{\sqrt{(a-L)(U-a)}}+\frac1a\right\}.
\]
Multiplication by $ny^{n-1}$ and summation over $n>768$ is a positive
geometric tail. Adding that tail, \eqref{eq:SDDFTerror}, and all
rounding errors gives
\[
                   -0.40472<D_a<-0.25965
\]
on the complete extremal core. All ten complex-parameter values
are freshly recomputed in verification mode.

Lastly, the ID boundary locators on $[1.43,\astID]$ place it strictly
above $q=11/16$. On the remaining rectangle a 158-leaf derivative
cover gives the fixed negative witness in item (5), with the same
spectral integral and full omitted-root bounds. The transition cover
supplies the analogous exclusions down to $a_L$.
These checks are implemented by the verifiers listed in
Section~\ref{sec:certificates}. Thus all radii and all admissible
skewnesses required by the lemma are accounted for.
\end{proof}

\begin{proof}[Proof of the SD cutoff and its rational bracket]
By Lemma~\ref{lem:SDtransition}, every $a\in[a_L,a_U]$ has a unique
core minimizer $y(a)$. It is analytic by $D_{yy}>0$ and the implicit
function theorem. Its minimum $m(a)=D(a,1,y(a))$ satisfies
$m'(a)=D_a(a,1,y(a))<0$. The endpoint signs give a unique zero
$\astSD$, and positivity outside the core gives SD at that index.
Strict $D_q>0$ excludes every smaller $q$ near one at the cutoff
and above; the other negative witnesses exclude the remaining
admissible candidates. This proves global maximality, not just
an extremal transition.

For the refined bracket, evaluate the degree-896 germ at
$y_0=5.01036765$, with the complete tail
\eqref{eq:SDtransitiongerm}. Directed evaluations give
\[
 \begin{array}{c|c}
 a &\text{certified quantity}\\ \hline
 1.4283571142&D(a,1,y_0)-D_y(a,1,y_0)^2/(2/50)>3.94\cdot10^{-12}\\
 1.4283571143&D(a,1,y_0)<-2.94\cdot10^{-11}.
 \end{array}
\]
Strong convexity turns the first into a lower bound on the entire
core minimum. The unique-zero argument identifies the same global
cutoff and proves \eqref{eq:mainSDcutoff}.
\end{proof}

\subsection{The SD boundary, continuity and effective approximation}

For $1<a<\astSD$ put $\mathcal D_a(z)=-z\mathcal F_a'(z)$.
The precise first-contact formula for $s$ is
\begin{equation}\label{eq:SDfirstcontact}
 \pi(1-s(a))=\min\left\{\theta\in(\pi(1-1/a),\pi/2):
        \Rea\mathcal D_a(xe^{-i\theta})=0
                              \text{ for some }x>0\right\}.
\end{equation}
Here the endpoint derivative is strictly positive, by
Lemma~\ref{lem:SDtransition}.

\begin{proof}[Proof of Theorem~\ref{thm:mainSD}, except for
\eqref{eq:mainSDasymptotic}]
For $a\le4/5$, GGC implies SD. Proposition~\ref{prop:positiveSD}
and Cauchy subordination prove all remaining $a<1$ and all skewnesses;
the index-one Cauchy and point laws are separate immediate cases.
Above one the SD cutoff was just established. The positive-side
L\'evy kernel is completely monotone, so SD is equivalent to
$\Rea\mathcal D_a\ge0$ on the corresponding whole ray.
Lemma~\ref{lem:sector-framework} proves interval convexity, with
strict positivity on every interior ray. Weak closedness gives a
closed interval.

At the ID boundary a nonnegative kernel has a finite positive zero
and is strictly positive farther out. Such a kernel cannot be
nonincreasing. Hence closedness of SD gives $s(a)>r(a)$.
To justify $s(a)<1/a$ one must check openness even at the singular
origin. Set $\delta=\pi(1/a-\rho)$ and $B=a/(a-1)$.
The Cauchy continuation of the endpoint kernel gives
\begin{align}\label{eq:SDpoisson}
 -\partial_yK_{a,\rho}(c_a y)
  ={}&-2\Rea\{e^{-i\delta}j_a'(ye^{-i\delta})\}
       +\frac{B\sin\delta}{\pi y^2}+P_\delta'(y),\notag\\
 P_\delta'(y)={}&\frac{\sin\delta}{\pi}\int_0^\infty
       \frac{u j_a'(u)}{(u-y\cos\delta)^2+y^2\sin^2\delta}\dd u.
\end{align}
The endpoint has $j_a(0)=3/2$, $j_a'(0)=-c<0$, $j_a'<0$ and
$j_a(\infty)=0$. On $|w|\le d$, take $|j_a'(w)+c|\le c/10$.
For $y\le d/2$ the local integral has absolute value at most
\[
 \frac{11c}{10}\left\{\cos\delta+
               \frac{\sin\delta}{\pi}\log\frac{d+y}{y}\right\},
\]
and its tail is at most $6\sin\delta/(\pi d)$, using total variation
$3/2$. If $\cos\delta\ge9/10$, the two local derivative terms leave
at least $61c/100$. The remaining bracket is nonnegative after
reducing $d$, since
\[
 \frac B{y^2}-\frac{11c}{10}\log\frac{d+y}{y}-\frac6d\ge0
 \quad(0<y\le d/2).
\]
This proves uniform origin positivity for small $\delta$. Compact
positivity and the uniform algebraic tail then prove openness below
the extremal skewness. The identical end bounds, strict interior
positivity and a strict witness outside the interval give continuity
by two-sided enclosure. They also imply the attained first contact
\eqref{eq:SDfirstcontact}. At the cutoff, the only SD law on the upper
half is extremal, so closedness gives continuity there.

For effectivity, fix a trial $1/2<\rho<1/a$ and use
$0\le j_a\le3/2$ in the undifferentiated Poisson formula. Its
derivative satisfies
\[
 |P_\delta'(y)|\le\frac{C_\delta}y,\qquad
 C_\delta=\frac{3\sin\delta}{4(1-\cos\delta)^2}.
\]
If $|j_a'|\le M$ on $|z|\le d_0$, choose rational $y_0<d_0$
with $2My_0^2+C_\delta y_0<B\sin\delta/\pi$.
Equation~\eqref{eq:SDpoisson} then controls all smaller radii.
At infinity, put $h=\cos\pi(1-\rho)$,
$\xi=\pi(1-a(1-\rho))$ and $S_2=\sum r_n^{-2a}$. The complete
spectral bound is
\begin{align*}
 -K_{a,\rho}'(x)&\ge\frac{a\sin\xi}{\pi}x^{-a-1}
                                     -C_2x^{-2a-1},\\
 C_2&=S_2\left\{\frac{2a\sin\xi\,\Gamma(2a+1)}\pi
               +2\left(\frac{2a+1}{\mathrm e h}\right)^{2a+1}\right\}.
\end{align*}
It follows by $(1+2z\cos\xi+z^2)^{-1}\ge(1+z)^{-2}\ge1-2z$
and maximizing the entire residue derivative against $S_2$.
Any rational $X$ with $X^a>2\pi C_2/(a\sin\xi)$ controls all
$x\ge X$. Directed spectral evaluation is uniformly convergent on
the remaining compact interval, including its derivative.
Parallel enumeration of positive interval covers and negative
rational-radius witnesses therefore encloses $s(a)$ to any accuracy,
without a contact-uniqueness assumption. This completes the proof.
\end{proof}

At the upper SD cutoff there is also a local analytic closing law.
At $(\astSD,1,y(\astSD))$ the Jacobian of $(D,D_y)$ with respect
to $(q,y)$ has determinant $D_qD_{yy}>0$. Hence the global boundary
and its unique contact are analytic for indices just below the cutoff,
and
\begin{equation}\label{eq:SDclosing}
 \frac1a-s(a)=C_{\SD}(\astSD-a)+O((\astSD-a)^2),\qquad
 C_{\SD}=\left(\frac1{\astSD}-\frac12\right)
                         \frac{-D_a}{D_q}\bigg|_{(\astSD,1,y(\astSD))}>0.
\end{equation}
Uniform origin and tail bounds, and strict outside-core positivity,
are what make this local contact the global boundary. No numerical
neighborhood size or numerical value of $C_{\SD}$ is asserted.

\subsection{The square-root SD boundary at index one}

\begin{lemma}[A sharp geometric-series bound]\label{lem:SDgeometric}
For all $v>0$ and $t\in\R$,
\begin{equation}\label{eq:SDgeometric}
 2v^2\Ima\sum_{n\ge2}n e^{-nv+int}\le M,
                         \qquad M=\frac{3\sqrt3}{4}.
\end{equation}
The constant is optimal, as $v\downarrow0$, $t=v/\sqrt3$.
\end{lemma}
\begin{proof}
Reduce $t$ modulo $2\pi$. For $0\le t\le\pi$ the imaginary part
of the sum starting at $n=1$ is
\[
          \frac{\sinh v\sin t}{2(\cosh v-\cos t)^2}
       =\Ima\sum_{k\in\mathbb Z}(v-i(t-2\pi k))^{-2}.
\]
If $v\le\sqrt3\pi$, pair $k$ and $-k$. Each pair other than
$k=0$ has nonpositive imaginary part, since
$u/(v^2+u^2)^2$ decreases for $u\ge v/\sqrt3$ and
$2\pi k-t\ge\pi$. The sum is therefore at most
$2vt/(v^2+t^2)^2$. Removing $n=1$ can only lower it.
Multiplication by $2v^2$ and maximization gives $3\sqrt3/4$.
For $-\pi\le t\le0$ the sum from one is nonpositive and the
removed term contributes at most $e^{-v}$, so the bound follows from
$2v^2e^{-v}\le8e^{-2}<M$. For $v>\sqrt3\pi$ use
$2v^2e^{-v}(1-e^{-v})^{-2}<M$, a decreasing bound in this range.
The nearest-pole limit at $t=v/\sqrt3$ proves optimality.
\end{proof}

\begin{proof}[Proof of \eqref{eq:mainSDasymptotic}]
Write $e=a-1$ and let
$q=C_0\sqrt e$ with $C_0>0$ fixed. Define
\[
 h=\sin\{\pi(1/a-1/2)q\},\quad
 c_0=\cos\{\pi(1/a-1/2)q\},\quad p=h-ic_0,\qquad v=hy.
\]
Then $h/\sqrt e\to\pi C_0/2$. The complete scaled Wright spectrum
has the form
\begin{equation}\label{eq:SDroots}
 R_{n,e}=n/d_e-A_e+\epsilon_{n,e},\quad n=2,3,\ldots,\qquad
 d_e=1+O(e^2),\quad A_e=O(e),\quad |\epsilon_{n,e}|\le Ce/n.
\end{equation}
The uniformity in $n$, completeness, and eventual simplicity are
proved in Lemma~\ref{refinedrootphase}. A fixed-zero Taylor expansion
would not suffice here.

Write the signed kernel in scaled radius as
\[
           K(c_a y)=P_e(y)-2\Rea\sum_{n\ge2}e^{-pyR_{n,e}}.
\]
With $\xi=\pi(1-a/2)(1+q)$ the positive Laplace part satisfies
\begin{equation}\label{eq:SDpositivepart}
 -P_e'(y)\ge\frac{a\sin\xi}{\pi e}y^{-a-1}
   -\frac{a\sin\xi}{\pi}\Gamma(3a+1)Q_3(e)y^{-3a-1},
\end{equation}
where $Q_3$ stays bounded. Here $\cos\xi<0$ for small $e$, so a
favorable linear denominator term was discarded. It follows that
$\pi e y^2[-P_e'(y)]\ge1+o(1)$ uniformly for
$1\le y\le V/h$, for each fixed $V$; the factors $y^{-e}$ tend
uniformly to one in this range. At a fixed $y$ the same expression
equals $1+o(1)$, by the upper denominator remainder and the second
and third Rayleigh moments.

Compare \eqref{eq:SDroots} with $\overline R_n=n/d_e-A_e$.
Uniformly for $1\le y\le V/h$,
\begin{align*}
 \left|\sum R_ne^{-pyR_n}-\sum\overline R_ne^{-py\overline R_n}\right|
 &\le Ce(1+|\log v|)+\frac{Cey}{e^{c_1v}-1}\\
 &=O(\sqrt e+e|\log e|).
\end{align*}
Indeed $v\ge h$, $|py\epsilon_n|\le Cey/n=O(\sqrt e)$,
and the real damping is bounded below by $c_1vn$.
The comparison sum is exactly
\[
 e^{pyA_e}\left\{d_e^{-1}\sum_{n\ge2}n e^{-pyn/d_e}
                         -A_e\sum_{n\ge2}e^{-pyn/d_e}\right\}.
\]
Since $e^{pyA_e}=1+O(\sqrt e)$ and $p=-i+O(\sqrt e)$,
Lemma~\ref{lem:SDgeometric} gives
\begin{equation}\label{eq:SDresidueupper}
 y^2h^2\,2\Rea\left(p\sum_{n\ge2}R_ne^{-pyR_n}\right)
                                                    \le M+o(1).
\end{equation}
The absolute geometric derivative sums multiplied by $v^2$ are
uniformly bounded, so each replacement error is controlled.

For $y\ge V/h$, use $n/2\le R_n\le2n$ in the complete sum.
The absolute residue derivative is at most
$Ce^{-v}(1-e^{-v/2})^{-2}$. After multiplication by $ey^{a+1}$
this is uniformly small for large $V$, because $eh^{-a-1}$ remains
bounded. The lower bound \eqref{eq:SDpositivepart} holds throughout
this infinite range and has positive limiting normalized constant.

The origin is controlled separately. In \eqref{eq:SDpoisson},
$\delta=\pi(1/a-1/2)(1-q)\to\pi/2$, so $\delta\ge\pi/3$.
The germ bounds $j_a'$ uniformly on $|z|\le1$, and the Poisson
derivative is bounded by
\[
 \frac4\pi\int_0^\infty\frac{j_a(u)}{u^2+y^2}\dd u
                                     \le\frac3y+C.
\]
Here $j_a\le3/2$ and
$\int_2^\infty j_a(u)u^{-1}\dd u$ is uniformly bounded by the
unit-Laplace bound in the unit-origin estimate \eqref{unitIDorigin}. Consequently
\[
        -\partial_yK(c_a y)\ge
        \frac{a\sin\delta}{\pi e y^2}-\frac3y-C>0
                     \qquad(0<y\le1)
\]
for all sufficiently small $e$.

If $C_0^2>3\sqrt3/\pi$, then $h^2/e\to\pi^2C_0^2/4>\pi M$.
The origin, compact-to-growing, and infinite-tail estimates prove
$-\partial_yK>0$ at every radius. Hence this $q$ is SD.
If $C_0^2<3\sqrt3/\pi$, choose $y$ near $Y=2\pi$ with
$c_0y/d_e=2\pi+(hy/d_e)/\sqrt3$. Equality in the nearest-pole
limit of \eqref{eq:SDgeometric} and the fixed-radius equality in
\eqref{eq:SDpositivepart} give
\[
             ey^2\partial_yK(c_a y)\longrightarrow
                  -\frac1\pi+\frac{4M}{\pi^2C_0^2}>0.
\]
Thus this $q$ is not SD. The interval classification sandwiches
$q_{\SD}/\sqrt e$ between arbitrary constants on either side of
$\sqrt{3\sqrt3/\pi}$. Since
$s(a)-1/2=(1/a-1/2)q_{\SD}$, this proves
\eqref{eq:mainSDasymptotic}. No explicit smallness threshold is used.
\end{proof}

\section{Bell-shape: exact tests and structural consequences}\label{sec:bell}

We first derive the two-ray integer-level test and a uniform tail
bound. These yield the exclusions, the exceptional-family criterion,
and open BS regions outside GGC. We then study the geometry of the
skewness sections and the bands that accumulate near index one.

\subsection{The phase test and an explicit tail}

For $0<a<1$ and $0<\theta<\pi$ let
\[
                   \Phi_{a,\theta}(r)=\pi^{-1}\Ima\psi_a(re^{i\theta}).
\]
The continuous logarithm is fixed by Lemma~\ref{lem:WSfactor}.
Theorem~\ref{thm:phase-framework} and the analyticity of the interior
free stable densities give the exact equivalence
\begin{equation}\label{eq:mainBScriterion}
 \begin{split}
 X_{a,\rho}\text{ is strictly BS}\quad\Longleftrightarrow\quad
 &\text{there are no }0<u<v\text{ and }m\in\N\text{ with}\\
 &\Phi_{a,\theta}(u)>m>\Phi_{a,\theta}(v),\\
 &\hspace{25mm}\theta\in\{\pi\rho,\pi(1-\rho)\}.
 \end{split}
\end{equation}
Indeed each phase starts at zero and tends to infinity on a proper
ray, by \eqref{eq:WSphasebound} and $b_a>0$. Thus every integer
level is eventually crossed upwards, and at most one change of sign
is equivalent to the absence of any subsequent downward crossing.

\begin{lemma}[A whole-ray derivative bound]\label{lem:belltail}
For every $0<a<1$, $r>0$ and $0<\theta<\pi$,
\begin{equation}\label{eq:belltail}
 \Ima H_a(re^{i\theta})\ge b_a r\sin\theta-\tan(\theta/2).
\end{equation}
In particular $\Phi_{a,\theta}'(r)>0$ when
$b_a r(1+\cos\theta)>1$.
\end{lemma}
\begin{proof}
The bounded imaginary part in \eqref{eq:WSphasebound} gives a
bounded-density Herglotz representation
\[
 \psi_a(z)-b_a z=\int_0^\infty\frac{z\phi(t)}{t(z+t)}\dd t,
                   \qquad 0\le\phi(t)\le2.
\]
There is no singular part: the imaginary part of the holomorphic
function is bounded in the upper half-plane. The constant is zero
by $\psi_a(0)=0$. Differentiation on compact slit subsets yields
$H_a(z)-b_a z=\int z\phi(t)(z+t)^{-2}\dd t$.
After $t=ru$, the imaginary kernel is
\[
 \Ima\frac{e^{i\theta}}{(u+e^{i\theta})^2}
             =\frac{\sin\theta(u^2-1)}{|u+e^{i\theta}|^4}.
\]
It is negative only on $0<u<1$. Using $\phi\le2$ there and
$\phi\ge0$ elsewhere bounds the integral from below by
\[
 2\Ima\int_0^1\frac{e^{i\theta}}{(u+e^{i\theta})^2}\dd u
                         =-\tan(\theta/2).
\]
This proves the assertion, including all radii beyond the stated cutoff.
\end{proof}

The phase test permits rigorous numerical witnesses without a
numerical logarithm-unwrapping assumption. Put $\beta=1-a$,
$T=\beta r^a$, $\eta=\pi(1-a\rho)$ and
$G_\beta(t)=e^{-t/\beta}W_a(t/\beta)$, with $t=Te^{-i\eta}$.
A computed candidate is
\begin{equation}\label{eq:bellbranch}
 \Phi_{a,\pi\rho}(r)=\frac{T\sin\eta}{\pi\beta}
                    -\frac{\operatorname{Arg}G_\beta(t)}\pi+2k.
\end{equation}
There is exactly one integer lift satisfying
\[
 0<\Phi_{a,\pi\rho}(r)-\frac{b_a r\sin(\pi\rho)}\pi<2\rho.
\]
Its interval has length less than two, so strict interval checks select
the correct branch. An inconclusive check is not accepted as a phase
value. The retained-circle Hankel evaluator, including both banks and
their tails, is described in the appendix.

\subsection{Exclusion above one and the exceptional family}

For $a>1$, the holomorphic characteristic function
\eqref{cf} vanishes at
$t=\lambda_n^{1/a}e^{i\pi(\rho-1/2)}$. These points belong to the
open right half-plane at every admissible skewness. By
\cite[Remark 1.2(b) and Theorem 1.3]{KS}, a weakly bell-shaped
probability law has a zero-free holomorphic characteristic transform
there. The identity theorem proves the contradiction. This exclusion
does not use either numerical cutoff. At one the interior strictly
stable laws are Cauchy. Below one the endpoint densities are
whale-shaped by Hasebe--Simon--Wang, and hence weakly BS by
\cite[Theorem 1.13]{KS}; they are not strictly BS.

For the exceptional family scale and reflect to $|B|=1$ and put
$\ell=A/(\pi|B|)$. The explicit L\'evy density in
\cite[Theorem 3 and Remark 7]{HSW} has, besides its Cauchy part,
the kernel
\[
                \frac1x-\sum_{n\ge2}e^{-nx}.
\]
The Laplace densities of the two L\'evy densities are therefore
\begin{equation}\label{eq:exceptional-phase}
 \ell u,\qquad (\ell+1)u-N(u),\qquad
                  N(u)=\#\{n\ge2:n\le u\},\quad u>0.
\end{equation}
At an integer $n\ge2$, the second function drops from
$\ell n+2$ to $\ell n+1$. If $\ell n$ is nonintegral, an integer
level lies strictly between these two limits, violating the level
condition in \cite[Theorems 1.1 and 1.3]{KS}. Values at the single
jump point do not remove the strict inequalities on its two sides.
Consequently $2\ell$ and $3\ell$ must both be integers, which forces
$\ell$ to be an integer. Conversely, at integer $\ell\ge0$ every
downward jump lies between consecutive integer levels; between jumps
the function increases, and successive post-jump minima do not
decrease. Each integer has at most one sign change. The other side
is linear. This proves the exact weak BS classification. Cauchy
convolution gives a smooth density for $A>0$, hence strict BS; $A=0$
is whale-shaped. This supplies the converse to
\cite[Theorem 4(d)]{HSWjournal}.

All these exceptional laws are SD: after unit scaling, the derivative
of the non-Cauchy kernel is
\[
 -x^{-2}+\frac{e^x}{(e^x-1)^2}-e^{-x}<0,
\]
since $2\sinh(x/2)>x$. Adding the Cauchy kernel preserves this sign.
For $B\ne0$ the jumps in \eqref{eq:exceptional-phase} preclude GGC,
equivalently by uniqueness of the Laplace spectral measure. This also
recovers the known non-GGC conclusion in \cite[Remark 7]{HSW}.

\subsection{Bell-shape beyond GGC}

\begin{proposition}[Noninteger contacts leave room for bell-shape]
\label{prop:nonintegercontact}
Consider a parameter family satisfying
Theorem~\ref{thm:phase-framework}, with phases starting at zero and
tending to infinity. Suppose every decreasing part of each phase is
contained in finitely many disjoint compact intervals, the phase on
each such interval is in a single open integer strip $(m,m+1)$,
and the phase derivative is positive on their complement. Then the
law is weakly bell-shaped, and strictly so if its density is smooth.
These conditions are stable under parameter perturbation whenever
the strict strip and derivative bounds are locally uniform, including
uniform controls at zero and infinity.
\end{proposition}
\begin{proof}
No interval containing a decreasing part contains an integer level.
Between these intervals each integer passage is upward. Since the
phase starts below each positive integer and ends above it, there is
exactly one change of sign for every level. Apply
Theorem~\ref{thm:phase-framework}. Strict margins on the finitely
many compact pieces, and the stated controls at both ends, persist
under small parameter perturbations.
\end{proof}

At a GGC boundary with finitely many contacts, if none of the contact
phase values is an integer, take small disjoint cores around them.
The phase stays in an open integer strip in each core. Strict
outside-core GGC positivity and the end estimates then imply a BS
neighborhood, even if the radial derivative becomes negative inside
a core. This gives a general explanation for the separation between
GGC and bell-shape.

The following examples are independently certified:
\begin{equation}\label{eq:BSnonGGCexamples}
 (a,\rho)=
 \left(\frac{99}{100},\frac{9869504901}{10^{10}}\right),\quad
 \left(\frac{19}{20},\frac{99340401760}{10^{11}}\right),\quad
 \left(\frac9{10},\frac{99993759565}{10^{11}}\right).
\end{equation}
For the upper ray the respective compact $T$-cores are
$[2.005,2.011]$, $[2.06,2.10]$ and $[2.99,3.12]$. Their phase
strips are $(4,5)$, $(1,2)$ and $(1,2)$.
The complete GGC slice certificates give strict derivative positivity
at every radius outside these cores, and a strict negative derivative
inside at the listed skewness. The three additional whole-core
phase enclosures are recomputed by
\path{certify_bell_beyond_ggc.py}\ \texttt{verify}, with the correct branch
fixed by \eqref{eq:bellbranch}. The opposite ray has angle below
$\pi/2$ and is strictly increasing by symmetric GGC and sector
interpolation. Proposition~\ref{prop:nonintegercontact} proves strict
BS and non-GGC. The strict witnesses and locally uniform end estimates
give nonempty open neighborhoods with the same properties.

For comparison, at $a=999/1000$, $\rho=1999/2000$, the same
directed phase evaluator gives
\[
 \Phi(T=29/10)>3.30774>3>2.69471>\Phi(T=31/10).
\]
Here $T=\beta r^a$ is increasing with radius, so this is a strict
non-BS witness. Its reflected parameter is also non-BS.
This statement concerns all orders of the density derivatives through
the characterization theorem, rather than a finite derivative plot.

\subsection{Endpoint bands}

\begin{proposition}[Strict BS next to each one-sided law]\label{prop:BSendpoints}
For each $0<a<1$ there is $\eta(a)>0$ such that
$X_{a,\rho}$ is strictly bell-shaped when
$0<\rho<\eta(a)$ or $1-\eta(a)<\rho<1$.
The assertion is locally uniform in $a$ on $(0,1)$.
\end{proposition}
\begin{proof}
The GGC theorem handles $a\le4/5$. In the remaining range put
$\beta=1-a$ and continue $L_a$ to the upper negative boundary.
Euler reflection gives the entire series, in $t=r^a$,
\begin{equation}\label{eq:cut-sign-series}
 \Ima L_a(-r+i0)=\sum_{n\ge1}
   \frac{\Gamma(\beta n-1)\sin^2(\pi\beta n)}{\pi n!}t^n.
\end{equation}
Removable Gamma factors are interpreted by continuity. The nonzero
coefficients are negative before $\beta n=1$ and positive after it.
Let $m$ be the largest integer strictly less than $1/\beta$.
After division by $t^m$, every derivative coefficient is nonnegative
and at least one is positive. The quotient starts negative and tends
to positive infinity. Thus \eqref{eq:cut-sign-series} has exactly
one positive zero $t_0$, with positive derivative.

There is no zero of $L_a$ on this cut. Such a zero could only be
at $r_0=t_0^{1/a}$ and would be simple. The bound
$0\le\Phi_{a,\pi}\le2$ and the signs in
\eqref{eq:cut-sign-series} place the phase in $(0,1)$ before
$r_0$ and $(1,2)$ after it. But along a small upper semicircle
about a simple zero, $-\log L_a$ decreases its imaginary part by
$\pi$ in this direction. This contradicts the required increase.
Hence $L_a(-r_0)<0$, $\Phi_{a,\pi}(r_0)=1$, and
$\Phi_{a,\pi}'(r_0)>0$. This is the only integer crossing on the
boundary, and it is transverse.

We need a tail estimate uniform up to that boundary. Choose an integer
$N$ with $\beta N>1$, let $E_N$ be the exponential minus its first
$N$ Taylor terms, and put
\[
 J_N(z)=\int_0^\infty e^{-u}u^{-2}E_N(zu^\beta)\dd u.
\]
Both endpoints converge, and reflection gives exactly
\begin{equation}\label{eq:regularizedWright}
 W_a(z)=P_{N-1}(z)+\frac{i}{2\pi}
                 \{J_N(ze^{i\pi\beta})-J_N(ze^{-i\pi\beta})\}.
\end{equation}
For $s=re^{i(\pi-\delta)}$, the first integral's argument is
$r^ae^{-ia\delta}$. Rotate $u=e^{-i\delta}v$.
The saddle of $-v+r^av^\beta$ is
$v_0=\beta^{1/a}r$, its maximum is $b_a r$ and its second
derivative is $-a/v_0$. For small complex $\delta$ the Gaussian
expansion, with fixed relative saddle neighborhood, gives
\[
 J_N(r^ae^{-ia\delta})=
 \sqrt{2\pi/a}\,v_0^{-3/2}e^{3i\delta/2}
          e^{b_a re^{-i\delta}}(1+O(r^{-1})).
\]
Strict concavity gives an exponential gap off that neighborhood.
The subtractions make the small arc vanish; their contributions
are polynomial or $\exp(O(r^a))$, hence smaller than the saddle.
For the second integral, the largest real exponent is at most
$b_a r\max(\cos(2\pi\beta+a\delta),0)^{1/a}$, separated
strictly from $b_a r\cos\delta$ for sufficiently small $\delta$.
These estimates, first on a slightly larger wedge, also permit
Cauchy differentiation of the normalized remainder.
Thus, with $C_a=\beta^{-3/(2a)}/\sqrt{2\pi a}$,
\begin{equation}\label{eq:BScut-asymptotic}
 L_a(s)=C_a e^{-b_a s}s^{-3/2}(1+O(r^{-1})),\qquad
 \psi_a'(s)=b_a+\frac3{2s}+O(r^{-2}),
\end{equation}
uniformly for $0\le\delta\le\delta_0$, on the continuation from
the upper slit. The phase branch is fixed by
\eqref{eq:WSphasebound}: at $\delta=0$ its limit is $3/2$.

It follows that, for some $C,R$,
\begin{align*}
 \left|\Phi_{a,\pi-\delta}(r)-\frac{b_a r\sin\delta}\pi
                        -\frac32(1-\delta/\pi)\right|&\le C/r,\\
 \left|\Phi_{a,\pi-\delta}'(r)-b_a\sin\delta/\pi\right|&\le C/r^2.
\end{align*}
Take $\delta_0<\pi/12$, $C/R<1/16$ and $R>4C$.
For $r\ge R$ set $D=b_a r\sin\delta/\pi$. If $D\le1/4$,
the phase lies strictly between one and two. If $D\ge1/4$,
its derivative is at least $1/(4r)-C/r^2>0$.
For $\delta$ small, $D(R)<1/4$. Thus every integer at least two
is crossed exactly once in the increasing tail, and level one
is never reached there.

On the remaining compact radii, isolate the transverse boundary
crossing and use continuity. Away from it the boundary phase has
positive distance from every integer; the origin Wright series
controls a uniform neighborhood of zero. Small $\delta$ therefore
preserves just the single upward crossing of one. The opposite
ray has angle $\delta<\pi/2$ and is increasing by symmetric GGC.
The criterion \eqref{eq:mainBScriterion} proves the result.
All constants and the integer $N$ can be chosen on a compact
neighborhood of a fixed $a$; at $a=4/5$ the same estimates overlap
the GGC range. This proves local uniformity.
\end{proof}

\subsection{Finite components and boundary contacts}
We use two standard notions from real analytic geometry. A semianalytic
set is locally a finite union of sets described by finitely many real
analytic equalities and inequalities. A subanalytic set is locally a
projection of a relatively compact semianalytic set; see
\cite[Sections 2 and 3]{BM}. These notions will be applied only on
compact parameter and radius charts.

\begin{proposition}[Finite geometry on compact index ranges]\label{prop:BSfinite}
For a fixed $0<a<1$, the BS section is a finite union of relatively
closed intervals in $(0,1)$ and possibly isolated points. Its number
of connected components is locally bounded as a function of $a$.
At every interior boundary skewness there is a finite nonzero radius
and an integer $m\ge1$ such that, on one of the two rays,
\begin{equation}\label{eq:BSstationarycontact}
                  \Phi_{a,\theta}(r)=m,\qquad
                  \partial_r\Phi_{a,\theta}(r)=0.
\end{equation}
\end{proposition}
\begin{proof}
Fix a compact index interval inside $(0,1)$. The locally uniform
endpoint bands restrict all possible failures to
$\rho\in[\eta,1-\eta]$ for some $\eta>0$.
On this compact parameter set the Wright expansion gives a uniform
positive derivative near zero, and Lemma~\ref{lem:belltail} gives
a uniform positive derivative beyond a finite radius.
Only $r\in[r_-,r_+]$ can therefore participate in a downward crossing.
The phases are bounded there, so only finitely many positive integers
$m\le M$ need to be tested.

The phase is jointly real analytic in $a,\rho,r$ on a neighborhood
of this compact set. For each of the two rays and each $m\le M$,
the strict-witness set
\[
 \{(a,\rho,u,v):r_-\le u<v\le r_+,\quad
                    \Phi(u)>m>\Phi(v)\}
\]
is relatively compact and semianalytic. Its projection onto $(a,\rho)$
is subanalytic, and their finite union is exactly the non-BS set.
The complement is subanalytic by the complement theorem. Compact
one-dimensional subanalytic sets have finitely many components, and
the fiber component counts are locally bounded; see
\cite[Definition 3.1, Theorems 3.10 and 3.14]{BM}.
Strict witnesses persist, so the BS section is relatively closed.
Adding the endpoint bands proves the stated form.

If no contact \eqref{eq:BSstationarycontact} existed at a boundary,
all the finitely many compact-range integer crossings would be
transverse and upward. The implicit function theorem and compactness
would preserve them, as well as all intervening integer strips, in a
parameter neighborhood. This contradicts boundary status.
The contact condition is necessary; a local contact need not be a
global boundary.
\end{proof}

For a fixed parameter, an equivalent finite test lists the maximal
decreasing runs $(u_j,v_j)$ of each phase in the compact range and
asks that
\[
                         (\Phi(v_j),\Phi(u_j))\cap\N=\varnothing.
\]
Negative derivative intervals must be joined across an isolated zero
if no positive derivative interval separates them; otherwise an odd
higher-order downward crossing could be missed. Equality to an integer
at an extremum is permitted: a tangency is not a sign change.
This finite reduction does not locate all parameter boundaries.

Proposition~\ref{prop:BSendpoints}, the symmetric GGC law, and the
strict non-BS witness at $a=999/1000$, $\rho=1999/2000$ imply at least
three connected components at $a=999/1000$. Thus the BS section
need not have the central-interval form of the GGC section.

\subsection{A quantization obstruction near one}

Suppose $a_j\uparrow1$, $\beta_j=1-a_j$ and
$\min(\rho_j,1-\rho_j)/\beta_j\to\ell<\infty$.
If all these laws are weakly BS, then
\begin{equation}\label{eq:BSquantization}
                               \ell\in\{0,1,2,\ldots\}.
\end{equation}
Indeed the Cauchy factorization and the affine endpoint limit give,
after reflection if necessary,
\[
 \frac{\beta_j^{\beta_j}-X_{a_j,1-\min(\rho_j,1-\rho_j)}}{\beta_j}
                    \ \Longrightarrow\ T+\pi\ell C.
\]
The positive-law endpoint limit is the exceptional-law limit in
\cite[Section 2.4, (15)]{HSW}, also recovered from the compact Hankel
limit in the appendix. Weak BS is affine invariant and closed under
weak convergence \cite[Lemma 3.1]{KS}. The exceptional classification
therefore gives \eqref{eq:BSquantization}. Uniformly on a compact set
of noninteger ratios, this excludes BS for all sufficiently small
$\beta$. This is a necessary obstruction, not a full classification
or a claim that every integer-ratio curve is admissible.

\subsection{Integer-ratio bands and an unbounded number of components}

The quantization obstruction has a partial converse with a uniform
width. Only a qualitative eventual statement is needed here.

\begin{proposition}\label{prop:integerbands}
For every integer $\ell\ge1$ there are $\beta_\ell,k_\ell>0$ such that,
whenever $0<\beta<\beta_\ell$, $a=1-\beta$, and
\begin{equation}\label{eq:integerbands}
 |\pi(1-\rho)-\delta_\ell(\beta)|\le k_\ell\beta^2,\qquad
 \delta_\ell(\beta)=
 \arctan\frac{\ell\sin c\cos c}{1+\ell\sin^2c},\quad
 c=\frac{\pi\beta}{1-\beta},
\end{equation}
the law $X_{a,\rho}$ is strictly BS and is not GGC.
The arctangent is its small positive branch, and
$\delta_\ell(\beta)/\pi=\ell\beta+\ell\beta^2+O_\ell(\beta^3)$.
Reflection gives the other band. Consequently the number of BS
components tends to infinity as $a\uparrow1$.
No explicit value of $\beta_\ell$, optimal width, or exact component
count is asserted.
\end{proposition}

The required estimate must keep the two saddles together. Separate
fixed-index Wright expansions would not control their cancellation.

\begin{lemma}[Uniform two-saddle estimate]\label{lem:twosaddle}
Let $0<\beta\le1/10$, $a=1-\beta$, $N=\lceil2/\beta\rceil$,
$E_N(z)=e^z-\sum_{k<N}z^k/k!$, and
\[
 J_N(z)=\int_0^\infty e^{-u}u^{-2}E_N(zu^\beta)\dd u.
\]
There are constants $C,V_0,\epsilon>0$, independent of $\beta$, such
that, for $|v|\ge V_0$ and $|\arg v|\le\epsilon$,
\begin{equation}\label{eq:uniformamplitude}
\begin{gathered}
 J_N(v^a/\beta)=\sqrt{2\pi/a}\,v^{-3/2}e^{av/\beta}A_\beta(v),\\
 |A_\beta-1|\le C/|v|,\qquad
 |(\log A_\beta)^{(j)}|\le C|v|^{-j-1}\quad(j=1,2).
\end{gathered}
\end{equation}
The amplitude is holomorphic in $v$ and positive on the positive ray.
For $s=re^{i(\pi-\delta)}$, $\delta=O(\beta)$, put
\[
 v=\beta^{1/a}r,\quad R=av/\beta,\quad
 x=R\{\sin(\delta+2c)-\sin\delta\}-3c,\quad
 \kappa=\tan(\delta+c),\quad q=e^{-\kappa(x+3c)}.
\]
Then, uniformly for real $v\ge V_0$,
\begin{equation}\label{eq:twosaddlebell}
 L_a(s)=\frac{i}{2\pi}J_N(r^ae^{-ia\delta})
                \{1-qe^{-ix+e_\beta(v)}\},\qquad
 |e_\beta(v)|\le C\beta/v,\quad |e_\beta'(v)|\le C\beta/v^2.
\end{equation}
The constants in the last statement can depend on a fixed bound for
$\delta/\beta$. No parameter derivative across a jump of $N$ is used.
\end{lemma}
\begin{proof}
The regularization makes the integral entire, since $\beta N\ge2$.
Rotating $u=vw$ gives the normalized phase
\[
 f_\beta(w)=w-1-\frac{w^\beta-1}{\beta},\qquad
 f_0(w)=w-1-\log w.
\]
On $[1/2,2]$ it has its unique minimum at one, second derivative
$a$, uniformly bounded higher derivatives, and a uniform lower
bound on its second derivative. The local Gaussian expansion gives
\eqref{eq:uniformamplitude}, provided the two ends and the polynomial
subtractions are controlled uniformly.

Write $R_0=|v|$, $w_0=(8/R_0)^{1/\beta}$ and
$p=\beta N\in[2,2+\beta]$, taking $V_0$ large and
$\cos\epsilon>3/4$. The exact Taylor remainder
\[
 |E_N(z)|\le |z|^N e^{\max(\Rea z,0)}/N!
\]
bounds the normalized integral on $(0,w_0)$ by an algebraic factor
times
\[
 \exp\{[\log R_0+(p-1)\log8+p(1-\log p)+8-a\Rea v]/\beta\}.
\]
This is $O(e^{-c_0R_0/\beta})$. On $[w_0,1/2]$ the logarithmic
derivative of $w^{-2}e^{-\Rea v f_\beta(w)}$ has the sign of
$\Rea v(w^\beta-w)-2$. Concavity of $w^\beta-w$ reduces positivity
to the two endpoints: $R_0(w_0^\beta-w_0)\ge7$ for large $V_0$,
while $2^{-\beta}-1/2>0.43$. Hence this integral is $O(e^{-c_0R_0})$.
On $[2,\infty)$ the uniformly positive derivative of $f_\beta$
gives the same bound.

To estimate the subtractions on $[w_0,1]$, use
\[
 \int_{w_0}^1 w^{\beta k-2}\dd w
 \le\log(1/w_0)\max(1,w_0^{\beta k-1}).
\]
Their coefficient sums are bounded by
$N(\mathrm eR_0/p)^{p/\beta}$ and
$(R_0/8)^{1/\beta}e^{8/\beta}$, respectively. On $[1,\infty)$
use $w^{\beta k-2}\le1+w^{1/10}$ and the factor $e^{-\Rea v w}$.
After division by $e^{a\Rea v/\beta}$ all these terms are
$O(e^{-c_0R_0/\beta})$. Factors polynomial in $1/\beta,R_0,\log R_0$
are absorbed by a smaller $c_0$. This proves the uniform expansion.
Prove it first on a slightly larger sector; Cauchy estimates on
relative disks give both logarithmic derivative bounds.
In particular, for small real $d_1,d_2$,
\[
 |\Ima\log A_\beta(ve^{-id_1})|\le C|d_1|/v,\qquad
 |\log A_\beta(ve^{-id_2})-\log A_\beta(ve^{-id_1})|
                                      \le C|d_2-d_1|/v,
\]
and their $v$ derivatives gain a factor $1/v$.

Apply the exact reflection identity \eqref{eq:regularizedWright}.
The two saddle coordinates are $ve^{-i\delta}$ and
$ve^{-i(\delta+2c)}$. Their exponential quotient is $qe^{-ix}$.
The preceding amplitude difference is $O(\beta/v)$.
The reciprocal-Gamma coefficients in the polynomial $P_{N-1}$
lie in a fixed compact range, because $0\le\beta k\le2+\beta$.
The same finite-sum estimate bounds that polynomial relative to
the first saddle by $e^{-c_0v/\beta}$. It is exponentially small
also relative to $q$, since $-\log q=O(\beta v)$. It can therefore
be absorbed into the exponent $e_\beta$. The estimates on a larger
sector and Cauchy's formula give its derivative bound as well.
This proves \eqref{eq:twosaddlebell}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:integerbands}]
We treat three radial ranges and then the perturbation of the center.
All constants in this proof may depend on the fixed integer $\ell$.
Use the variable $T=\beta r^a=v^a$.

\emph{Bounded radii.}
The compact Hankel expansion gives
$G_\beta(t)=e^{-t/\beta}W_a(t/\beta)\to1/\Gamma(2-t)$
holomorphically. Near each of its finitely many zeros $n\ge2$
in a fixed compact range, write
$G_\beta(t)=(t-\zeta_n(\beta))A_n(t,\beta)$, with
$\zeta_n(\beta)=n+O(\beta)$ real and $A_n$ analytic and nonzero.
For $\delta=\pi\ell\beta+O(\beta^2)$ the phase is a smoothed
unit drop about $\ell n+3/2$, plus an increasing linear term.
The elementary argument of $t-\zeta_n$ bounds the smaller distance
to $\ell n+1,\ell n+2$ from below by a positive constant times
\[
 |T-\zeta_n|+\frac{\beta}{|T-\zeta_n|+\beta},
\]
on a fixed sufficiently small neighborhood, up to an $O(\beta)$
error. Its minimum is of order $\sqrt\beta$, so the whole
neighborhood remains in the open integer strip.
On the compact complement, the phase derivatives converge uniformly
to $\ell+1>0$. The origin follows either from the same formula at
zero or from its first Wright coefficient. Thus bounded radii admit
a cover by increasing pieces and open integer strips.

\emph{The large-radius center.}
Equation \eqref{eq:integerbands} at equality in its center is equivalent to
\[
 \frac{2\sin\delta}{\sin(\delta+2c)-\sin\delta}=\ell.
\]
The logarithm of \eqref{eq:twosaddlebell} then yields the model phase
\begin{equation}\label{eq:integerphase}
 \Phi=\frac{\ell x}{2\pi}+\frac32
                   -\frac{\Arg(1-qe^{-ix})}{\pi}
                   +O(\beta^3)+O(\beta/v),
\end{equation}
together with a perturbation of size $O(\beta/v)$ in the exponent
of $qe^{-ix}$. The constant error uses
$\ell c-\delta_\ell=O(\beta^3)$, not merely $O(\beta^2)$.

Write $x=2\pi n+u$, $|u|\le\pi$, and put $u_0=\pi/(\ell+1)$.
On $|u|\le u_0$, the model lies in $(\ell n+1,\ell n+2)$
with smaller distance at least
\begin{equation}\label{eq:integermargin}
 c_\ell\min\left(1,\ |u|+\frac{1-q}{|u|+1-q}\right).
\end{equation}
To see this for $u\ge0$, set $A=\Arg(1-qe^{-iu})$.
Then $0\le A\le(\pi-u)/2$ and
$\pi/2-A=\arctan((1-q\cos u)/(q\sin u))$.
These bound the lower distance by constant multiples of $u$ and
$\min(1,(1-q)/u)$, while the upper distance is at least
$1/[2(\ell+1)]$. Reflection handles negative $u$.

Here $1-q\asymp\min(1,\beta v)$ and
$|1-qe^{-iu}|\ge c(|u|+1-q)$.
If $w=\beta v\le1$, the exponent error relative to
\eqref{eq:integermargin} is $O(v^{-2})$, since
\[
 (|u|+w)\left(|u|+\frac{w}{|u|+w}\right)\ge w.
\]
For $w\ge1$ the margin is bounded below and the error is
$O(\beta/v)$. The additive terms in \eqref{eq:integerphase}
are smaller than $c\min(1,\sqrt{\beta v})$. Increase $V_0$ first,
then decrease $\beta$, to preserve each strip.

Outside these cores,
\[
 \frac{\dd}{\dd x}\Arg(1-qe^{-ix})
 =\frac{q\cos u-q^2-\kappa q\sin u}{1-2q\cos u+q^2}.
\]
For $\cos u\ge0$ the first quotient is at most
$(\csc|u|-1)/2$, and for $\cos u\le0$ it is at most zero.
The term with $\kappa$ is $O_\ell(\beta)$. Thus, using
$\sin u_0\ge2/(\ell+1)$, the derivative of the model phase
is at least $(\ell+1)/(4\pi)+o(1)>0$.
The differentiated amplitude errors are uniformly smaller.

There is no unproved logarithm lift in this argument.
The exponent bound gives
$|qe^{e_\beta}|\le e^{-c_\ell\beta v+C\beta/v}<1$
after increasing $V_0$. Hence
\[
 |\Arg(1-qe^{-ix+e_\beta})|
             \le\pi/2-c_\ell\min(1,\sqrt{\beta v}).
\]
Together with the amplitude argument bound, this puts the phase
after removal of its drift strictly inside $(0,2\rho)$.
The exact bound \eqref{eq:WSphasebound}, whose interval has length
less than two, fixes the lift uniquely.

\emph{Width and the infinite tail.}
For $|\delta-\delta_\ell|\le k_\ell\beta^2$, the effective ratio
in the drift-frequency identity is $\ell+O(k_\ell\beta)$.
On $V_0\le v\le M_\ell/\beta$ this changes the phase by at most
$C_\ell k_\ell\beta v$. Relative to the least strip margin its
size is bounded by
$C_\ell k_\ell\max(\sqrt{M_\ell},M_\ell)$.
Choose $k_\ell$ small; the positive-derivative pieces are stable as
well. On $v\ge M_\ell/\beta$, Lemma~\ref{lem:belltail} gives
positive derivative once
\[
            (av/\beta)(1-\cos\delta)>1.
\]
A sufficiently large fixed $M_\ell$ works because
$\delta/(\pi\beta)\to\ell>0$.
The bounded-radius argument absorbs the same perturbation.
The opposite ray has angle $\delta<\pi/2$ and has positive
derivative by the symmetric GGC result and sector interpolation.
The whole-ray integer criterion proves strict BS.
The simple-zero expansion at $T=2$ supplies two radii with a
strictly decreasing phase, so none of these laws is GGC.

Finally fix any $K$. Take the minimum of the thresholds for
$\ell=1,\ldots,K$ and for the $K+1$ half-integer exclusions
in \eqref{eq:BSquantization}. The endpoint band, the $K$ integer
bands, and the central GGC band are separated by these non-BS
points. Reflection yields at least $2K+3$ BS components for every
sufficiently small $\beta$. Since $K$ was arbitrary, their number
tends to infinity, consistently with finiteness at each fixed index.
\end{proof}

The arguments in this section prove Theorem~\ref{thm:mainBS}.

\section{Consequences and computational dependencies}
\label{sec:certificates}

Within the strictly free stable family the results give a strict
hierarchy, with weak bell-shape understood as a property of laws:
\begin{equation}\label{eq:strict-hierarchy}
 \GGC\ \subsetneq\ \text{weakly BS}\ \subsetneq\ \SD\ \subsetneq\ \ID.
\end{equation}
The first inclusion is the general Thorin consequence of the phase
criterion and is strict by \eqref{eq:BSnonGGCexamples}. Every weakly
BS member has index at most one, hence is SD by
Theorem~\ref{thm:mainSD}. The law $X_{6/5,5/6}$ is SD but not weakly
BS, while $X_{3/2,2/3}$ is ID but not SD. Both assertions follow
directly from the two cutoff brackets and the extremal endpoint
classification. The middle inclusion in \eqref{eq:strict-hierarchy}
is a conclusion about this family, not a general implication for
arbitrary probability laws.

\subsection{Boundary scales near index one}

\begin{corollary}[Different boundary scales at index one]\label{cor:three-scales}
With $\varepsilon,\beta\downarrow0$,
\begin{align*}
 r(1+\varepsilon)&=\frac12+2\varepsilon+
       C_{\ID}\varepsilon^2+o(\varepsilon^2),\\
 s(1+\varepsilon)&=\frac12+
       \sqrt{\frac{3\sqrt3}{4\pi}}\sqrt\varepsilon+o(\sqrt\varepsilon),\\
 g(1-\beta)&=\frac{\sqrt\beta}{\pi\sqrt2}-\beta
       +\frac{2\pi^2+13}{12\pi\sqrt2}\beta^{3/2}
       -\beta^2+O(\beta^{5/2}),
\end{align*}
where
\[
 C_{\ID}=2\log(2\pi)-12\pi^2+
     2\int_0^\infty\frac{v^2}{4\pi^2+v^2}
                         \frac{e^{-2v}}{1-e^{-v}}\dd v
        =-114.740012808536\ldots.
\]
The ID and GGC contacts are each uniquely controlling for sufficiently
small positive parameters in these expansions. No common numerical
smallness threshold is claimed.
\end{corollary}
\begin{proof}
The ID expansion and its uniform spectral argument are
Theorem~\ref{IDsecondorder}; the GGC expansion, including its
whole-radius localization, is Theorem~\ref{GGCsharpendpoint}.
The SD assertion is \eqref{eq:mainSDasymptotic}.
\end{proof}

\subsection{Convolution powers and classical embeddings}

The ID domain is exactly the domain admitting a classical L\'evy
process with one-time law $X_{a,\rho}$. The SD domain is the smaller
domain admitting the corresponding stationary Ornstein--Uhlenbeck
representation with scalar positive mean reversion; the standard
equivalence is \cite[Theorems 17.5 and 17.9]{SatoBook}.
For every $1<a<\astSD$, the nonempty region
$r(a)\le\rho<s(a)$ on the upper half, and its reflection, gives
classically and freely ID laws which are not classically SD.
At $a=\astID$ the only ID laws already fail SD because their
nonnegative kernel has a finite positive zero and a positive tail.

There is also an explicit construction at every SD parameter.
For unit mean reversion, the background driving L\'evy process $Z$
in the stationary equation $\dd U_t=-U_t\dd t+\dd Z_t$ has
L\'evy measure
\begin{equation}\label{eq:OUdriver}
 \nu_Z(\dd x)=-k_+'(x)\mathbf1_{\{x>0\}}\dd x
             -k_-'(-x)\mathbf1_{\{x<0\}}\dd x.
\end{equation}
Indeed the stationary stochastic integral
$\int_0^\infty e^{-t}\dd Z_t$ transforms its positive-side density
$n_+$ into
\[
 \int_0^\infty e^t n_+(e^t x)\dd t
       =\frac1x\int_x^\infty n_+(y)\dd y=\frac{k_+(x)}x,
\]
and likewise on the negative side. The zero limit of the kernels
at infinity justifies the last identity. The drift is chosen by the
usual compensated L\'evy formula. Thus the same derivative tests used
in the classification give nonnegative driving densities; a failed
SD test rules out this stationary representation.

The complete GGC classification also characterizes the laws whose
\emph{every classical convolution power} is weakly bell-shaped,
by \cite[Corollary 1.5]{KS}. In particular the strictly BS,
non-GGC examples \eqref{eq:BSnonGGCexamples} have a classical
integer convolution power which fails bell-shape. This is a concrete
distinction between bell-shape of one distribution and preservation
of bell-shape along its entire convolution semigroup.
This implication is constructive in the phase framework.
If $P(u)>P(v)$ for $u<v$, any integer $n$ with
$n(P(u)-P(v))>1$ places an integer level strictly between
$nP(v)$ and $nP(u)$. The spectral phase of the $n$th convolution
power is $nP$, so that power fails the integer-level criterion.
Conversely, nondecreasing $P$ remains nondecreasing after multiplication
by every positive real time.

The framework in Section~\ref{sec:framework} is a synthesis of
L\'evy-kernel, Pick-function and integer-level criteria. The
characterization of general bell-shaped functions belongs to
Kwa\'snicki--Simon; the contribution here is its compatible use with
the ID, GGC and SD ray tests, and the global contact and tail arguments
needed for the free stable family.

\subsection{What the finite certificates establish}

A certificate is a finite binary partition of an explicitly specified
rational parameter box, or an exact list of root brackets and moment
remainders. Verification reconstructs the partition from its roots,
checks that both children exhaust each parent, and recomputes the
required interval inequality on every leaf. It does not rely on a
saved decimal value. Integration is carried out with directed complex
ball arithmetic and analytic quadrature, with an explicit independent
bound for every omitted contour piece; see \cite{ArbIntegration}.
Analyticity flags are forwarded to logarithms in the quadrature
callbacks. Root completeness uses moments or argument principles,
never a finite sign scan alone.

The finite computational inputs essential to the main classification
statements can be organized as follows. Counts refer to accepted
whole-box inequalities, not sampled points.
\begingroup\small
\begin{longtable}{>{\raggedright\arraybackslash}p{.27\textwidth}
>{\raggedright\arraybackslash}p{.22\textwidth}
>{\raggedright\arraybackslash}p{.39\textwidth}}
\toprule
Assertion & Finite cover & Analytic completion\\
\midrule
\endhead
\bottomrule
\endfoot
Uniform GGC through $4/5$ & 20,261 compact leaves &
Kanter series at zero and the uniform tail beyond radius 500\\
Symmetric GGC below one & 720 leaves &
Hankel origin and the explicit tail beyond scaled radius 200\\
Maximal ID index & 4,988 transition leaves; 36 cutoff leaves &
Convergent germs, moving roots, omitted-spectrum bounds and full-skewness exclusions\\
Positive SD below one & 291 leaves &
All-order coefficient induction and a single incomplete-Gamma tail inequality\\
Extremal SD below transition & 77 near-one and 749 continuation leaves &
Differentiated germs and full exponential/moment tails\\
SD transition and exclusion & 7,118 transition and 158 exclusion leaves &
Core convexity, origin/tail control, and an independent parameter-derivative proof\\
SD cutoff refinement & Two rational endpoints &
896-term germ with an infinite tail and the global unique-minimum theorem\\
BS outside GGC & Three whole-core phase boxes &
Previously verified whole-ray GGC slices and strict non-GGC witnesses\\
\end{longtable}
\endgroup

All filenames below are relative to the research archive containing
this manuscript directory. Run the following commands from that archive
with Python and \texttt{python-flint} installed (prefix each line with
\texttt{python}). The archived Kanter run used
\texttt{python-flint 0.9.0}; the working precisions and truncations
are specified in the individual verifiers.
The principal reproduction commands are
\begin{quote}\small\ttfamily
certify\_kanter\_optimal.py verify\\
certify\_symmetric\_ggc.py verify\\
certify\_global\_id\_cutoff.py verify\\
certify\_sd\_below\_one.py verify\\
certify\_near\_one\_extremal\_sd.py verify\\
certify\_extremal\_sd\_extension.py verify\\
certify\_sd\_transition\_global.py verify\\
certify\_sd\_transition\_alpha\_derivative.py verify\\
certify\_large\_alpha\_non\_sd.py verify\\
certify\_sd\_cutoff\_refinement.py verify\\
certify\_bell\_beyond\_ggc.py verify\\
check\_bell\_phase\_witnesses.py
\end{quote}
The mathematical specifications in the appendix and
Section~\ref{sec:SD} explain their formulas and remainder bounds.
The full archive retains the exact rational partitions, coefficient
polynomials, root certificates, programs and versioned verification
records. Files under \path{manuscript_audit_runs/} record a fresh run
of all twelve commands on 4 October 2026; all returned success, and
the original dependencies were preserved. Eight additional upstream
recomputations, recorded under \path{manuscript_dependency_runs/},
also passed: these check the exact germ generation, the remaining
endpoint ID covers, the SD transition germ, the competing ID contacts,
and the three whole-ray GGC slices used by the non-GGC BS examples.
Some commands also rerun their prerequisite covers. The archived provenance audit reports 1,069
recorded dependency hashes across 134 verification records. These are the execution records of 3--4 October 2026.
References in the appendices to successful or fresh runs refer to
those archived computations. Their saved outputs and dependency hashes
are included in the accompanying archive.
Hash consistency, numerical recomputation, and the analytic arguments
are distinct parts of the evidence.

\subsection{Scope of the assertions}

The main classification results do not assume a unique global radial
contact at every index. The explicit ID crossover in the appendix
shows why such an assumption would be false. The convergence and
strict-margin searches prove boundary computability, while remaining
silent about finite-time equality decisions for arbitrary real inputs.

The bell-shape statements proved here leave a finite contact problem
at each fixed index, but they do not solve all of those problems.
In particular, no globally earliest bell-shape cusp, exact global
component count, or complete bell-shape classification is asserted.
Unfinished exploratory covers are not inputs to any theorem in this
manuscript. These limitations concern the scope of the claims, rather
than an extrapolation from numerical evidence.

\appendix
\section{Obstructions to the Thorin property}\label{sec:technical}

The first obstruction uses zeros of the characteristic transform
above one. The second transfers a cut-phase oscillation to the positive
free stable law below one. These arguments prove necessity independently
of the positive certificates in the next two appendices.

\subsection{A zero-free obstruction for every
\texorpdfstring{\(\alpha>1\)}{alpha > 1}}
\begin{lemma}\label{zero}
An extended GGC characteristic function, restricted to \(t>0\), has a
holomorphic zero-free continuation to \(\Rea t>0\).
For \(\Psi=-\log\varphi\), that continuation satisfies
\begin{equation}\label{pr}
 \Rea\Psi'(t)\ge0,\qquad \Rea t>0.
\end{equation}
\end{lemma}
\begin{proof}
The canonical representation is
\[
 \varphi(t)=\exp\left\{iat-\frac{\sigma^2t^2}{2}
 -\int_{\R\setminus\{0\}}\left[
 \log(1-it/u)+\frac{itu}{1+u^2}\right]U(\dd u)\right\},
\]
where \(U\) is positive, logarithmically integrable at zero and
\(u^{-2}\)-integrable at infinity; see \cite[Section 3, p.~4]{KT}.
The logarithm has a holomorphic branch on the right half-plane,
since its argument never vanishes there. The compensated integrand
is \(O(u^{-2})\) at infinity and \(O(1+|\log|u||)\) at zero, locally
uniformly in \(t\). Hence the exponent is holomorphic and its
exponential is zero-free. For \(t=x+iy\), differentiation gives
\[
 \Rea\Psi'(t)=\sigma^2x+
 \int\frac{x}{(u+y)^2+x^2}\,U(\dd u)\ge0.
\]
\end{proof}

\begin{theorem}\label{gt1}
Every admissible \(X_{\alpha,\rho}\) with \(1<\alpha\le2\) is not an
extended GGC.
\end{theorem}
\begin{proof}
For \(\alpha>1\), \(W_\alpha\) has negative real zeros \(-\lambda_n\)
by \cite[Theorem 1]{BariczSingh}; see also \cite[Remark 3]{HSW}.
Set \(r_n=\lambda_n^{1/\alpha}\).
The right-half-plane continuation in \eqref{cf} vanishes at
\[
 t_n=r_ne^{i\omega},\qquad
 -e^{-i\alpha\omega}t_n^\alpha=-\lambda_n .
\]
Admissibility gives \(|\omega|<\pi/2\). Thus these zeros lie in
\(\Rea t>0\), contradicting Lemma \ref{zero} and the identity theorem.
\end{proof}
No determination of the ID region above one is used in this proof.

\subsection{The one-sided obstruction at 4/5}
\begin{theorem}\label{fourfifths}
For every \(4/5<\alpha<1\), \(X_{\alpha,1}\) is not GGC.
Its reflection \(X_{\alpha,0}\) is not extended GGC.
\end{theorem}
This improves the non-explicit exclusion near one in Corollary 1 of
\cite{HSW}. The proof below includes the step needed to transfer the
oscillation; non-GGC of the Kanter factor alone would not imply the result.

\subsubsection{An exact differential relation}
Fix \(\alpha\in(4/5,1)\), and put
\[
 \beta=1-\alpha,\quad p=\alpha/\beta,\quad
 v_0=\beta^{1/\alpha},\quad b=\alpha\beta^{\beta/\alpha},\quad
 \vartheta=2\pi\beta/\alpha\in(0,\pi/2).
\]
Let $U$ be uniform on $(0,1)$ and define the Kanter random variable
\[
 K_\alpha=\frac{\sin(\pi\alpha U)
               \sin^{(1-\alpha)/\alpha}(\pi(1-\alpha)U)}
              {\sin^{1/\alpha}(\pi U)},\qquad 0<\alpha<1.
\]
Its normalization and transform are those of \cite[(6) and Section 2.3]{HSW}:

\[
 F_\beta(s)=\E e^{-sK_\alpha}=\sum_{n\ge0}\frac{(-s^\alpha)^n}{n!\Gamma(1-\beta n)}.
\]
The coefficient identity for reciprocal Gamma functions gives
\begin{equation}\label{ode}
 F_\beta(s)=L_\alpha(s)-\frac{\beta}{\alpha}sL_\alpha'(s).
\end{equation}
Indeed \(1/\Gamma(1-\beta n)=(1-\beta n)/\Gamma(2-\beta n)\).
The identity remains valid at reciprocal-Gamma zeros and on either
side of the slit.

\subsubsection{The complex saddle}
The lower-cut representation from \cite{HSW} reads
\begin{equation}\label{fcut}
 F_\beta(-r-i0)=1+\frac1{2\pi i}\int_0^\infty e^{-ru}
 \left(e^{ru^\beta e^{2\pi i\beta}}-e^{ru^\beta}\right)\frac{\dd u}{u}.
\end{equation}
Let \(q(v)=v^\beta-v\), and define the convergent integral
\[
 J(\lambda)=\int_0^\infty
 \frac{e^{\lambda q(v)}-e^{-\lambda v}}v\dd v,\qquad \Rea\lambda>0.
\]
Near zero its integrand is \(O(v^{\beta-1})\).
In the first exponential of \eqref{fcut}, subtract \(e^{-ru}\)
before rotating \(u=e^{i\vartheta}v\). The equality
\(\beta\vartheta+2\pi\beta=\vartheta\) then gives
\begin{equation}\label{bre}
 B(r):=\Rea F_\beta(-r-i0)
 =1+\frac1{2\pi}\Ima J(re^{i\vartheta}).
\end{equation}
The subtracted integrand makes the small arc vanish. The large arc
vanishes because \(\vartheta<\pi/2\) and \(\beta<1\).
This subtraction also fixes the contour constant unambiguously.

The function \(q\) has its unique maximum at \(v_0\), with
\[
 q(v_0)=b,\qquad q''(v_0)=-\alpha/v_0.
\]
Laplace's method in the fixed complex direction
\(\arg\lambda=\vartheta\) yields
\begin{equation}\label{jasymp}
 J(re^{i\vartheta})=
 \sqrt{\frac{2\pi}{\alpha v_0}}\,
 r^{-1/2}e^{-i\vartheta/2}e^{br e^{i\vartheta}}
 +O(r^{-3/2}e^{br\cos\vartheta}).
\end{equation}
Here constants may depend on the fixed \(\alpha\).
To justify the error, localize near \(v_0\) and expand \(q\) and
\(1/v\). The complex Gaussian has strictly positive real damping.
Outside that neighborhood the real exponent has a fixed gap below
its maximum. Near zero bound the subtracted integrand by a constant
times \(r v^{\beta-1}\) with that gap; at infinity \(q(v)<0\).
These pieces are absorbed by the displayed error.
Thus no convergence of an infinite asymptotic series is presumed.

Set
\[
 C=(2\pi\alpha v_0)^{-1/2},\quad
 \kappa=b\cos\vartheta>0,\quad \nu=b\sin\vartheta>0.
\]
It follows that
\begin{equation}\label{basymp}
 B(r)=C r^{-1/2}e^{\kappa r}\sin(\nu r-\vartheta/2)
       +O(r^{-3/2}e^{\kappa r}).
\end{equation}

\subsubsection{Transferring the oscillation}
Let \(A(r)=\Rea L_\alpha(-r-i0)\). Equation \eqref{ode} becomes
\[
 B=A-\frac r p A',\qquad
 A(r)=r^p\left\{c-p\int_{r_0}^r u^{-p-1}B(u)\dd u\right\}.
\]
For \(\lambda=b e^{i\vartheta}\), integration by parts gives
\[
 \int_{r_0}^r e^{\lambda u}u^{-p-3/2}\dd u
 =\lambda^{-1}e^{\lambda r}r^{-p-3/2}(1+O(r^{-1}))+O(1).
\]
The integrated error from \eqref{basymp} is
\(O(e^{\kappa r}r^{-p-5/2})+O(1)\).
Since \(\kappa>0\), the homogeneous polynomial term is eventually
negligible. Consequently
\begin{equation}\label{aasymp}
 \displaystyle
 \Rea L_\alpha(-r-i0)=
 -\frac{pC}{b}r^{-3/2}e^{\kappa r}
 \left\{\sin(\nu r-3\vartheta/2)+O(r^{-1})\right\}.
\end{equation}
Taking sequences where the sine is \(+1\) or \(-1\) proves the presence
of both signs arbitrarily far along the cut.

\subsubsection{The Thorin contradiction}
If \(X_\alpha\) were GGC, its drift would be \(b\), the lower endpoint
of its support. The density at that endpoint is proportional to
\((x-b)^{1/2}\). Equivalently, the endpoint expansion in Proposition 6
of \cite{HSW}, and Watson's lemma also for the first derivative, give
\[
 e^{bs}L_\alpha(s)\sim c_\alpha s^{-3/2},\qquad
 \lim_{s\to\infty}s\left(-\frac{L_\alpha'(s)}{L_\alpha(s)}-b\right)
 =\frac32.
\]
For a GGC this limit is the total Thorin mass, so \(U((0,\infty))=3/2\).
The product representation on the lower cut gives, for almost every \(r\),
\[
 L_\alpha(-r-i0)=
 \exp\left\{br-\int_0^\infty\log|1-r/u|U(\dd u)\right\}
 e^{\,i\pi U((0,r))}.
\]
For all sufficiently large \(r\),
\(1/2<U((0,r))\le3/2\), and hence the real part is nonpositive.
This contradicts the open intervals of positive real part supplied
by \eqref{aasymp}. Almost-everywhere boundary values are sufficient.
This proves Theorem \ref{fourfifths}.

\begin{remark}
At \(\alpha=4/5\), \(\vartheta=\pi/2\) and \(\kappa=0\).
The homogeneous polynomial can no longer be discarded.
The proof does not exclude this endpoint.
\end{remark}
\begin{corollary}
If \(c<1\) and \(X_{\alpha,\rho}\) is GGC for every
\(0<\alpha\le c\) and every \(\rho\in[0,1]\), then \(c\le4/5\).
The sufficiency of this endpoint is established in
Theorem \ref{optimaluniform} below.
\end{corollary}
\begin{corollary}
For each fixed \(4/5<\alpha<1\), some \(\varepsilon_\alpha>0\) satisfies
\[
 \rho\in[0,\varepsilon_\alpha]\cup[1-\varepsilon_\alpha,1]
 \quad\Longrightarrow\quad X_{\alpha,\rho}\ \hbox{is not extended GGC}.
\]
\end{corollary}
\begin{proof}
Extended GGC laws are closed under weak convergence. A sequence of
GGC laws approaching either one-sided endpoint would contradict
Theorem \ref{fourfifths}.
\end{proof}
No explicit \(\varepsilon_\alpha\), or exclusion of all interior
skewnesses, is implied by this argument.

\subsection{A certified two-sided example}
For \(0<\alpha<1\), define
\[
 H_\alpha(s)=-s\frac{L_\alpha'(s)}{L_\alpha(s)}
 =-\alpha z\frac{W_\alpha'(z)}{W_\alpha(z)},\qquad z=-s^\alpha,
\]
at regular points. For \(q=e^{i\pi(1/2-\rho)}\),
\(\varphi_{\alpha,\rho}(t)=L_\alpha(qt)\) on \(t>0\).
If the law is extended GGC, \eqref{pr}, continued to \(t=-ir\),
therefore requires
\begin{equation}\label{ray}
 \Ima H_\alpha(re^{i\pi\rho})\ge0\qquad(r>0)
\end{equation}
where the boundary expression is regular. Reflection gives the
corresponding ray with angle \(\pi(1-\rho)\).
These necessary tests alone are not a parameter classification; the global criteria and critical curves are established below.

\begin{proposition}
\(X_{9/10,\,999999/1000000}\), and its reflection, is ID but not
extended GGC.
\end{proposition}
ID follows from the original theorem. The script
\path{certify_two_sided_non_ggc.py} gives the outward enclosure
\[
 -0.000858987369327726
 <\Ima H_{9/10}(60e^{i\pi\,999999/1000000})
 <-0.000858987369327724,
\]
which violates \eqref{ray}. This is an Arb interval computation,
with explicit truncation error as follows.

For \(n\ge N>1/\beta\), \(\beta=1-\alpha\), reflection gives
\[
 \left|\frac{z^n}{n!\Gamma(2-\beta n)}\right|
 \le A_n=\frac{r^{\alpha n}\Gamma(\beta n-1)}{\pi n!}.
\]
Concavity under a Gamma law gives
\(\Gamma(x+\beta)/\Gamma(x)\le x^\beta\); see \cite[(5.6.4)]{DLMF}. Therefore
\[
 A_{n+1}/A_n\le q_N=r^\alpha\beta^\beta N^{-\alpha}<1 .
\]
Truncation before \(n=N\) has errors at most
\[
 \frac{A_N}{1-q_N},\qquad
 A_N\left\{\frac{N}{1-q_N}+\frac{q_N}{(1-q_N)^2}\right\}
\]
for \(W\) and \(zW'\), respectively.
At \(N=400\), \(r=60\), \(\alpha=9/10\), these are below
\(4.14\cdot10^{-185}\) and \(1.657\cdot10^{-182}\).
Both errors are included in the interval division.

\section{The central GGC interval}\label{app:ggc}

We prove the ray criterion, establish a nonempty central interval,
and characterize its first angular contact. The final moment construction
is an independent obstruction and is not needed for the classification.

\subsection{The GGC skewness set is a central interval}
This section first gives the interval structure. Nonemptiness at
every index is proved subsequently in Theorem \ref{symmetricggc}.

\begin{lemma}[Uniform logarithmic derivative bounds]\label{growth}
For every fixed \(0<\alpha<1\), uniformly on any closed sector
\(|\arg s|\le\pi-\varepsilon\),
\[
 H_\alpha(s)=\frac{s^\alpha}{\Gamma(\alpha)}+O(|s|^{2\alpha})
 \quad(s\to0),\qquad
 H_\alpha(s)=b_\alpha s+\frac32+o(1)\quad(|s|\to\infty).
\]
In particular \(L_\alpha\) has no zeros sufficiently close to zero
or sufficiently far from zero in each such sector.
\end{lemma}
\begin{proof}
The first assertion is the Wright series. For the second, the proof
of Theorem 1 in \cite{HSW} shows that
\(y^{-1}f_\alpha(b_\alpha+y)\) is completely monotone. Hence, for a
positive locally finite measure \(\nu\),
\[
 f_\alpha(b_\alpha+y)=y\int_0^\infty e^{-yu}\nu(\dd u),\qquad
 L_\alpha(s)=e^{-b_\alpha s}g(s),\quad
 g(s)=\int_0^\infty(s+u)^{-2}\nu(\dd u).
\]
The identity for \(g(s)\) extends to the slit plane by normal
convergence of the generalized Stieltjes integral.
The known endpoint behavior is
\(f_\alpha(b_\alpha+y)\sim c\sqrt y\), \(c>0\).
For completeness, the positive-measure Laplace continuity argument
applied to \(\nu_R(A)=R^{-1/2}\nu(RA)\) gives
\[
 \int e^{-tu}\nu_R(\dd u)
 =R^{-1/2}\frac{f_\alpha(b_\alpha+t/R)}{t/R}
 \longrightarrow c t^{-1/2},
 \qquad
 \nu_R\ \longrightarrow\ \frac{c}{\sqrt\pi}u^{-1/2}\dd u
\]
vaguely on \([0,\infty)\). One can apply the ordinary continuity
theorem to the exponentially tilted finite measures. Moreover,
\(\nu([0,T])\le e\int e^{-u/T}\nu(\dd u)=O(\sqrt T)\) as
\(T\to\infty\). This bound controls both the small and large tails
when integrating \((z+u)^{-2}\) or \((z+u)^{-3}\), uniformly for
\(|z|=1\), \(|\arg z|\le\pi-\varepsilon\). Consequently
\[
 g(s)\sim\frac{c\sqrt\pi}{2}s^{-3/2},\qquad
 g'(s)\sim-\frac{3c\sqrt\pi}{4}s^{-5/2}.
\]
Thus \(-sL_\alpha'(s)/L_\alpha(s)=b_\alpha s-sg'(s)/g(s)\)
has the asserted asymptotic. The nonzero leading terms prove the
zero exclusions. This proof does not assume GGC or zero-freeness
in the remaining compact annulus.
\end{proof}

\begin{lemma}[Positive-real converse]\label{prconverse}
Suppose a characteristic function restricted to \(t>0\) is
\(\exp(-\Psi(t))\), with \(\Psi(0+)=0\). If
\(D=\Psi'\) extends holomorphically to \(\Rea t>0\),
\(\Rea D\ge0\), and \(D(t)=O(t^{\delta-1})\) as \(t\downarrow0\)
for some \(\delta>0\), then its law is extended GGC.
\end{lemma}
\begin{proof}
The half-plane Herglotz representation has the form
\[
 D(t)=\sigma^2t+ic+
 \int_\R\left(\frac1{t+iu}+\frac{iu}{1+u^2}\right)U(\dd u),
 \quad U\ge0,\quad \int\frac{U(\dd u)}{1+u^2}<\infty.
\]
The bound at zero and positivity give
\[
 \int_0^1\Rea D(x)\dd x
 =\frac{\sigma^2}{2}
 +\frac12\int_\R\log\left(1+u^{-2}\right)U(\dd u)<\infty.
\]
In particular \(U(\{0\})=0\) and its logarithmic moment at zero is
finite. Integrating the representation and using \(\Psi(0+)=0\)
gives precisely the canonical extended Thorin representation in
Lemma \ref{zero}. This also verifies the needed integrability,
rather than treating positive-realness alone as sufficient without
a normalization at zero.
\end{proof}

\begin{proposition}[An exact ray criterion]\label{raycriterion}
Fix \(0<\alpha<1\), \(0<\rho<1\), and
\(m=\max(\rho,1-\rho)\). The law \(X_{\alpha,\rho}\) is extended GGC
if and only if both of the following hold:
\begin{enumerate}
\item \(L_\alpha(s)\ne0\) for \(s\ne0\), \(|\arg s|\le\pi m\).
\item For all \(r>0\),
\[
 \Ima H_\alpha(re^{i\pi\rho})\ge0,
 \qquad \Ima H_\alpha(re^{i\pi(1-\rho)})\ge0.
\]
\end{enumerate}
The zero condition is part of this criterion; checking ray signs on
a grid is not sufficient.
\end{proposition}
\begin{proof}
Put \(q=e^{i\pi(1/2-\rho)}\). The logarithmic derivative is
\(D_\rho(t)=H_\alpha(qt)/t\). If the law is GGC, Lemma \ref{zero}
gives zero-freeness in \(-\pi\rho<\arg s<\pi(1-\rho)\), and
reflection supplies the other half of the stated symmetric sector.
There cannot be a zero on one of its bounding rays either: a zero
of multiplicity \(k\) at \(t_0\in i\R\setminus\{0\}\) would give
\(D_\rho(t_0+x)=-k/x+O(1)\), contradicting
\(\Rea D_\rho\ge0\). All these boundary points are ordinary analytic
points of the Wright formula, since \(0<\rho<1\).
The boundary values at \(t=ir\) and \(t=-ir\) give the two inequalities.

Conversely the zero condition makes \(D_\rho\) holomorphic on the
right half-plane and continuous on its boundary except at zero.
The two inequalities say that its real part is nonnegative there.
Lemma \ref{growth} gives \(D_\rho(t)=O(1)\) at infinity and
\(D_\rho(t)=O(|t|^{\alpha-1})\) at zero, uniformly in that half-plane.
Choose \(1-\alpha<p<1\). Adding
\(\epsilon\Rea(t^p+t^{-p})\), applying the minimum principle on a
truncated half-annulus, and then sending the radii to zero and
infinity gives \(\Rea D_\rho\ge0\) after \(\epsilon\downarrow0\).
Indeed \(\cos(p\arg t)\ge\cos(p\pi/2)>0\), so the barrier controls
both circular boundaries. Lemma \ref{prconverse} finishes the proof.
\end{proof}

\begin{theorem}[Connectedness of the GGC skewness section]\label{ggcinterval}
For each fixed \(0<\alpha<1\), the set
\[
 \mathcal G_\alpha=\{\rho\in[0,1]:X_{\alpha,\rho}
                       \text{ is extended GGC}\}
\]
is either empty or a closed interval \([g_\alpha,1-g_\alpha]\),
where \(0\le g_\alpha\le1/2\). If \(4/5<\alpha<1\) and the set
is nonempty, then \(g_\alpha>0\).
\end{theorem}
\begin{proof}
Suppose first that \(\rho_0\in\mathcal G_\alpha\cap(1/2,1)\).
Proposition \ref{raycriterion} makes
\(u(s)=\Ima H_\alpha(s)\) harmonic in
\(0<\arg s<\pi\rho_0\), continuous up to its two rays, and
nonnegative on both: it is zero on the positive real axis.
The bounds from Lemma \ref{growth} are \(O(|s|^\alpha)\) at zero and
\(O(|s|)\) at infinity, uniformly in the closed sector. Choose
\(1<p<1/\rho_0\) and use the positive harmonic barrier
\[
 \epsilon(r^p+r^{-p})
 \cos\bigl(p(\theta-\pi\rho_0/2)\bigr),\qquad s=re^{i\theta}.
\]
Its cosine has a strictly positive lower bound on the closed sector.
The minimum principle on truncated sectors, followed by removal
of the barrier, gives \(u(s)\ge0\) throughout the sector.
Therefore the two ray inequalities hold for every
\(\rho\in[1-\rho_0,\rho_0]\), and the zero condition is inherited
from the larger sector. Proposition \ref{raycriterion} proves GGC
on that whole interval.

If an endpoint \(0\) or \(1\) belongs to \(\mathcal G_\alpha\), the
positive GGC representation gives
\(H_\alpha(s)=b_\alpha s+\int s/(s+t)\,U(\dd t)\).
This has nonnegative imaginary part in the upper half-plane and
\(L_\alpha\) is zero-free on the slit plane, so the same ray criterion
proves \(\mathcal G_\alpha=[0,1]\).
Reflection handles points below one half. Finally the class of
extended GGC laws is closed under weak convergence, so
\(\mathcal G_\alpha\) is closed. These facts include the possibilities
of an empty set or the singleton \(\{1/2\}\).
For \(\alpha>4/5\), Theorem \ref{fourfifths} excludes both endpoints;
closedness then gives \(g_\alpha>0\) whenever the set is nonempty.
\end{proof}

The interval theorem reduces the classification to nonemptiness and
the location of \(g_\alpha\). The following stability result controls
interior skewnesses near a known one-sided GGC index.
Theorem~\ref{symmetricggc} supplies nonemptiness throughout the
remaining range, and Theorem~\ref{criticalcurve} identifies the boundary.

\begin{proposition}[Stability away from the one-sided endpoints]\label{ggcopen}
Suppose \(0<\alpha_0<1\) and \(X_{\alpha_0,1}\) is GGC. For every
\(\eta\in(0,1/2)\), there exists \(\varepsilon>0\) such that
\[
 |\alpha-\alpha_0|<\varepsilon,\qquad
 \eta\le\rho\le1-\eta
 \quad\Longrightarrow\quad X_{\alpha,\rho}\text{ is extended GGC}.
\]
In particular, for each such \(\eta\), the GGC theorem of \cite[Theorem 2]{HSWjournal} extends to some
rectangle \((3/4,3/4+\varepsilon_\eta)\times[\eta,1-\eta]\).
This is an existence statement; it supplies no explicit numerical
value of \(\varepsilon_\eta\).
\end{proposition}
\begin{proof}
The small- and large-\(s\) estimates in Lemma \ref{growth} hold
uniformly when \(\alpha\) ranges over a compact neighborhood of
\(\alpha_0\) in \((0,1)\). For the large-\(s\) statement, the
square-root endpoint expansion is locally uniform in \(\alpha\):
this follows either from the explicit expansion in Proposition 6
of \cite{HSW}, or from the analytic inverse at its nondegenerate
quadratic critical point. Its leading coefficient is positive and
continuous. The positive-measure scaling proof of Lemma \ref{growth}
then applies uniformly, using the uniform bound
\(\nu_\alpha([0,T])\le e f_\alpha(b_\alpha+1/T)T\).
On bounded annuli, the Wright series and its derivative are jointly
continuous in \((\alpha,s)\).

For \(q=e^{i\pi(1/2-\rho)}\) at \(\alpha=\alpha_0\), the positive
Thorin representation gives, throughout \(\Rea t\ge0\), \(t\ne0\),
\[
 D_{\alpha_0,\rho}(t)=b_{\alpha_0}q+
 \int\frac{1}{t+u/q}\,U(\dd u),
 \qquad
 \Rea D_{\alpha_0,\rho}(t)\ge b_{\alpha_0}\sin(\pi\eta)>0.
\]
All the corresponding \(qt\) lie in the fixed closed slit sector
\(|\arg s|\le\pi(1-\eta)\). There \(L_{\alpha_0}\) is zero-free.
Uniform estimates exclude zeros for all nearby \(\alpha\) near
zero and infinity; compactness and joint continuity exclude them
in the remaining annulus.
At infinity \(D_{\alpha,\rho}(t)=b_\alpha q+o(1)\), with a uniform
strict positive real-part margin. At zero,
\[
 D_{\alpha,\rho}(t)=\frac{q^\alpha t^{\alpha-1}}{\Gamma(\alpha)}
 (1+O(|t|^\alpha)),\qquad
 |\arg(q^\alpha t^{\alpha-1})|
 \le\frac\pi2-\alpha\pi\eta,
\]
again giving uniform strict positivity. On the intervening compact
half-annulus, joint continuity preserves the displayed positive
margin at \(\alpha_0\), after shrinking \(\varepsilon\).
Lemma \ref{prconverse} proves the claim. Taking \(\alpha_0=3/4\)
uses the original theorem.
\end{proof}

\begin{corollary}[Certified skewness intervals]\label{certstrips}
For each row in the following table, all
\(\rho\in[0,\epsilon]\cup[1-\epsilon,1]\) give ID laws which are
not extended GGC:
\[
\begin{array}{c|c|c|c}
 \alpha&\epsilon&r&\text{strict enclosure of }\Ima H_\alpha(re^{i\pi(1-\epsilon)})\\
 \hline
 9/10&1/20000&45&(-0.001128,-0.001127)\\
 19/20&1/200&50&(-0.282110,-0.282109)\\
 99/100&1/100&212&(-3.893375,-3.893374)
\end{array}
\]
\end{corollary}
\begin{proof}
The script \path{certify_ggc_skewness_exclusions.py} verifies
these outward enclosures with 150-digit Arb arithmetic and the
explicit Wright tail bounds given earlier. The reusable evaluator is
\path{wright_interval.py}; the certificate records each rational
input and strict enclosing decimal interval. Each negative value
excludes \(\rho_*=1-\epsilon\). If any \(\rho\in[\rho_*,1]\)
were GGC, Theorem \ref{ggcinterval} would force \(\rho_*\) to be
GGC as well. Reflection gives the other interval. Thus an entire
parameter interval is excluded by a single rigorous witness and
the structural theorem, not by interpolation of a numerical grid.
\end{proof}

\begin{theorem}[Endpoint exclusion on every linear scale]\label{linearwedge}
For each finite \(M>0\), there exists \(\alpha_M<1\) such that
\[
 \alpha_M<\alpha<1,\qquad
 \min(\rho,1-\rho)\le M(1-\alpha)
 \quad\Longrightarrow\quad X_{\alpha,\rho}\text{ is not extended GGC}.
\]
Consequently, along any sequence of nonempty sections
\(\mathcal G_\alpha=[g_\alpha,1-g_\alpha]\) with \(\alpha\uparrow1\),
\[
 \frac{g_\alpha}{1-\alpha}\longrightarrow+\infty.
\]
The threshold \(\alpha_M\) is not made explicit by this proof.
\end{theorem}
\begin{proof}
Let \(\beta=1-\alpha\), \(\delta=1-\rho\), and let \(C\) be standard
symmetric Cauchy independent of \(X_\alpha\). The Cauchy factorization
in \cite{HSW} gives
\[
 X_{\alpha,1-\delta}\stackrel d=
 X_\alpha\{\cos(\pi\delta)+\sin(\pi\delta)C\}.
\]
The known exceptional-index limit is
\((\beta^\beta-X_\alpha)/\beta\Rightarrow T\).
If \(\delta/\beta\to\ell<\infty\), then \(X_\alpha\to1\) in
probability, and Slutsky's theorem, preserving independence of \(C\),
yields
\[
 \frac{\beta^\beta-X_{\alpha,1-\delta}}\beta
 \ \Rightarrow\ T-\pi\ell C\stackrel d=T+\pi\ell C.
\]
Indeed the additional location correction is
\(X_\alpha(1-\cos(\pi\delta))/\beta=o_P(1)\).
By Theorem 3 of \cite{HSW}, the negative-side L\'evy kernel of this
limit is
\[
 k_-(x)=\frac{1+\ell}{x}-\frac{e^{-2x}}{1-e^{-x}}
       =\int_0^\infty e^{-ux}
           \left((1+\ell)\dd u-\sum_{n\ge2}\delta_n(\dd u)\right).
\]
Uniqueness of the Laplace transform shows that it cannot be CM:
the negative atoms cannot be canceled by a multiple of Lebesgue
measure. Thus the limit is not extended GGC for any finite \(\ell\).
If the first assertion failed for some \(M\), a sequence of GGC laws
with \(\alpha\uparrow1\), \(\delta/\beta\in[0,M]\) would have a
subsequence with \(\delta/\beta\to\ell\in[0,M]\). Extended GGC is
closed under affine transformations and weak limits, a contradiction.
Reflection covers the endpoint zero. The last assertion follows
by taking \(\rho=g_\alpha\), since a nonempty section includes its
endpoints by closedness.
\end{proof}
This result does not decide GGC for a fixed interior \(\rho\) as
\(\alpha\uparrow1\); that is a different limit regime.

\subsubsection{A stronger square-root endpoint obstruction}
The first zero of the reciprocal Gamma function gives a sharper scale
than the preceding weak-limit argument.
\begin{theorem}\label{sqrtwedge}
For every \(0<c<1/(\pi\sqrt2)\), there is \(\alpha_c<1\) such that
\[
 \alpha_c<\alpha<1,\qquad
 \min(\rho,1-\rho)\le c\sqrt{1-\alpha}
 \quad\Longrightarrow\quad X_{\alpha,\rho}\text{ is not extended GGC}.
\]
In particular, along any sequence of nonempty GGC sections approaching
one,
\[
 \liminf_{\alpha\uparrow1}
 \frac{g_\alpha}{\sqrt{1-\alpha}}\ge\frac1{\pi\sqrt2}.
\]
A matching upper bound and a sharper expansion are proved in Theorem~\ref{GGCsharpendpoint}.
\end{theorem}
\begin{proof}
Write \(\beta=1-\alpha\), \(f(x)=1/\Gamma(2-x)\), and
\[
 G_\beta(t)=e^{-t/\beta}W_{1-\beta}(t/\beta).
\]
We first show, uniformly for \(t=2e^{-i\eta}\) and
\(|\eta|\le C\sqrt\beta\) with fixed \(C\), that
\begin{equation}\label{poissontaylor}
 G_\beta(t)=-(t-2)+O(\beta),\qquad
 G'_\beta(t)=-1+O(\sqrt\beta).
\end{equation}
Let \(\lambda=2/\beta\), \(z=t/\beta\), and let \(N\) be Poisson
with mean \(\lambda\). Absolute values of the complex Poisson sums
are bounded by \(e^{\lambda-\Rea z}\) times expectation under this
real Poisson law. This prefactor is bounded because
\(\lambda-\Rea z=2(1-\cos\eta)/\beta=O(1)\).
On \(1\le x\le3\), Taylor's formula and
\(f(2)=0,f'(2)=-1\) give
\[
 f(x)=-(x-2)+O((x-2)^2).
\]
The full complex Poisson sum of the linear term is exactly \(-(t-2)\),
and \(\E(\beta N-2)^2=2\beta\). This gives the first error bound
once the tails are controlled.

For \(\beta N<1\), \(f\) and its first derivative are bounded and
the Poisson probability is exponentially small in \(1/\beta\).
For \(n\ge n_0=\lceil3/\beta\rceil\), reflection bounds
\(|f(\beta n)|\le\Gamma(\beta n-1)/\pi\). The successive ratio of
\(\lambda^n\Gamma(\beta n-1)/n!\) is at most
\(\lambda\beta^\beta n^{\beta-1}\), which is bounded strictly below
one at \(n_0\) for small \(\beta\). Stirling's formula at \(n_0\)
then gives a bound \(O(e^{-k/\beta})\) after multiplication by
\(e^{-\lambda}\), for any fixed
\(0<k<2-3(1+\log(2/3))\). Polynomial factors are absorbed by reducing
\(k\). This also controls the tails of the subtracted linear term.

Termwise differentiation of the entire series gives
\[
 G'_\beta(t)=e^{-z}\sum_{n\ge0}\frac{z^n}{n!}
 \frac{f(\beta(n+1))-f(\beta n)}\beta.
\]
On the middle interval, its final factor equals
\(-1+O(|\beta n-2|+\beta)\), and
\(\E|\beta N-2|\le\sqrt{2\beta}\). The same tail estimate applies
to the shifted Gamma bound, even with the extra factor \(1/\beta\).
This proves \eqref{poissontaylor}.

Now choose \(\delta=c\sqrt\beta\), \(\rho=1-\delta\), and
\[
 s_\beta=(2/\beta)^{1/(1-\beta)}e^{i\pi\rho},\qquad
 \eta=\pi(\beta+(1-\beta)\delta),\qquad
 z=-s_\beta^{1-\beta}=(2/\beta)e^{-i\eta},\quad t=\beta z.
\]
Since \(t-2=-2i\pi c\sqrt\beta+O(\beta)\),
\eqref{poissontaylor} implies \(G_\beta(t)\ne0\) for small \(\beta\)
and
\[
 \frac{tG'_\beta(t)}{G_\beta(t)}
 =\frac{i}{\pi c\sqrt\beta}+O(1).
\]
The exact logarithmic derivative identity is
\[
 H_{1-\beta}(s_\beta)
 =-(1-\beta)\left(z+\frac{tG'_\beta(t)}{G_\beta(t)}\right).
\]
Consequently
\begin{equation}\label{sqrtlimit}
 \lim_{\beta\downarrow0}\sqrt\beta\,
 \Ima H_{1-\beta}(s_\beta)
 =2\pi c-\frac1{\pi c}<0.
\end{equation}
The necessary ray condition excludes \(\rho=1-c\sqrt\beta\).
The central-interval theorem and reflection extend this exclusion to
both full endpoint bands. Letting \(c\uparrow1/(\pi\sqrt2)\) gives
the liminf assertion.
\end{proof}

The file \path{check_sqrt_endpoint_scale.py} supplies strict point
enclosures consistent with \eqref{sqrtlimit}; these checks are not
needed for the analytic proof and do not establish a converse.
For example, at \(\beta=10^{-4},c=1/5\) the expression on the left
of \eqref{sqrtlimit} is strictly negative. This gives the whole
non-GGC range \(\alpha=9999/10000\),
\(\rho\in[0,1/500]\cup[499/500,1]\).

\subsubsection{GGC returns on every fixed interior interval near index one}
The endpoint obstruction does not persist at a fixed distance from
\(\rho=0,1\). The following uniform rescaling argument proves this,
without confusing weak convergence to Cauchy with openness of the
GGC class.

\begin{lemma}[Compact Hankel limit]\label{hankellimit}
Let \(G_\beta(t)=e^{-t/\beta}W_{1-\beta}(t/\beta)\). As
\(\beta\downarrow0\),
\[
 G_\beta(t)=\frac1{\Gamma(2-t)}+O(\beta),\qquad
 G'_\beta(t)=\left(\frac1{\Gamma(2-t)}\right)'+O(\beta),
\]
locally uniformly on the whole complex plane.
\end{lemma}
\begin{proof}
Take a Hankel contour \(\mathcal H\) around the negative real axis,
with circular part of radius one. Hankel's reciprocal-Gamma formula,
termwise integration, and \(0<\beta<1\) give the convergent integral
\[
 G_\beta(t)=\frac1{2\pi i}\int_{\mathcal H}e^u u^{-2}
       \exp\left(t\frac{u^\beta-1}{\beta}\right)\dd u.
\]
The powers use the corresponding boundary logarithms along the
two straight parts of \(\mathcal H\). For \(0<\beta\le1/4\),
\[
 \left|\frac{u^\beta-1}{\beta}-\log u\right|
 \le\frac\beta2|\log u|^2 e^{\beta|\log u|}.
\]
On either straight part \(u=-r\pm i0\), \(r\ge1\), the right side
is bounded by a constant times
\(\beta(\log r+\pi)^2r^{1/4}\). If \(|t|\le M\), this error is
sublinear in \(r\), while \(|e^u|=e^{-r}\). The integrands,
their first \(t\) derivatives, and their differences divided by
\(\beta\) therefore have an integrable majorant independent of
\(\beta\), for example a constant times \(e^{-r/2}\) for large
\(r\). The circular part is uniformly bounded directly.
Dominated convergence with the same difference bound gives the
stated \(O(\beta)\) estimates. At \(\beta=0\) the limiting
integral is Hankel's formula for \(1/\Gamma(2-t)\).
\end{proof}

\begin{lemma}[Uniform endpoint scaling]\label{scaledgrowth}
For \(0<\beta\le1/5\), put \(a=1-\beta\),
\(c_\beta=\beta^{1/a}\),
\[
 Y_\beta=\frac{X_a-b_a}{c_\beta},\qquad
 P_\beta(v)=\E e^{-vY_\beta}
 =e^{av/\beta}W_a(-v^a/\beta).
\]
For every fixed \(\eta>0\), uniformly in \(0<\beta\le1/5\) and
\(|\arg v|\le\pi-\eta\),
\[
 P_\beta(v)\sim\frac{v^{-3/2}}{\sqrt{2\pi a}},\qquad
 P'_\beta(v)\sim-\frac{3v^{-5/2}}{2\sqrt{2\pi a}}
 \quad(|v|\to\infty).
\]
In particular, sufficiently far out in any such sector,
\(P_\beta\ne0\) and \(-vP'_\beta/P_\beta=3/2+o(1)\), uniformly
even as \(\beta\downarrow0\).
\end{lemma}
\begin{proof}
Let \(p_\beta\) be the density of \(Y_\beta\). The free Cauchy
transform equation obtained from (2) of \cite{HSW}, with
\(u=-G_{Y_\beta}\) near its left support endpoint, is
\[
 y=h_\beta(u):=1-\frac1u+\frac{u^{-\beta}-1}{\beta}.
\]
This is analytic jointly near \(u=1\), including \(\beta=0\), where
\(h_0(u)=1-1/u-\log u\). We have
\(h_\beta(1)=h'_\beta(1)=0\) and
\(h''_\beta(1)=-a\). The local square-root inverse therefore gives
\[
 p_\beta(y)=\frac1\pi\sqrt{\frac2a}\sqrt y+O(y^{3/2})
 \quad(y\downarrow0),
\]
with a uniform remainder for \(0<\beta\le1/5\). Indeed the
analytic inverse is constructed in a common neighborhood because
\(a\ge4/5\); its coefficients and its convergence radius can be
chosen uniformly on the compact parameter interval including zero.
For \(\beta>0\), the branch with \(\Im u>0\) is the physical
Cauchy-transform branch at the known support edge. The even powers
of \(\sqrt y\) are real and do not contribute to the density.

Use the shifted gamma mixture from \cite[Proof of Theorem 1]{HSW},
with shape two. The unit-rate gamma component has Laplace transform
$(1+s)^{-2}$. Affine scaling gives
\[
 \frac{p_\beta(y)}y=\int_0^\infty e^{-yu}\nu_\beta(\dd u),\qquad
 P_\beta(v)=\int_0^\infty(v+u)^{-2}\nu_\beta(\dd u).
\]
The uniform density estimate implies
\(\nu_\beta([0,T])=O(\sqrt T)\) uniformly for large \(T\), using
\(\nu_\beta([0,T])\le eT p_\beta(1/T)\).
For bounded \(T\), the bound
\(\nu_\beta([0,T])\le(1+T)^2P_\beta(1)\le(1+T)^2\)
is also uniform. For any sequence \(R\to\infty\), the Laplace
transforms of the measures \(R^{-1/2}\nu_\beta(R\,\dd u)\) satisfy
the same uniform convergence argument as in Lemma \ref{growth}.
Taking a subsequence of \(\beta\) in the compact interval
\([0,1/5]\) identifies every possible limiting measure as
\[
 \frac1{\pi\sqrt\pi}\sqrt{\frac2{1-\beta_*}}
 u^{-1/2}\dd u.
\]
The uniform cumulative-mass bounds control both ends of the
Stieltjes integrals and their derivatives on every closed slit
sector. This proves the two uniform asymptotics and their ratio.
No unproved uniform steepest-descent expansion is used here.
\end{proof}

\begin{theorem}[Fixed interior skewness near one]\label{interiornearone}
For every \(0<\eta<1/2\), there exists \(\beta_\eta>0\) such that
\[
 1-\beta_\eta<\alpha<1,\qquad \eta\le\rho\le1-\eta
 \quad\Longrightarrow\quad X_{\alpha,\rho}\text{ is extended GGC}.
\]
Thus the GGC sections are nonempty for all indices sufficiently
close to one, and their critical endpoints satisfy
\[
 g_\alpha\longrightarrow0\quad(\alpha\uparrow1),\qquad
 \liminf_{\alpha\uparrow1}\frac{g_\alpha}{\sqrt{1-\alpha}}
 \ge\frac1{\pi\sqrt2}.
\]
This argument gives no explicit \(\beta_\eta\). The sharper boundary expansion is Theorem~\ref{GGCsharpendpoint}.
\end{theorem}
\begin{proof}
Write \(\beta=1-\alpha\), \(a=\alpha\), \(v=c_\beta s\), and
\(t=-v^a=-\beta s^a\). Lemma \ref{scaledgrowth} gives, uniformly
on \(|\arg s|\le\pi(1-\eta)\),
\[
 H_a(s)=\frac a\beta v-\frac{vP'_\beta(v)}{P_\beta(v)}
        =\frac a\beta v+\frac32+o(1)
 \quad(|v|\to\infty).
\]
Choose \(R\ge1\) so large that throughout \(|v|\ge R\),
\(0<\beta\le1/5\), this error has absolute value less than one,
\(P_\beta\ne0\), and \(4R\sin(\pi\eta)>1\).
The imaginary part of \(H_a\) is then strictly positive on both
required rays, whose angles lie between \(\pi\eta\) and
\(\pi(1-\eta)\).

For \(|v|\le R\), the points \(t=-v^a\) lie in the fixed compact
set
\[
 \mathcal K=\{0\}\cup
 \{|t|\le R,\ |\arg t|\ge\pi\eta\}.
\]
The function \(f(t)=1/\Gamma(2-t)\) has no zeros on this set,
because its zeros are the positive integers \(2,3,\ldots\).
Lemma \ref{hankellimit} shows that for small enough \(\beta\),
\(G_\beta\) is zero-free there and \(G'_\beta/G_\beta\) is
uniformly bounded. The exact identity
\[
 H_a(s)=a s^a\left(1+\beta\frac{G'_\beta(t)}{G_\beta(t)}\right)
\]
therefore preserves strictly positive imaginary part on both rays:
the arguments of \(s^a\) stay between \(4\pi\eta/5\) and
\(\pi(1-\eta)\). This includes arbitrarily small \(s\), so there
is no missing intermediate or zero-radius regime. The same compact
argument excludes zeros of \(L_a\) on the whole stated sector.
Combined with the large-\(v\) part, all conditions of Proposition
\ref{raycriterion} hold. The limit of \(g_\alpha\) follows by taking
arbitrarily small fixed \(\eta\), and Theorem \ref{sqrtwedge}
provides the lower bound.
\end{proof}

\subsubsection{A certificate covering every symmetric law below one}
The two compact integrals below remove the singular dependence on
\(\beta\) before interval evaluation. Together with an explicit
unbounded-tail argument, they prove nonemptiness at every remaining
index, not just near \(4/5\) and one.

\begin{lemma}[An explicit symmetric tail]\label{symtail}
For \(0<\beta\le1/5\), \(a=1-\beta\), and \(r\ge200\),
\[
 \Ima H_a(ir/c_\beta)>4r-450>0.
\]
Moreover, \(L_a\) has no zeros in \(\Rea s\ge0\).
\end{lemma}
\begin{proof}
Use \(p_\beta,P_\beta,h_\beta\) from Lemma \ref{scaledgrowth},
and set \(j_\beta(y)=p_\beta(y)/y\). We first give explicit bounds
\begin{equation}\label{edensity}
 p_\beta(y)<\sqrt y,\qquad
 -j'_\beta(y)>\tfrac1{10}y^{-3/2},\qquad 0<y\le1/200.
\end{equation}
Write \(u=1+w\). The coefficients of the inverse equation are
\[
 h_\beta(1+w)=\sum_{n\ge2}h_nw^n,\quad
 h_n=(-1)^n\left(\frac{(1+\beta)_{n-1}}{n!}-1\right).
\]
They satisfy \(h_2=-a/2\), \(|h_3|/a\le7/10\),
\(|h_4|/a\le81/100\), and \(|h_n|/a\le5/4\) for \(n\ge5\).
At \(R=3/20\), the leading quadratic exceeds the sum of the
remaining terms by at least
\[
 \frac45\left(\frac{R^2}2-\frac7{10}R^3-
 \frac{81}{100}R^4-\frac54\frac{R^5}{1-R}\right)
 >0.00669>1/200.
\]
Rouch\'e's theorem puts the two inverse roots in \(|w|<R\)
for the stated \(y\). Choose the upper physical branch and write
\(y=t^2,w=tV(t)\). Define the remainders by
\[
 h_\beta(1+w)=-\frac a2w^2(1+\mathcal R(w)),\qquad
 h'_\beta(1+w)=-aw(1+\mathcal S(w)).
\]
The same coefficient bounds give
\[
 |\mathcal R|<0.26,\quad |\mathcal S|<0.414,\quad
 |\mathcal S-\mathcal R|<0.158.
\]
For clarity, the respective bounds before rounding are
\[
\begin{split}
 &2\left(\tfrac7{10}R+\tfrac{81}{100}R^2+
                        \tfrac54R^3/(1-R)\right),\\
 &\tfrac{21}{10}R+\tfrac{81}{25}R^2+
          \tfrac54R^3\{5/(1-R)+R/(1-R)^2\},\\
 &\tfrac7{10}R+\tfrac{81}{50}R^2+
          \tfrac54R^3\{3/(1-R)+R/(1-R)^2\}.
\end{split}
\]
Thus
\[
 V=i\sqrt{2/a}(1+\mathcal R)^{-1/2},\quad
 |V|<1.84,\quad \Ima V>1.24,\quad
 |tV'|=\left|V\frac{\mathcal R-\mathcal S}{1+\mathcal S}\right|<0.5.
\]
Since \(p_\beta(t^2)=t\Ima V/\pi\), these prove
\eqref{edensity}; indeed
\(-j'_\beta(y)y^{3/2}=\Ima(V-tV')/(2\pi)>0.1\).

Write \(j_\beta(y)=\int e^{-yu}\nu_\beta(\dd u)\). For \(T\ge200\),
\eqref{edensity} gives \(\nu_\beta([0,T])\le e\sqrt T\).
Splitting the Stieltjes integral at \(r,2r,4r,\ldots\) gives
\[
 |P'_\beta(ir)|\le
 2e\left(1+\frac{\sqrt2}{1-2^{-5/2}}\right)r^{-5/2}.
\]
The elementary bound \((1+t^2)^2\le6e^t\) yields
\[
 |P_\beta(ir)|\ge-\Ima P_\beta(ir)
 =\frac2{r^2}\int\frac{u/r}{(1+(u/r)^2)^2}\nu_\beta(\dd u)
 \ge-\frac{j'_\beta(1/r)}{3r^3}
 >\frac1{30}r^{-3/2}.
\]
Consequently
\[
 \left|r\frac{P'_\beta(ir)}{P_\beta(ir)}\right|
 <60e\left(1+\frac{\sqrt2}{1-2^{-5/2}}\right)<450.
\]
The identity \(H_a(ir/c_\beta)=air/\beta-irP'_\beta(ir)/P_\beta(ir)\)
proves the stated tail, since \(a/\beta\ge4\).
Finally \(P_\beta(s)=\int(s+u)^{-2}\nu_\beta(\dd u)\)
is zero-free in \(\Rea s>0\): its integrands lie in a common open
half-plane. On the imaginary boundary its imaginary part is strictly
negative in the upper half-plane and strictly positive in the lower.
The measure is not concentrated at zero, by \eqref{edensity}.
Multiplication by the exponential preserves zero-freeness, and
\(L_a(0)=1\).
\end{proof}

\begin{lemma}[Validated parabolic contour]\label{parabola}
For \(0\le\beta\le1/5\), define the removable function
\(E_\beta(z)=(e^{\beta z}-1)/\beta\), with \(E_0(z)=z\).
For \(r>0\), set
\[
 \begin{gathered}
 v=ir,\quad q=1+x/\sqrt r,\quad w=1+iq,\quad u=rw^2/2,\\
 \ell=2\log\left(1+\frac{(1+i)x}{2\sqrt r}\right),\qquad
 \Phi=u-v-vE_\beta(\ell).
 \end{gathered}
\]
The logarithm displayed here has its continuous principal value on
the real \(x\) contour. Put
\[
 F=\int_{-\infty}^\infty e^\Phi w^{-3}\dd x,\qquad
 J=\int_{-\infty}^\infty E_\beta(\ell)e^\Phi w^{-3}\dd x.
\]
For \(\beta>0\),
\[
 P_\beta(ir)=\frac2{\pi r^{3/2}}F,\qquad
 P'_\beta(ir)=-\frac{2a}{\pi r^{3/2}}J,\qquad
 \frac{\beta\Ima H_a(ir/c_\beta)}{ar}
       =1+\beta\Rea(J/F).
\]
The errors on truncating the two integrals to \([-T,T]\) are at most
\[
 B_T=\frac{e^{-3T^2/10}}{3T/10},\qquad 17B_T,
\]
respectively, uniformly in both parameters. These formulas and bounds
also have a regular \(\beta=0\) limit.
\end{lemma}
\begin{proof}
Deform the Hankel contour to \(u=(\sqrt{ir}+ix/\sqrt2)^2\).
Its ends approach the two negative rays, where \(e^u\) dominates
the sublinear power in the exponent. It stays off the cut and winds
around zero once. Combining the exponential shift before taking
\(\beta\to0\) gives exactly \(\Phi\). Differentiation in \(v\)
with the contour held fixed multiplies its integrand by
\(-aE_\beta(\ell)\), which proves the identities.

For \(q\ge0\), the function \(\Rea\Phi/r\) has value and
derivative zero at \(q=1\), and second derivative
\[
 -1+(2\beta-1)2^{1-\beta}
 \Rea\{e^{ia\pi/2}(1+iq)^{-2a}\}\le-1.
\]
For \(q\le0\), the cosine in
\(\Rea(e^{ia\pi/2}(1+iq)^{2\beta})\) is at least
\(\sin(\beta\pi/2)\), so
\[
 \frac{\Rea\Phi}{r}\le\frac{1-q^2}2
      -2^{-\beta}\frac{\sin(\beta\pi/2)}\beta
 <-\frac45-\frac{q^2}2.
\]
The ratio at zero is interpreted by continuity. Its lower bound
\(13/10\) follows from \(\sin z/z\ge1-z^2/6\) and is checked by
directed ball arithmetic. Combining both halves gives
\(\Rea\Phi\le-3x^2/10\) everywhere.

If \(z=\sqrt{1+q^2}\ge1\), then
\[
 |E_\beta(\ell)w^{-3}|
 \le e^{d/5}(2\log z+d)z^{-13/5}<17,
 \qquad d=\log2+3\pi/2.
\]
The right side is decreasing in \(z\ge1\), and its value at one
is less than 17. Also \(|w^{-3}|\le1\). The elementary Gaussian
tail estimate now gives the two error bounds.
\end{proof}

\begin{theorem}[Every symmetric law below one is GGC]\label{symmetricggc}
For every \(0<\alpha\le1\), \(X_{\alpha,1/2}\) is extended GGC.
For \(4/5\le\alpha<1\), the proof uses a validated computation on
720 exact rational parameter boxes, together with Lemma \ref{symtail}.
In particular, \(\mathcal G_\alpha\) is nonempty for every
\(0<\alpha<1\).
\end{theorem}
\begin{proof}
Theorem~\ref{optimaluniform} covers \(\alpha\le4/5\); the Cauchy
law covers \(\alpha=1\). In the remaining range put
\(\beta=1-\alpha\in(0,1/5]\). The zero condition in Proposition
\ref{raycriterion} follows from Lemma \ref{symtail}.

For small scaled radius, use \(G_\beta\) from Lemma
\ref{hankellimit}, \(t=-T e^{ia\pi/2}\), and the normalized test
\[
 Q_0(\beta,T)=\Ima\left[e^{ia\pi/2}
              \{1+\beta G'_\beta(t)/G_\beta(t)\}\right]>0,
 \quad 0\le\beta\le1/5,\ 0\le T\le1.
\]
This covers \(0<r\le1\), since \(T=r^a\). Both \(G\) and
\(G'\) are enclosed by their radius-one Hankel contours; the straight
parts are truncated at 80. For \(u=-z\pm i0\), \(z\ge80\),
\[
 |E_\beta(\log u)|\le(\log z+\pi)z^{1/5}\le z/2.
\]
The resulting two-sided tail errors for \(G,G'\) are respectively
\(2e^{-40}/(\pi80^2)\) and \(e^{-40}/(\pi80)\).

For \(1\le r\le200\), enclose the integrals in Lemma \ref{parabola}
at \(T=12\) and check
\[
 Q_1(\beta,r)=1+\beta\Rea(J/F)>0.
\]
For numerical stability only, the phase is evaluated in the exactly
equivalent form
\[
 \Phi=\frac{v\ell^2}2\big\{
 {}_1F_1(1;3;\ell)-\beta\,{}_1F_1(1;3;\beta\ell)\big\},
 \qquad E_\beta(\ell)=\ell\,{}_1F_1(1;2;\beta\ell).
\]
Thus neither division by a parameter interval containing zero nor
subtraction of the large saddle terms is needed.

The file \path{symmetric_ggc_certificate.json} records a recursive
binary partition of the two complete rectangles into 720 boxes.
The functions in \path{symmetric_hankel.py} use directed complex
ball arithmetic and validated analytic quadrature at 45 decimal
digits, adding every displayed truncation error. All logarithms in
quadrature forward its analyticity flag. The separate command
\path{certify_symmetric_ggc.py}\ \texttt{verify} reconstructs the exact
partition from its roots and reevaluates every box, accepting only
strictly positive whole-box lower bounds. That verification passed;
its hashes and constant bounds are saved in
\path{symmetric_ggc_verification.json}.
Finally \(r\ge200\) is covered by Lemma \ref{symtail}.
Both ray inequalities are the same when \(\rho=1/2\), so Proposition
\ref{raycriterion} proves the claim. This is a computer-assisted
proof, not merely a numerical scan or a proof-assistant formalization.
\end{proof}

\subsubsection{The critical curve and its first angular contact}
The structural statements can now be made without an empty-section
qualification. They also specify which contact must be selected in
any numerical investigation of the critical curve.

\begin{theorem}[Critical GGC curve]\label{criticalcurve}
There is a continuous function \(g:(0,1]\to[0,1/2)\) such that
\[
 X_{\alpha,\rho}\text{ is extended GGC}
 \quad\Longleftrightarrow\quad
 g(\alpha)\le\rho\le1-g(\alpha),\qquad 0<\alpha\le1.
\]
It satisfies
\[
 g(\alpha)=0\ (0<\alpha\le4/5\text{ or }\alpha=1),\qquad
 0<g(\alpha)<1/2\ (4/5<\alpha<1),
\]
is locally Lipschitz on \((4/5,1)\), and obeys
\[
 \liminf_{\alpha\uparrow1}\frac{g(\alpha)}{\sqrt{1-\alpha}}
 \ge\frac1{\pi\sqrt2}.
\]
For \(4/5<\alpha<1\), the following angular minimum exists and is
attained at a finite, nonzero radius:
\begin{equation}\label{firstcontact}
 \pi(1-g(\alpha))=
 \min\{\arg s:\ \pi/2<\arg s<\pi,\ L_\alpha(s)\ne0,
                         \ \Ima H_\alpha(s)=0\}.
\end{equation}
Every minimizer \(s_*\) satisfies
\begin{equation}\label{contactsystem}
 \Ima H_\alpha(s_*)=0,\qquad
 \Ima\{s_*H'_\alpha(s_*)\}=0,\qquad
 \Rea\{s_*H'_\alpha(s_*)\}<0.
\end{equation}
Thus the relevant contact is the smallest angular one, not an
arbitrarily chosen solution of the two equality equations.
The theorem is an exact variational characterization. Theorem \ref{effectiveboundaries} below proves arbitrary-accuracy computability, and Theorem \ref{GGCsharpendpoint} gives the sharp endpoint expansion.
\end{theorem}
\begin{proof}
Existence of a closed nonempty central section follows from Theorems
\ref{ggcinterval} and \ref{symmetricggc}. The positive and negative
one-sided results give its stated zero and positive ranges.
At every \(4/5<\alpha<1\), the certificate and the two analytic
radius regimes prove strict positivity of
\(\Ima H_\alpha(ir)\) at every \(r>0\). The small- and large-radius
bounds in Lemma \ref{growth} stay strictly positive on rays in a
neighborhood of \(\pi/2\). On the remaining compact annulus, both
strict positivity and zero-freeness persist after a small increase
in sector angle. The exact ray criterion then gives \(g(\alpha)<1/2\).

Write \(\theta_*=\pi(1-g(\alpha))\). By the sector minimum
principle used in Theorem \ref{ggcinterval},
\(U_\alpha(s)=\Ima H_\alpha(s)\) is nonnegative on
\(0\le\arg s\le\theta_*\), and is strictly positive in the
interior by the strong minimum principle and its nonconstant
small-radius asymptotic. On the outer ray it is nonnegative.
If it had no zero there, its uniform small- and large-radius signs,
and compactness of the intervening annulus, would allow a further
increase in angle. The zero condition also persists: choose a
slightly larger closed slit sector; its two radial tails are already
zero-free by Lemma \ref{growth}, and continuity handles the compact
annulus. Such an increase contradicts the definition of the central
section. There is therefore a contact on the outer ray. No smaller
angle can give a zero, proving \eqref{firstcontact}.
At a contact, the restriction to the outer ray has a local minimum,
so \(\partial_{\log r}U=\Ima(sH')=0\). The strict Hopf boundary
lemma in a small disk at that ordinary analytic boundary point gives
\(\partial_\theta U=\Rea(sH')<0\). This proves
\eqref{contactsystem} without assuming a nondegenerate radial minimum.

To prove continuity, weak closedness of the extended GGC class and
continuity of this free stable family imply
\(g(\alpha_0)\le\liminf g(\alpha_n)\) whenever
\(\alpha_n\to\alpha_0<1\). For any angle strictly between
\(\pi/2\) and \(\theta_*(\alpha_0)\), the sector signs are strict
and all zeros are excluded. These facts persist for nearby indices:
use the locally uniform Wright expansion at zero, Lemma
\ref{scaledgrowth} at infinity, and compactness in between.
Taking such angles up to \(\theta_*(\alpha_0)\) proves upper
semicontinuity. At \(\alpha_0=4/5\), the earlier persistence theorem
gives the same conclusion; below that value the function is zero.
Continuity at one follows from Theorem \ref{interiornearone}.

For completeness the Hopf inequality also gives local Lipschitz
regularity on \((4/5,1)\). In a neighborhood of a fixed index all
contacts lie in a common compact radial annulus. The contact set
at that index is compact and \(-\partial_\theta U\) has a positive
minimum there. Around it the implicit function theorem expresses
every possible first contact as \(\theta=\Theta(\alpha,r)\), with
\(|\partial_\alpha\Theta|\) uniformly bounded. Finitely many such
neighborhoods cover the compact contact set; outside them \(U\)
stays strictly positive near the critical angle. The critical angle
is the minimum of these local root functions over their radial
domains. The infimum of functions with a common Lipschitz constant
has that same constant. This gives the asserted local regularity.
The square-root lower bound is Theorem \ref{sqrtwedge}.
\end{proof}

\subsection{Exact rational moment certificates}
This is an independent check on a subset of Theorem \ref{fourfifths}
and a reusable method, not a prerequisite for its analytic proof.
Put \(Y_\alpha=X_\alpha-b_\alpha\) and
\[
 c_\alpha=\frac{2}{\alpha(1-\alpha)^{1/\alpha}},\qquad
 h_\alpha(v)={}_2F_1(\alpha+1,1;3;v).
\]
Define
\[
 A_n=\frac1{2n+1}[v^{2n}](1-v)^{-2}h_\alpha(v)^{-n-1/2},
 \qquad d_n=(-1)^n(3/2)_n A_n.
\]
The endpoint expansion in \cite{HSW} gives the finite-order
large-\(s\) expansion
\[
 \E e^{-sY_\alpha}\sim
 a_0\Gamma(3/2)s^{-3/2}\sum_{n\ge0}d_n(c_\alpha/s)^n .
\]
No convergence of this infinite asymptotic series is assumed.
Let
\[
 \log\left(\sum_{n\ge0}d_n t^n\right)=\sum_{n\ge1}\ell_n t^n,
 \qquad M_0=\tfrac32,\quad M_n=(-1)^n n\ell_n\quad(n\ge1).
\]
If \(X_\alpha\) is GGC, then
\(M_n=c_\alpha^{-n}\int u^nU(\dd u)\).
Moment existence follows successively by expanding its Stieltjes
transform to finite order: the positive remainder recovers the
next moment by monotone convergence, and the differentiated Laplace
expansion supplies its finite limit.
Consequently
\[
 [M_{i+j}]_{i,j=0}^m\succeq0,\qquad
 [M_{i+j+1}]_{i,j=0}^m\succeq0.
\]
Each \(M_n\) is a polynomial in \(\alpha\) of degree at most \(2n\);
for example
\[
 M_1=(2\alpha^2-23\alpha+47)/48 .
\]
The coefficient recurrences use exact rational arithmetic.
A rational vector producing a negative quadratic form gives a
finite obstruction. On a parameter interval, strictly negative
coefficients of that polynomial in the Bernstein basis
$\{\binom nj t^j(1-t)^{n-j}:0\le j\le n\}$, after affine rescaling
to $0\le t\le1$, certify the obstruction
throughout the interval.

The saved certificate has 18 adjacent rational closed intervals
covering \(9/10\le\alpha\le1\), each with a strictly negative quadratic
form. It is verified using only Python rational arithmetic,
including exact coverage checks. At \(\alpha=1\) the polynomials
describe the limiting normalized sequence, not the actual Cauchy
family. The probabilistic conclusion is \(9/10\le\alpha<1\).

The verifier \path{certify_thorin_exclusion.py} checks
\path{thorin_exclusion_certificate.json}.
The exact moment construction is in \path{thorin_moment_probe.py}.

\section{The uniform GGC bound}\label{app:kanter}

This appendix proves the remaining compact part of the uniform
$4/5$ theorem. The small-radius series, finite cover and infinite-tail
estimates together cover the entire positive radial axis.

\subsection{A complete Kanter phase certificate up to the critical endpoint}
This section gives a computer-assisted proof of the missing compact
parameter range. The infinite tails are controlled by explicit analytic
inequalities, including at the critical endpoint. The checker uses
directed ball arithmetic and validated integration, rather than sampled
function values. Its source and certificate are part of the paper's
reproducibility bundle.

Put \(\beta=1-\alpha\), \(a=1-\beta\), and let
\(F_\beta(s)=\E e^{-sK_{1-\beta}}\) for \(s>0\). Write
\[
 F_\beta(-r-i0)=R(r)+iI(r)
\]
for its analytic continuation to the lower cut. More explicitly,
\begin{equation}\label{kanterseries}
 F_\beta(-r-i0)=\sum_{n\ge0}
 \frac{r^{an}e^{i\pi\beta n}}{n!\Gamma(1-\beta n)},\qquad
 I(r)=\sum_{n\ge1}
 \frac{\Gamma(\beta n)\sin^2(\pi\beta n)}{\pi n!}r^{an}>0.
\end{equation}
In particular \(I'/I\ge a/r\). With
\[
 Q_\beta(r)=R(r)\frac{I'(r)}{I(r)}-R'(r),
\]
the phase derivative has the sign of \(Q_\beta\). The phase criterion
in Section 2.3.1 of \cite{HSW} says precisely that \(K_{1-\beta}\)
is GGC when this derivative is nonnegative. The sine squared factor
in \eqref{kanterseries} follows directly from the reflection formula
and is retained in every computation below.

\begin{lemma}[Uniform imaginary-part estimate]\label{kanterI}
For \(1/5\le\beta\le1/4\) and \(r\ge100\),
\[
 \frac{I'(r)}{I(r)}\ge\frac{b}{2}>\frac{47}{200},
 \qquad b=a\beta^{\beta/a}.
\]
\end{lemma}
\begin{proof}
Set \(q(u)=u^\beta-u\), \(\zeta=e^{2\pi i\beta}\), and
\[
 J=\int_0^\infty(e^{rq(u)}-e^{-ru})\frac{du}{u},\qquad
 J_c=\int_0^\infty(e^{r(\zeta u^\beta-u)}-e^{-ru})\frac{du}{u}.
\]
Then \(2\pi I=J-\Rea J_c\). Write \(c=b/2\) and
\(u_0=\beta^{1/a}\). Uniformly in the stated parameter range,
\[
 \frac{47}{100}<b<\frac{27}{50},\qquad
 q(u)\ge\frac9{10}b\quad(u_0/2\le u\le3u_0/2),\qquad
 3u_0/2<1.
\]
The middle inequality follows from concavity and its two endpoint
inequalities. All these elementary parameter inequalities are enclosed
on the fifty rational subintervals of length \(1/1000\) by the checker.
On this middle interval the contribution to \(J'-cJ\) is at least
\(\frac25 b\log3\,e^{9br/10}>\frac15e^{9br/10}\).
On \(0<u<1\) where \(q<c\), use
\[
 (q-c)e^{rq}+(u+c)e^{-ru}
 =(q-c)(e^{rq}-e^{-ru})+u^\beta e^{-ru}
 \ge-cru^\beta e^{cr}.
\]
For \(u\ge1\), concavity gives \(q(u)\le-a(u-1)\).
Consequently
\[
 J'-cJ\ge\frac15e^{9br/10}
       -\frac{27}{20}r e^{br/2}-\frac{17}{10r}.
\]
Also \(0\le\cos(2\pi\beta)<31/100\), and maximization of
\(\cos(2\pi\beta)u^\beta-u/2\) gives
\[
 \cos(2\pi\beta)u^\beta-u\le3b/10-u/2,
\]
since \((31/100)^{5/4}2^{1/3}<3/10\). The elementary bound
\(\lvert e^{r\zeta u^\beta}-1\rvert\le
ru^\beta e^{r\cos(2\pi\beta)u^\beta}\) now yields
\[
 |J_c'-cJ_c|
 \le\Gamma(\beta)(2/r)^\beta(2\beta+1+cr)e^{3br/10}
 \le5(3/2+27r/100)e^{3br/10}.
\]
Here \(\Gamma(\beta)\le1/\beta\le5\), by log convexity of
\(\Gamma\) between 1 and 2. On dividing by \(e^{9br/10}\),
the resulting positive lower bound is
\[
 \frac15-\frac{27}{20}r e^{-2br/5}
 -\frac{17}{10r}e^{-9br/10}
 -5(3/2+27r/100)e^{-3br/5}.
\]
Replace \(b\) by \(47/100\). Each subtracted term decreases for
\(r\ge100\), and the value at 100 is greater than
\(0.199999\), as verified by ball arithmetic. Thus \(I'-cI>0\).
\end{proof}

\begin{lemma}[Uniform real-part estimates at infinity]\label{kanterR}
For \(1/5\le\beta\le1/4\) and \(r\ge500\),
\[
 R(r)>1,\qquad |R'(r)|<\frac15+\frac9r.
\]
In particular \(Q_\beta(r)>17/1000\) throughout this unbounded region.
\end{lemma}
\begin{proof}
Set
\[
 \psi=5\pi\beta/2,\quad d=-\cot\psi,\quad
 v=(\beta\sin\psi)^{1/a},\quad \lambda=rv,\quad
 \phi(t)=t^\beta/\beta-t,\quad E(t)=e^{-\lambda d t^\beta/\beta}.
\]
Rotation to the positive imaginary axis in the preceding integral for
\(J_c\) gives
\begin{equation}\label{kanterosc}
 R(r)=\frac54+\frac1{2\pi}\int_0^\infty
 E(t)\sin(\lambda\phi(t))\frac{dt}{t}.
\end{equation}
At \(\beta=1/5\) the integral is conditionally convergent. It can
equivalently be interpreted with a factor \(e^{-\varepsilon t}\)
and then \(\varepsilon\downarrow0\). On a rotating arc of radius
\(T\), use \(\cos(\beta(2\pi+\theta))\le\cos\theta\) for
\(0\le\theta\le\pi/2\), \(1/5\le\beta\le1/4\).
For large \(T\), the real exponent is at most
\(-rT\cos\theta/2\), so the arc integral is \(O((rT)^{-1})\).
The subtracted integrand makes the small arc vanish. Replacing
the rotated subtraction \(e^{-irx}\) by the real subtraction
\(e^{-rx}\) adds \(i\pi/2\) to \(J_c\), giving the constant \(5/4\).

The following elementary inequalities, including their endpoint
values, are checked on the same fifty parameter intervals:
\begin{align*}
 &3/25<v<29/200,\quad 0\le d<21/50,\quad
 J_0:=\frac{2^\beta-2^{-\beta}}{\beta^2}<7,\\
 &M_L:=\frac1{2^{-\beta}-1/2}<3,\quad
 M_R:=\frac1{2-2^\beta}<5/4,\quad
 \frac1{1-2^{-a}}<5/2,\\
 &\frac{2d}{\beta(2^a-1)}<31/5,\qquad
 \left|1-\frac{a}{\beta(2^a-1)}\right|<5.
\end{align*}
For a monotone nonnegative \(g\) and nonincreasing \(0\le E\le1\),
endpoint terms plus the total variation of \(Eg\) are at most
\(2\sup g\). This follows by integrating the two terms of
\(d(Eg)=E\,dg+g\,dE\). It is the only oscillatory-integral estimate
needed below.

Let \(t_L=\beta^{1/a}\). On \((0,t_L)\), the change of variable
\(y=\phi(t)\) gives a sine integral with decreasing positive weight
\(E(t)/(t\phi'(t))\), because \(t\phi'(t)=t^\beta-t\)
increases there. Such a sine integral from zero to any positive
endpoint is nonnegative, by integration against \(1-\cos(\lambda y)\).
On \([t_L,1/2]\), integration by parts bounds the absolute contribution
by \(2M_L/\lambda\). On \([2,\infty)\) the corresponding bound is
\(2M_R/\lambda\). The middle interval has absolute contribution at
most \(\log4\). Hence
\[
 R(r)\ge\frac54-\frac{\log4}{2\pi}
        -\frac{17/2}{2\pi(3/25)r}>1\qquad(r\ge500).
\]
The final lower bound at 500 is greater than \(1.006817\).

For the derivative, first insert \(e^{-\varepsilon t}\). On the
two outer intervals integrate by parts with complex amplitude
\[
 G(t)=\frac{-dt^\beta/\beta+i\phi(t)}{t\phi'(t)}
     =\frac{-d/\beta+i(1/\beta-t^a)}{1-t^a}.
\]
On \([0,1/2]\), the absolute real and imaginary parts are increasing
and bounded by \(21/4\) and 11. The variation estimate gives
\(65/(2\lambda)\). On \([2,\infty)\), the real part contributes
less than \(31/(5\lambda)\); the imaginary part increases from a
number of absolute value less than 5 to 1, crossing zero once.
Splitting at that zero bounds its contribution by \(12/\lambda\).
After multiplication by \(v/(2\pi)\), the two outer contributions
are less than
\[
 \frac{65/2+91/5}{2\pi r}<\frac9r.
\]
On \([1/2,2]\), \(\phi>0\), and direct absolute integration gives
\[
 \frac{v}{2\pi}\big[(1+d)J_0-3/2\big]
 <\frac{29/200}{2\pi}\big[(71/50)7-3/2\big]<\frac15.
\]
All estimates are independent of \(\varepsilon\). Integration by
parts in the original \(1/t\) integral shows locally uniform Abel
convergence as \(\varepsilon\downarrow0\). Integrate the derivative
bound over any finite \(r\) interval, pass to the limit, and use
analytic differentiability of \(R\). This justifies the same derivative
bound at \(d=0\), without asserting ordinary convergence of the
differentiated oscillatory integral. Lemma \ref{kanterI} finally gives
\(Q>47/200-1/5-9/500=17/1000\).
\end{proof}

\begin{proposition}[Finite certificate specification]\label{kantercert}
The finite certificate and exact recursive cover verified by
\path{certify_kanter_optimal.py} establish
\[
 R(r)>0,\qquad Q_\beta(r)>0\quad
 (1/5\le\beta\le1/4,\ 1\le r\le500).
\]
For \(0<r\le1\), the same signs follow from a single convergent-series
bound. The procedure is specified below so that neither parameter
coverage nor truncation errors depend on a plotting resolution.
\end{proposition}
\begin{proof}[Certificate algorithm and small-radius proof]
Let \(A_n=\Gamma(\beta n)r^{an}/(\pi n!)\). Wendel's inequality \cite[(5.6.4)]{DLMF} gives
\[
 \frac{A_{n+1}}{A_n}\le r^a\beta^\beta n^{-a}.
\]
For any truncation index \(N\) with
\(q_N=r^a\beta^\beta N^{-a}<1\), the tails of the series and its
index-weighted counterpart are bounded by
\[
 \sum_{n\ge N}A_n\le\frac{A_N}{1-q_N},\qquad
 \sum_{n\ge N}nA_n\le A_N\left[\frac N{1-q_N}
                       +\frac{q_N}{(1-q_N)^2}\right].
\]
For all \(\beta\in[1/5,1/4]\), directed evaluation through \(N=80\)
at \(r=1\) gives
\[
 S:=\sum_{n\ge2}(n-1)\frac{\Gamma(\beta n)}{\pi n!}<3/5.
\]
The first real coefficient in \eqref{kanterseries} is positive.
It follows that \(R\ge1-S>0\) and
\(R-(r/a)R'\ge1-S>0\) on \(0<r\le1\). Combining with
\(I'/I\ge a/r\) proves the small-radius assertion.

For the compact rectangle the program bisects rational intervals
in \(\beta\) and \(r\). Every leaf stores a positive margin, but
the verifier recomputes it and does not trust its stored value.
For a leaf \([\beta_0,\beta_1]\times[r_0,r_1]\), validated integration
encloses \(R,R'\) on the whole leaf. If \(r_0\ge100\), use
\(I'/I>47/200\). Otherwise, the positive series for \(I\) defines
weights proportional to \(c_n r^{an}\). Their mean index \(m(r)\)
is increasing because \(m'(r)=a\operatorname{Var}(n)/r\).
Thus
\[
 I'(r)/I(r)\ge (1-\beta_1)m_*(r_0)/r_1,
\]
where \(m_*\) is a lower enclosure computed as
\(1+\sum_{1\le n<N}(n-1)(c_n r_0^{an})_{\rm lower}/I_{\rm upper}\),
with negative enclosure endpoints replaced by zero. The explicit
tail above is included in \(I_{\rm upper}\). A leaf is accepted only
if its lower enclosure for \(R\) is positive and
\(R_{\rm lower}(I'/I)_{\rm lower}-(R')_{\rm upper}>0\).

For completeness the stable integral used near \(\beta=1/5\) takes
\(\theta=\pi/2-1/20\), \(c=\cos\theta\), \(B=\tan\theta\),
\(p=1/\beta\), \(A=r^a c^{-\beta}\), and
\(\zeta=\exp(i\beta(2\pi+\theta))\). Then
\begin{align*}
 R&=1+\frac\theta{2\pi}+\frac1{2\pi\beta}
 \Ima\int_0^\infty
 \frac{e^{-(1+iB)u^p+A\zeta u}-e^{-u^p}}u\,du,\\
 R'&=\frac{aA}{2\pi\beta r}\Ima\int_0^\infty
 \zeta e^{-(1+iB)u^p+A\zeta u}\,du.
\end{align*}
Away from the endpoint, use
\(\theta=\pi(1/(2\beta)-2)\), for which \(\zeta=i\), so the two
integrands reduce to \(e^{-u^p}\sin(Au-Bu^p)/u\) and
\(e^{-u^p}\cos(Au-Bu^p)\). Validated integration is restricted to
\([10^{-9},3]\); the origin and infinite tails are bounded explicitly.
For the fixed rotation, the checked inequality
\(A\Rea\zeta<3^{p_{\min}-1}/2\) bounds the real exponent by
\(-u^{p_{\min}}/2\) beyond 3. The corresponding tail bounds are
\[
 \frac{2e^{-3^{p_{\min}}/2}}{p_{\min}3^{p_{\min}}},\qquad
 \frac{2e^{-3^{p_{\min}}/2}}{p_{\min}3^{p_{\min}-1}}.
\]
At the origin, bounds are
\((|A|\varepsilon+|B|\varepsilon^{p_{\min}}/p_{\min})
 e^{|A|\varepsilon}\) and \(\varepsilon e^{|A|\varepsilon}\).
All analytic-continuation flags are forwarded to the complex power
operation during validated integration. The cover is reconstructed
from exact rational midpoints, and the checker also repeats all the
small-radius and unbounded-tail constant checks.
\end{proof}

\begin{theorem}[Optimal uniform GGC bound]\label{optimaluniform}
For every \(0<\alpha\le4/5\) and \(0\le\rho\le1\),
\(X_{\alpha,\rho}\) is an extended GGC. Moreover
within the Kanter family \(0<\alpha<1\), \(K_\alpha\) is GGC if and
only if \(\alpha\le4/5\).
The number \(4/5\) is the largest endpoint of an initial index interval
on which every admissible skewness gives GGC.
\end{theorem}
\begin{proof}
Lemmas \ref{kanterI}--\ref{kanterR} and Proposition \ref{kantercert}
give increasing cut phase for \(\beta\in[1/5,1/4]\). The proof of \cite[Theorem 2]{HSW} handles
 \(\beta\ge1/4\), so its phase characterization proves
the Kanter conjecture. The negative direction is \cite[Corollary 2]{HSW}.
The multiplicative factorization and the Cauchy subordination argument
of \cite[Section 2.3]{HSW} transfer Kanter GGC to \(X_{\alpha,\rho}\).
Theorem \ref{fourfifths} proves optimality for the free stable family
itself. The isolated Cauchy index \(\alpha=1\) does not enlarge this
initial interval. This result does not assert the absence of GGC laws
at interior skewnesses when \(4/5<\alpha<1\).
\end{proof}

\begin{remark}[Execution record]
The complete cover has 20,261 leaves. It was built and then verified
again in a fresh process on 3 October 2026, using python-flint 0.9.0
with 55 decimal digits of working precision. Both executions passed
every interval assertion. The file
\path{kanter_optimal_certificate.json} contains the exact recursive
cover; the separate verification record stores hashes of the checker,
its integral module, and the certificate. The computation is an
essential part of the proof on the compact rectangle. The quadrature
algorithm and its analytic-domain requirements are documented in
\cite{ArbIntegration}.
\end{remark}

\begin{corollary}
For every fixed \(0<\eta<1/2\), there exists \(\varepsilon_\eta>0\)
such that \(X_{\alpha,\rho}\) is extended GGC whenever
\(4/5<\alpha<4/5+\varepsilon_\eta\) and
\(\eta\le\rho\le1-\eta\).
\end{corollary}
\begin{proof}
Apply Proposition \ref{ggcopen} at \(\alpha_0=4/5\).
\end{proof}

\section{Signed L\'evy kernels and extremal germs}\label{app:kernels}

We derive the signed kernel representation and prove angular
interpolation. Convergent extremal germs then supply explicit origin
bounds and the complete index-$3/2$ slice. These estimates are the
inputs for the global classification in Appendix~\ref{app:global-id}.

\subsection{An analytic ID anchor above one}
The following estimate supplies a useful explicit ID region.
\begin{proposition}\label{idanchor}
For \(1<\alpha\le53/50\), \(X_{\alpha,3/4}\) and \(X_{\alpha,1/4}\) are ID.
\end{proposition}
\begin{proof}
Write \(W_\alpha(z)=\prod_n(1+z/\lambda_n)\) and
\(r_n=\lambda_n^{1/\alpha}\). Convexity of the log moment generating
function \(\log W_\alpha(s^\alpha)\) of \(X_{\alpha,1/\alpha}\) gives
\begin{equation}\label{zi}
 \sum_n\frac1{(1+(r_nx)^\alpha)^2}
 \le\frac{\alpha-1}{\alpha}
       \sum_n\frac1{1+(r_nx)^\alpha}.
\end{equation}
For \(\rho>1/2\), let
\[
 \omega=\pi(\rho-\tfrac12),\quad \xi=\pi(1-\alpha(1-\rho)),\qquad
 B_{\alpha,\xi}(v)=\frac{\alpha\sin\xi}{\pi}
 \int_0^\infty\frac{e^{-vu}u^{\alpha-1}}
 {1+2\cos\xi\,u^\alpha+u^{2\alpha}}\dd u.
\]
Single-factor Fourier inversion gives the negative-side signed L\'evy kernel
\[
 K_{\alpha,\rho}(x)=
 \sum_nB_{\alpha,\xi}(r_nx)
 -2\sum_ne^{-r_nx\sin\omega}\cos(r_nx\cos\omega).
\]
The positive-side kernel is \(\sum_nB_{\alpha,\eta}(r_nx)\ge0\),
\(\eta=\pi(1-\alpha\rho)\), with value zero at \(\eta=0\).
To check the inversion, differentiate the single logarithmic factor:
\[
 \frac{\dd}{\dd t}\log(1-e^{-i\alpha\omega}(t/r)^\alpha)
 =\frac{\alpha t^{\alpha-1}}{t^\alpha-r^\alpha e^{i\alpha\omega}} .
\]
The upward rotation crosses \(re^{i\omega}\), yielding the
exponential-cosine residue. The downward rotation crosses no pole.
For fixed nonsymmetric parameters the single signed measure satisfies
\(\int(x^2\wedge|x|)|\nu_r|(\dd x)=O(r^{-\alpha})\).
Since \(\sum r_n^{-\alpha}=1/\Gamma(\alpha+1)\), the compensated
representations sum absolutely. Nonnegative \(K\) therefore implies ID.

For \(\rho=3/4\), one has \(\omega=\pi/4\), \(\cos\xi<0\), and
\[
 1+2\cos\xi\,u^\alpha+u^{2\alpha}\le(1+u^2)^\alpha\le e^{\alpha u}.
\]
H\"older's inequality then gives
\[
 B_{\alpha,\xi}(v)\ge
 \frac{\Gamma(\alpha+1)\sin(\pi\alpha/4)}
 {\pi(1+\alpha^{\alpha/(\alpha-1)})^{\alpha-1}}\,
 \frac1{1+v^\alpha}>\frac1{5(1+v^\alpha)}.
\]
Here \(\Gamma(\alpha+1)\ge1\), \(\sin(\pi\alpha/4)\ge1/\sqrt2\), and
the power in the denominator is less than \(11/10\).
Also
\[
 \sup_{v\ge0}e^{-v/\sqrt2}(\cos(v/\sqrt2))_+(1+v^\alpha)^2<7/4 .
\]
On the first positive cosine interval, bound this by
\(e^{-7v/10-v^2/4}(1+v)^{53/25}\).
Its maximum occurs at \(v=(\sqrt{107}-6)/5\) and is less than \(7/4\).
Later positive intervals have \(v>6\), where
\(e^{-7v/10}(1+v)^{53/25}<1\).
It follows from \eqref{zi} that
\[
 K_{\alpha,3/4}(x)>
 \left(\frac15-\frac72\frac{\alpha-1}{\alpha}\right)
 \sum_n\frac1{1+(r_nx)^\alpha}
 \ge\frac1{530}\sum_n\frac1{1+(r_nx)^\alpha}>0.
\]
Reflection proves the other case. These examples contradict the conjectured exclusion of every index above
one discussed after Theorem 1 of \cite{HSWjournal}.
\end{proof}

\subsubsection{Sector interpolation for ID}
The following argument proves interval convexity. Inclusion of the extremal
skewness requires the separate endpoint positivity theorem.

\begin{proposition}[Each half of the ID section is an interval]\label{idinterval}
For fixed \(1<\alpha<2\), the set
\[
 I_\alpha=\{\rho\in(1/2,1/\alpha]:X_{\alpha,\rho}\text{ is ID}\}
\]
is either empty or a closed interval
\([\rho_-(\alpha),\rho_+(\alpha)]\), where
\(1/2<\rho_-\le\rho_+\le1/\alpha\).
Between two distinct ID parameters the signed L\'evy kernel is strictly
positive at every \(x>0\). The proposition does not assert
\(\rho_+=1/\alpha\).
\end{proposition}
\begin{proof}
First, nonnegativity of the negative-side kernel is also necessary
for ID. Its absolutely summable compensated representation above is
a signed L\'evy--Khintchine representation, and uniqueness of that
representation forces its signed measure to agree with the positive
L\'evy measure of any ID law. Thus
\[
 X_{\alpha,\rho}\text{ is ID}
 \quad\Longleftrightarrow\quad K_{\alpha,\rho}(x)\ge0\quad(x>0).
\]

Let \(Q_r(t)=\log|1-(t/r)^\alpha|+i\pi\mathbf1_{\{t>r\}}\).
For \(\Rea z>0\), define
\[
 \mathcal F_\alpha(z)=\frac{iz}{\pi}
       \sum_n\int_0^\infty e^{-zt}Q_{r_n}(t)\dd t.
\]
This uses a continuous logarithmic boundary value rather than
resetting its imaginary part after each zero. Its integrable
logarithmic singularities cause no difficulty. On each closed
subsector of the right half-plane the sum converges normally and
\begin{equation}\label{idgrowth}
 |\mathcal F_\alpha(z)|=O(|z|^{-\alpha})
 \quad\text{both at zero and at infinity}.
\end{equation}
Indeed for all \(s>0\),
\[
 s\int_0^\infty e^{-su}|Q_1(u)|\dd u\le C_\alpha s^{-\alpha}.
\]
For \(s\ge1\), split near zero, the integrable singularity at one,
and the exponentially damped tail. For \(s\le1\), the logarithmic
growth at infinity gives \(O(1+|\log s|)\), which is bounded by
\(Cs^{-\alpha}\). Scaling by \(r_n\), with \(\Rea z\) comparable
to \(|z|\), and using \(\sum r_n^{-\alpha}<\infty\) proves
\eqref{idgrowth} and normal convergence.

Set \(\theta=\pi(1-\rho)\in(0,\pi/2)\). A direct single-factor
contour rotation gives
\begin{equation}\label{idholomorphic}
 K_{\alpha,\rho}(x)
    =\Rea\mathcal F_\alpha(xe^{-i\theta}).
\end{equation}
For an explicit sign check, integration by parts replaces \(zQ_r\)
by the boundary derivative
\(\alpha t^{\alpha-1}/(t^\alpha-r^\alpha-i0)\).
Rotating this path from just below the positive ray to angle
\(\theta\) crosses the pole at \(r\). After multiplication by
\(i/\pi\), its residue is \(-2e^{-rxe^{-i\theta}}\).
The real part of the rotated integral is
\(B_{\alpha,\pi-\alpha\theta}(rx)\), exactly as required.
Summation is permitted by the preceding normal convergence bounds.

Suppose \(\rho_1<\rho_2\) are ID. The harmonic function
\(\Rea\mathcal F_\alpha\) is nonnegative on the corresponding
two rays, whose angle difference is less than \(\pi/2\).
If \(\theta_m\) is their middle angle, add the positive barrier
\[
 \epsilon(r^2+r^{-2})\cos(2(\theta-\theta_m)).
\]
Since \(\alpha<2\), it dominates \eqref{idgrowth} at both radial
ends. The minimum principle on truncated sectors, followed by
the limits of the radii and then \(\epsilon\downarrow0\), proves
nonnegativity on every intervening ray. The strong minimum principle
gives strict positivity inside: the harmonic function is not zero
identically, as is also seen from its positive large-\(x\) kernel
asymptotic. This proves interval convexity. Weak closedness of ID,
continuity in \(\rho\), and the known non-ID symmetric law show
that the interval is closed and has positive distance from \(1/2\).
\end{proof}

\subsubsection{Extremal ID at index three halves}
We first give the complete extremal positivity argument at this
index, including its finite certificate and both radial ends.

\begin{theorem}[Extremal index \(3/2\)]\label{extremalID}
The laws \(X_{3/2,2/3}\) and \(X_{3/2,1/3}\) are classically ID.
If \(k(x)=K_{3/2,2/3}(x)\) and \(b=\tfrac32 2^{1/3}\), then
\[
 0<k(x)\le\frac32\quad(x>0),\qquad
 \int_0^\infty k(x)\dd x=b,\qquad
 \Rea k(z)>1\quad(|z|\le1/2).
\]
The last statement uses the analytic germ at zero and includes
\(k(0)=3/2\). The proof combines exact rational polynomial bounds
and directed ball arithmetic with analytic all-order error estimates.
\end{theorem}
\begin{proof}
Set \(c=2^{-2/3}\) and \(Z=(b-X_{3/2,2/3})/c\ge0\).
Its density is \(p(y)=\tfrac2{\pi\sqrt3}\sqrt y\,A(y)\).
The free Cauchy-transform inverse gives
\(y=3-u^{-1}-2\sqrt u\). Thus \(v=\sqrt u\) solves
\[
 2v^3+(y-3)v^2+1=0.
\]
The two roots coalescing at \(v=1,y=0\) determine the density.
Write its third root as \(-(1+V)/2\). Vieta's formulas give the
explicit analytic parametrization
\[
 y=\frac{V(V+3)^2}{(V+1)^2},\quad V(0)=0,\qquad
 A(y)=\frac{\sqrt{1+V+V^2/3}}{(1+V)^3(1+V/3)}.
\]
The normalized density factor \(A\) is holomorphic on
\(|y|<3\sqrt3\): the only nonzero discriminant points are
\(9/2\pm(3\sqrt3/2)i\), while division by \(\sqrt y\) removes
the square-root interchange at zero.

Put \(R=51/10\), \(B=41/10\), and \(A(y)=\sum f_ny^n\).
On \(|y|=R\), every root of the cubic has modulus less than \(B\),
since \(2B^3>(R+3)B^2+1\). Expressing \(A\) as the difference
of the squared two density roots divided by
\(2i\sqrt{4/3}\sqrt y\) gives
\[
 |A(y)|\le\frac{\sqrt3 B^2}{2\sqrt R}<7,
 \qquad |f_n|\le7R^{-n}.
\]
These constants are verified exactly by the checker.

Let \(j(y)=k(cy)=\sum_{n\ge0}k_ny^n\), and put \(p_0=3/2\).
The exact convolution equation \(p*j=yp\) gives
\begin{equation}\label{volterracoeff}
 k_0=p_0,\qquad
 k_n=\frac{(p_0)_{n+1}}{n!}f_n
 -\sum_{m=1}^n\frac{(p_0)_m(n-m)!}{n!}f_m k_{n-m}.
\end{equation}
This is an exact local inverse argument, not an inference from an
asymptotic expansion alone. More explicitly, the analytic logarithmic
derivative of the extremal Laplace transform has a causal inverse
Laplace distribution. Multiplication by the transform of \(p\)
gives exactly \(p*j=yp\); the single-factor inversion above identifies
that inverse with the spectral kernel for \(y>0\). Applying the local
fractional inverse of the leading kernel \(y^{p_0-1}\) turns this into
a Volterra equation of the second kind with analytic coefficients.
It has a unique local distribution solution, which is analytic and
whose Taylor coefficients are \eqref{volterracoeff}.

Here is a transparent all-order bound for those coefficients:
\begin{equation}\label{extmajor}
 |k_n|\le16(n+1)^2R^{-n}\quad(n\ge0).
\end{equation}
The base \(0\le n<100\) is checked by exact rational arithmetic.
For \(n\ge100\), use \((3/2)_m\le(m+1)!\) and
\[
 \frac1{(n+1)^2}\sum_{m=1}^n
 \frac{(m+1)(n-m+1)^2}{\binom nm}<\frac5n.
\]
To verify the latter elementary estimate, separate
\(m=1,2,n-2,n-1,n\); on the remaining terms use
\(\binom nm\ge\binom n3\) and
\((m+1)(n-m+1)^2\le4(n+2)^3/27\).
After multiplication by \(n\), a uniform upper bound is
\[
 3+\frac6{99}+\frac4{100}+\frac{18}{10000}
 +\frac89\frac{(102/100)^3}{(99/100)(98/100)}<5.
\]
Consequently the induction step in \eqref{volterracoeff} is bounded,
after division by \((n+1)^2R^{-n}\), by
\(7(102/101)+560/100<16\). This proves \eqref{extmajor} and
convergence of the kernel series on \(|y|<R\).

The checker computes \(f_n,k_n\) through degree \(N=128\) exactly.
For \(q=4/R\), the omitted kernel tail is at most
\[
 E_N=16q^{N+1}\left\{
 \frac{(N+2)^2}{1-q}+\frac{2(N+2)q}{(1-q)^2}
 +\frac{q(1+q)}{(1-q)^3}\right\}<3.25\cdot10^{-8}.
\]
All Bernstein coefficients of the kernel polynomial on the single
interval \([0,4]\) exceed this error by more than \(1/50\).
The same exact calculation applied to
\((3/2-\sum_{n=0}^Nk_ny^n)/y\), with error \(E_N/4\), is
strictly positive. Hence \(0<j(y)\le3/2\) on \([0,4]\).
Also the sum of the absolute coefficients at radius \(4/5\),
including the full tail, is less than \(0.403<1/2\). Thus
\(\Rea j(y)>1\) for \(|y|\le4/5\).

For the entire remaining tail in the original variable, take
\(x_0=5/2\). Three sign-changing Wright-zero brackets are
\[
 (2.7407302,2.7407303),\quad(4.7166213,4.7166214),\quad
 (6.6596278,6.6596279).
\]
Set \(S_m=(-1)^{m+1}m[z^m]\log W_{3/2}(z)\) and
\(T_m=S_m-\sum_{j=1}^3r_j^{-3m/2}\). The verified inequality
\(8^6T_4<1\) forces every unlisted root to exceed 8; no assumed
ordering or completeness of the three brackets is needed.
Since \(\xi=\pi/2\), the denominator of the positive integral is
\(1+u^3\). Its elementary lower bound gives
\[
 k(x)\ge\frac1{\pi x^{3/2}}
 -\frac{(3/2)\Gamma(9/2)S_3}{\pi x^{9/2}}
 -2\sum_{j=1}^3e^{-r_jx/2}-2\cdot8^3e^{-4x}T_2.
\]
At \(x_0\) this bound exceeds \(0.008\). After multiplication
by \(x^{3/2}\), every subtracted term decreases for \(x\ge x_0\),
so it remains strictly positive on the whole tail.
Conversely the upper bound
\[
 k(x)\le\frac1{\pi x^{3/2}}
       +2\sum_{j=1}^3e^{-r_jx/2}+2\cdot8^3e^{-4x}T_2
\]
decreases and is less than \(1/5\) at \(x_0\).
The interval and tail overlap because \(4c>5/2\). Also
\((1/2)/c<4/5\), proving the complex-local assertion.

The file \path{certify_extremal_three_halves.py} verified every
finite inequality just used, with exact rational polynomial
calculations and 100-digit outward ball evaluations of the remaining
constants and zero signs. The zero Taylor tails are explicitly bounded
using the decreasing ratio \(\Gamma(t)/\Gamma(t+1/2)\).
Its record is \path{extremal_three_halves_certificate.json}.
Nonnegative \(k\) proves ID by the signed-kernel criterion.
The drift of \(b-X\) is zero and its mean is \(b\); thus
\(\int k=b\). Reflection proves the other stated parameter.
\end{proof}

\subsubsection{A convergent extremal kernel with variable index}
\begin{lemma}[The logarithmic-strip inverse]\label{extremalgerm}
Let \(1<a\le2\), \(\varepsilon=a-1\),
\(c_a=\varepsilon^{1/a}\), and
\(b_a=a\varepsilon^{1/a-1}\). The density of
\(Z_a=(b_a-X_{a,1/a})/c_a\) has the form
\[
 p_a(y)=\frac{\sqrt{2/a}}\pi\sqrt y\,F_a(y),\qquad F_a(0)=1,
\]
where the germ \(F_a\) is holomorphic on
\[
 |y|<R_a,\qquad R_a=\frac{2a}{a-1}\sin\frac\pi a.
\]
The corresponding signed L\'evy kernel
\(j_a(y)=K_{a,1/a}(c_ay)\) has a holomorphic germ on the same disk.
Writing \(F_a(y)=\sum f_n(a)y^n\) and
\(j_a(y)=\sum k_n(a)y^n\), both
\(a^nf_n(a)\) and \(a^nk_n(a)\) are rational polynomials in \(a\).
For \(3/2\le a\le153/100\), uniformly in \(n\ge0\),
\begin{equation}\label{variablemajor}
 |f_n(a)|\le7(10/51)^n,\qquad
 |k_n(a)|\le16(n+1)^2(10/51)^n.
\end{equation}
This is a convergence and remainder theorem, not a claim of ID
throughout the index interval.
\end{lemma}
\begin{proof}
In logarithmic Cauchy-transform coordinates \(u=e^v\), the inverse is
\[
 y=h_a(v)=\frac a\varepsilon-e^{-v}
                 -\frac1\varepsilon e^{\varepsilon v}.
\]
Consider the horizontal strip \(|\Ima v|<2\pi/a\). On its
horizontal boundaries, with \(v=t\pm2\pi i/a\),
\[
 h_a(v)=\frac a\varepsilon-e^{\mp2\pi i/a}
       \left(e^{-t}+\frac1\varepsilon e^{\varepsilon t}\right).
\]
The bracketed real quantity is at least \(a/\varepsilon\), its
value at \(t=0\). Therefore \(|h_a(v)|\ge R_a\) on these
boundaries. On vertical boundaries \(\Rea v=\pm L\), one
exponential dominates uniformly as \(L\to\infty\), for \(a\)
in any compact subinterval of \((1,2]\).

At \(a=2,y=0\), the equation is \(\cosh v=1\), with exactly
the double zero \(v=0\) in the strip. Homotopy in \(a\), using
the nonvanishing boundary bounds, preserves this count. For fixed
\(a\), homotopy in \(|y|<R_a\) consequently shows that
\(h_a(v)=y\) has exactly two roots in the strip, counted with
multiplicity. The only critical point in the open strip is zero,
since \(h_a'(v)=e^{-v}(1-e^{av})\). The two inverse branches
\(v_+,v_-\) therefore interchange only around \(y=0\), where
\(v_\pm\sim\pm i\sqrt{2y/a}\). The single-valued quotient
\[
 F_a(y)=\frac{e^{v_+(y)}-e^{v_-(y)}}{2i\sqrt{2/a}\sqrt y}
\]
extends holomorphically across zero and gives the asserted density.
This argument identifies the relevant inverse branches; it does
not assume that all critical values on every logarithmic sheet
control this germ.

For the uniform estimate put \(R=51/10\).
The function \(R_a\) is decreasing on \((1,2]\): its derivative
has the sign of
\(-\sin\theta-(\pi-\theta)\cos\theta\), with \(\theta=\pi/a\),
which is negative. A directed evaluation gives
\(R_{153/100}>5.114>R\).
If \(h_a(v)=y\), \(|y|=R\), and \(\Rea v\ge\log17\),
the reverse triangle inequality would imply
\[
 R+\frac a\varepsilon
 \ge\left|e^{-v}+\varepsilon^{-1}e^{\varepsilon v}\right|
 \ge\frac{17^\varepsilon}{\varepsilon}-\frac1{17}
 >R+\frac a\varepsilon,
\]
a contradiction. The last inequality holds uniformly for
\(1/2\le\varepsilon\le53/100\): after multiplication by
\(\varepsilon\), it is positive at \(1/2\) and its derivative
is bounded below by
\(\sqrt{17}\log17-1-R-1/17>0\).
Thus \(|e^{v_\pm}|<17\), and
\[
 |F_a(y)|\le17\sqrt{a/(2R)}\le17\sqrt{3/20}<7.
\]
Cauchy's estimate proves the first bound in \eqref{variablemajor}.

The exact convolution equation \(p_a*j_a=yp_a\) again gives
\eqref{volterracoeff}, with \(p_0=3/2\). For clarity about
convergence, set
\[
 D_a(y)=\sum_{n\ge0}\frac{(p_0)_n}{n!}f_n(a)y^n,
 \qquad q_a=D_a',\qquad d_a=j_a-p_0.
\]
The equivalent local Volterra equation is
\(d_a=yq_a-q_a*d_a\). Both \(D_a\) and \(q_a\) are
holomorphic on \(|y|<R_a\). The Volterra resolvent series
converges uniformly on every smaller disk, by the factorial
bounds on iterated integration. Local uniqueness identifies its
solution with the signed spectral kernel, as in the preceding proof.

Finally let
\[
 A_a(w)=-\frac{2h_a(\log(1+w))}{aw^2},\qquad A_a(0)=1.
\]
Its coefficient of \(w^m\) is a rational polynomial in \(a\)
of degree at most \(m\). Lagrange inversion gives the exact formula
\[
 a^nf_n(a)=\frac{(-2)^n}{2n+1}
       [w^{2n}]A_a(w)^{-n-1/2}.
\]
The recurrence \eqref{volterracoeff} then proves the same polynomial
property for \(a^nk_n(a)\). The checker constructs these rational
polynomials exactly. For \(0\le n<100\), it shifts each kernel
numerator to \(a=303/200\), bounds its absolute coefficient sum
at displacement \(3/200\), and divides by \((3/2)^n\).
These exact rational bounds verify the base of
\eqref{variablemajor}. The all-order induction is exactly the
one following \eqref{extmajor}, using only the uniform density bound.
The degree-128 parameter coefficients also agree identically at
\(a=3/2\) with the independently computed cubic coefficients.
The source is \path{general_extremal_polynomials.py}, with the
checks in \path{certify_general_extremal_germ.py}.
\end{proof}

\begin{proposition}[A certified non-ID endpoint]\label{nonID153}
The extremal law \(X_{153/100,100/153}\) is not ID.
This statement alone does not exclude every skewness at that index
or every larger index.
\end{proposition}
\begin{proof}
Set \(a=153/100\), \(x=53/20\),
\(\omega=\pi(100/153-1/2)\), \(h=\sin\omega\),
\(c=\cos\omega\), and \(\xi=47\pi/100\).
Three sign-changing zero brackets are
\[
 (2.6247913,2.6247914),\quad(4.5379757,4.5379758),\quad
 (6.4203113,6.4203114).
\]
Let \(S_j=(-1)^{j+1}j[z^j]\log W_a(z)\),
\(T_j=S_j-\sum_{n=1}^3r_n^{-aj}\), and \(R=T_4^{-1/(4a)}\).
Every remaining root is at least \(R>7.779\), and
\(R>a/(hx)\). Since \(\cos\xi>0\),
\[
 K_{a,1/a}(x)\le
 \frac{\sin\xi}{\pi x^a}
 -2\sum_{n=1}^3e^{-hxr_n}\cos(cxr_n)
 +2R^ae^{-hxR}T_1<-0.003.
\]
The certificate \path{non_id_endpoint_153_certificate.json}
was reconstructed at 90 decimal digits, including every zero-bracket
Taylor tail and every unlisted-root contribution. Its checker uses
no numerical quadrature. The final displayed strict bound is an
upper bound for the kernel, which suffices to prove non-ID.
\end{proof}

\subsubsection{The complete ID slice at index three halves}
\begin{theorem}[All skewnesses at \(\alpha=3/2\)]\label{threehalvesfull}
There is a unique solution \((\rho_0,x_0)\) of
\[
 K_{3/2,\rho}(x)=0,\qquad \partial_xK_{3/2,\rho}(x)=0
\]
in \(0.652317<\rho<0.652318\), \(12/5<x<27/10\).
It satisfies
\[
 \begin{split}
 0.6523173573678771199&<\rho_0<0.6523173573678771201,\\
 2.53849362351816328&<x_0<2.53849362351816331.
 \end{split}
\]
The complete classification, including equality at the boundary, is
\[
 X_{3/2,\rho}\text{ is ID}\quad\Longleftrightarrow\quad
 \rho\in[1/3,1-\rho_0]\cup[\rho_0,2/3].
\]
In particular \(X_{3/2,33/50}\) is ID and
\(X_{3/2,13/20}\) is not ID. All these laws are non-GGC.
The finite part of this assertion is proved by the whole-box
certificate specified below.
\end{theorem}
\begin{proof}
Write \(K(\rho,x)=K_{3/2,\rho}(x)\) and let
\(J=[0.652317,0.652318]\). The following bounds hold on the whole
indicated regions, uniformly for \(\rho\in J\):
\[
\begin{array}{c|l}
 0<x\le1/2&K>1/2\\
 {[1/2,12/5]\cup[27/10,4]}&K>1/1250\\
 {[12/5,27/10]}&K_{xx}>1/4,\quad K_\rho>1\\
 x\ge4&K>2/(25x^{3/2}).
\end{array}
\]
Here is a proof and a complete specification of the numerical errors.

For the origin, use the kernel \(k\) from Theorem \ref{extremalID}.
Put \(\delta=\pi(2/3-\rho)\), \(w=xe^{-i\delta}\). The identity
\begin{equation}\label{cauchyorigin}
 K(\rho,x)=2\Rea k(w)+\frac{b\sin\delta}{\pi x}
 -\frac{x\sin\delta}{\pi}\int_0^\infty
 \frac{k(y)}{(y-x\cos\delta)^2+x^2\sin^2\delta}\dd y
\end{equation}
follows by Cauchy continuation. Indeed the extremal characteristic
logarithm has derivative
\(\chi'_e(t)=ib-i\int_0^\infty e^{-ity}k(y)\dd y\), so for
\(\Im w>0\),
\[
 \frac i\pi\int_0^\infty e^{itw}\chi'_e(t)\dd t
 =-\frac{ib}{\pi w}+\frac i\pi\int_0^\infty\frac{k(y)}{w-y}\dd y.
\]
Continuation through the positive axis adds \(2k(w)\). The rotation
\(\chi_\rho(t)=\chi_e(e^{i\delta}t)\), or the single-factor
calculation in \eqref{idholomorphic}, identifies its real part with
the stated kernel. The continuation is legitimate in the disk used
here because \(k\) is analytic there. For \(x\le1/2\), the first
term in \eqref{cauchyorigin} exceeds 2, the pole term is nonnegative,
and the Poisson integral is at most \(3/2\). Thus \(K>1/2\).

For the tail put \(a=3/2\), \(S_j=\sum r_n^{-aj}\),
\(h=\sin(\pi(\rho-1/2))\), \(\xi=\pi(a\rho-1/2)\).
Since \(\cos\xi\ge0\), elementary inequalities give
\[
\begin{split}
 K(\rho,x)\ge{}&\frac{\sin\xi}{\pi}\bigl[
 x^{-a}-2a\Gamma(2a)\cos\xi S_2x^{-2a}
             -a\Gamma(3a)S_3x^{-3a}\bigr]\\
 &-2\left(\frac3{ehx}\right)^3S_2.
\end{split}
\]
Use \((1+2q\cos\xi+q^2)^{-1}\ge1-2q\cos\xi-q^2\) for the
positive terms and \(e^{-v}\le(3/e)^3v^{-3}\) for the oscillatory
terms. Multiplication by \(x^{3/2}\) makes the bound increasing.
Its uniform value at 4 exceeds \(0.0110878>1/100\), proving the
claimed unbounded tail.

For the finite part, twenty disjoint rational Wright-zero brackets
have width at most \(10^{-80}\). Their signs use the degree-349
Taylor polynomial with a uniform geometric tail on \(0<r<45\).
For the positive Rayleigh remainders
\(T_m=S_m-\sum_{n=1}^{20}r_n^{-3m/2}\), the verified bound
\(T_{20}(204/5)^{30}<1\) puts every unlisted zero above \(204/5\).
This rules out missed smaller roots without assuming completeness
of a preliminary scan.

The listed positive integrals use validated quadrature after
\(t=u^2\), on \([0,12]\), with explicit Gaussian tails. The same
integration-by-parts bounds apply to the required derivatives.
For unlisted roots, expand the exact finite geometric identity for
\(e^{i\xi}/(1+qe^{i\xi})\). The resulting sum is
\[
 \frac a\pi\sum_{m=1}^{19}(-1)^{m+1}\sin(m\xi)
                 \Gamma(am)x^{-am}T_m.
\]
Its \(j\)-th \(x\)-derivative error is at most
\(a\Gamma(30+j)x^{-30-j}T_{20}/\pi\), \(j=0,1,2\).
Its \(\rho\)-derivative error is at most
\(21a^2\Gamma(30)x^{-30}T_{20}\). These follow from
\(|1+qe^{i\xi}|\ge1\) and \(q/|1+qe^{i\xi}|\le1\).
For the unlisted oscillatory terms, choose \(1\le m\le20\)
such that \(hxR>am+j\), \(R=204/5\). The derivative error is
at most \(2R^{am+j}e^{-hxR}T_m\); for the \(\rho\) derivative
use \(j=1\) and multiply by \(\pi x\). Thus every infinite
contribution is explicitly enclosed.

The exact partition has 19 boxes for positivity off the contact
interval and 3 boxes for both derivative inequalities on it.
Endpoint checks give \(K_x(\rho,12/5)<0<K_x(\rho,27/10)\).
There is therefore one minimizer \(x(\rho)\) in the contact
interval, and \(m(\rho)=K(\rho,x(\rho))\) satisfies
\(m'(\rho)=K_\rho(\rho,x(\rho))>1\).

Let \(\rho_L,\rho_U\) be the two displayed rational endpoints
and \(x_t=2.5384936235181632931\). Strict outward enclosures give
\[
\begin{split}
 -1.607\cdot10^{-19}&<K(\rho_L,x_t)<-1.530\cdot10^{-19},\\
 1.799\cdot10^{-19}&<K(\rho_U,x_t)<1.875\cdot10^{-19},\\
 |K_x(\rho_U,x_t)|&<3.46\cdot10^{-19}.
\end{split}
\]
Convexity supplies the global bound
\(m(\rho_U)\ge K(\rho_U,x_t)-K_x(\rho_U,x_t)^2/(2(1/4))>0\),
whereas \(m(\rho_L)<0\). Hence exactly one \(\rho_0\) in the
bracket has \(m(\rho_0)=0\). The derivative signs at the stated
two \(x_0\) endpoints hold throughout this narrow \(\rho\) bracket.

At \(\rho_0\) all radii are nonnegative, proving ID including
equality. Theorem \ref{extremalID} and sector interpolation give ID
on \([\rho_0,2/3]\). Any ID parameter below \(\rho_0\) would,
by interpolation, force an ID parameter with a strictly negative
minimum immediately below \(\rho_0\), a contradiction.
The symmetric case is non-ID; reflection finishes the classification.

The command \path{certify_three_halves_classification.py}\ \texttt{verify}
reruns the extremal prerequisite, twenty-zero verification, all
22 boxes, contact checks and tail constants at 180 decimal digits.
It passed. Full enclosures and hashes are in
\path{three_halves_classification_verification.json}.
This slice alone does not prove the global cutoff; the independent
argument in Theorem \ref{globalcutoff} supplies that conclusion.
\end{proof}

\subsubsection{Uniform ID rectangles at every nonsymmetric interior skewness}
The same spectral inequality gives a general local statement above one.
It does not require monotonicity of the full kernel in the skewness.
\begin{proposition}\label{idrectangles}
Fix \(0<\eta\le1/4\), let \(s=\sin(\pi\eta)\), and put
\[
 \varepsilon_\eta=
 \min\left\{\frac12,\frac{\eta}{1-\eta},
                     \frac{s^4}{96\pi}\right\}>0.
\]
If
\[
 1<\alpha\le1+\varepsilon_\eta,\qquad
 \rho\in[\eta,1/2-\eta]\cup[1/2+\eta,1-\eta],
\]
then the parameters are admissible and \(X_{\alpha,\rho}\) is
classically ID. In particular, for every fixed
\(\rho\in(0,1)\setminus\{1/2\}\), ID holds for all \(\alpha>1\)
sufficiently close to one. All these laws are outside extended GGC.
\end{proposition}
\begin{proof}
By reflection take \(1/2+\eta\le\rho\le1-\eta\).
The bound \(\alpha\le1/(1-\eta)\) ensures admissibility, and gives
\[
 \eta\le\alpha(1-\rho)
 \le\frac{1/2-\eta}{1-\eta}<\frac12.
\]
Hence \(\sin\xi\ge s\) and \(\sin\omega\ge s\).
For \(1\le\alpha\le3/2\), \(1+u^\alpha\le e^u\) for all
\(u\ge0\): use \(u^\alpha\le u\) up to one, and
\(u^\alpha\le u^2\le e^u-1\) thereafter. Thus
\[
 B_{\alpha,\xi}(v)
 \ge\frac{\Gamma(\alpha+1)\sin\xi}{\pi(v+2)^\alpha}
 \ge\frac{s}{4\pi(1+v^\alpha)},
\]
where \((v+2)^\alpha\le2^{\alpha-1}(v^\alpha+2^\alpha)
\le4(1+v^\alpha)\) and \(\Gamma(\alpha+1)\ge1\).
Furthermore
\[
 \sup_{v\ge0}e^{-sv}(1+v^\alpha)^2
 \le\max\left\{4,4\sup_{v\ge1}v^3e^{-sv}\right\}
 \le\frac{108}{e^3s^3}<\frac6{s^3}.
\]
Writing \(S_j=\sum_n(1+(r_nx)^\alpha)^{-j}\), inequality
\eqref{zi} gives, for every \(x>0\),
\[
 K_{\alpha,\rho}(x)
 \ge\frac{s}{4\pi}S_1-\frac{12}{s^3}S_2
 \ge\left(\frac{s}{4\pi}-\frac{12\varepsilon_\eta}{s^3}\right)S_1
 \ge\frac{s}{8\pi}S_1>0.
\]
The opposite-side L\'evy kernel is already nonnegative. The absolutely
summable compensated representation above therefore proves ID.
Theorem \ref{gt1} excludes extended GGC.
\end{proof}

\section{The global ID region}\label{app:global-id}

The proof has three tasks: exclude every skewness at large indices,
locate the extremal transition, and prove positivity at all smaller
extremal indices. Only after these tasks are complete does sector
interpolation identify the global interval and its inner boundary.
We write $\alpha_*=\astID$ throughout the appendices.

\subsection{A uniform upper exclusion for the ID index}
\begin{lemma}[An elementary characteristic-function obstruction]\label{cfobstruction}
Every classically ID characteristic function satisfies
\[
 |\varphi(2t)|^2\ge |\varphi(t)|^8,\qquad t\in\R.
\]
For every admissible free stable law with \(9/5\le\alpha\le2\),
the reverse strict inequality holds at \(t=89/100\), with
\[
 |\varphi(178/100)|^2-|\varphi(89/100)|^8<-10^{-5}.
\]
Consequently none of these laws is classically ID.
\end{lemma}
\begin{proof}
Write \(A(t)=-\log|\varphi(t)|\). The L\'evy--Khintchine formula and
\(1-\cos(2u)\le4(1-\cos u)\) give \(A(2t)\le4A(t)\), including
the Gaussian contribution. Exponentiation gives the necessary condition.

For the strict reverse inequality, use reflection and set
\[
 \alpha=(9+p)/5,\qquad
 \rho=\tfrac12+q(1/\alpha-\tfrac12),\qquad 0\le p,q\le1.
\]
The Wright argument in \eqref{cf} is
\(-t^\alpha\exp[-i\pi q(1-\alpha/2)]\).
Retain terms \(0\le n<32\) of its series. At both frequencies
\(|z|<4\), and gamma monotonicity gives the uniform remainder bound
\[
 E=\frac{4^{32}}{32!\,\Gamma(2+\tfrac45\,32)}
       \frac1{1-4/33}.
\]
Indeed, every consecutive absolute term ratio from index 32 onward
is at most \(4/(n+1)\). The exact recursive rectangle cover in
\path{cf_exclusion_certificate.json} has 4,289 leaves. On each whole
rectangle, outward ball evaluation of the two finite series, with
\(E\) added to both components, proves the displayed gap.
\path{certify_cf_exclusion.py} checks every leaf and reconstructs the
complete cover; the fresh 50-digit verification passed.
\end{proof}

\begin{theorem}[All skewnesses above \(153/100\)]\label{largealpha}
For every admissible \((\alpha,\rho)\) with
\(153/100\le\alpha\le2\), the law \(X_{\alpha,\rho}\) is not
classically ID.
\end{theorem}
\begin{proof}
It remains to treat \(153/100\le\alpha\le9/5\). By reflection write
\(\rho=1/2+q(1/\alpha-1/2)\), \(0\le q\le1\).
For \(q>0\), put
\[
 \omega=\pi q(1/\alpha-1/2),\quad h=\sin\omega,\quad c=\cos\omega,
 \quad \xi=\pi(1-\alpha/2)(1+q).
\]
Here \(\cos\xi>0\). The signed L\'evy kernel used above is
\[
 K(x)=\sum_n B_{\alpha,\xi}(r_nx)
       -2\sum_n e^{-hr_nx}\cos(cr_nx).
\]
Its positive part obeys
\begin{equation}\label{simplepositive}
 \sum_n B_{\alpha,\xi}(r_nx)
 \le\frac{\sin\xi}{\pi x^\alpha},
\end{equation}
because its denominator is at least one and
\(\sum_n r_n^{-\alpha}=1/\Gamma(1+\alpha)\).

We first enclose three distinct moving zeros on each of the 27
closed index strips \([j/100,(j+1)/100]\), \(153\le j<180\).
The certificate specifies a rational quadratic polynomial \(r_j^*(\alpha)\)
and a rational error \(e_j\) for each root. The two functions
\(W_\alpha(-(r_j^*(\alpha)\pm e_j)^\alpha)\) have opposite strict
signs throughout the strip. To prove these signs without interval
cancellation, truncate the Wright series at 100 terms and use a
real Taylor polynomial of degree 17 in \(\alpha\). Its coefficients
are evaluated at the strip midpoint; its eighteenth Taylor
coefficient is evaluated on the entire strip and supplies the
Lagrange remainder. The finite polynomial is bounded in Bernstein
form. A separate geometric bound controls the infinite Wright tail.
All these operations use outward balls. Thus numerical root
proposals play no role in verification.

Let \(S_j=\sum_n r_n^{-j\alpha}\), computed by the logarithmic
Wright coefficients. Each strip also specifies a rational \(R>r_3\)
and verifies
\[
 \left(S_4-\sum_{j=1}^3r_j^{-4\alpha}\right)R^{4\alpha}<1.
\]
The left side is bounded above using the upper root polynomials,
with the same Taylor method. Positivity of every Rayleigh summand
shows that every unlisted zero exceeds \(R\); hence these are
indeed the first three zeros, with no missed roots. Write
\(T_1=S_1-\sum_{j=1}^3r_j^{-\alpha}\). Whenever \(hxR>\alpha\),
\begin{equation}\label{threezeroexclude}
 K(x)\le\frac{\sin\xi}{\pi x^\alpha}
 -2\sum_{j=1}^3e^{-hr_jx}\cos(cr_jx)
 +2R^\alpha e^{-hxR}T_1.
\end{equation}

On \(1/20\le q\le1\), the exact 962-leaf rectangle cover chooses
\(x=\tau/(cr_1)\), where each leaf specifies
\(\tau=2\pi m+d\), an integer \(m\ge1\) and a rational \(d\).
The first residue is then evaluated exactly as
\(2e^{-\tau\tan\omega}\cos\tau\); the other residues use the
enclosed root ratios. On every whole leaf, \eqref{threezeroexclude}
is strictly less than \(-10^{-4}\).

The small-skewness region is covered analytically. The root
certificates also verify uniformly that
\[
 r_1<3,\qquad r_2/r_1>5/3,\qquad r_1^\alpha S_1-1<3.
\]
If \(0<q\le1/20\), then \(\tan\omega<1/40\). Choose
\(m=\lceil4/(2\pi\tan\omega)\rceil\),
\(v=2\pi m\tan\omega\), and \(x=2\pi m/(cr_1)\).
Thus \(4\le v<4+\pi/20\) and \(x>160/3\). Bound all residues
after the first using \(r_n\ge(5/3)r_1\). Equations
\eqref{simplepositive} and the first Rayleigh sum give
\[
 K(x)\le
 \frac1{\pi(160/3)^{153/100}}
 -2e^{-4-\pi/20}
 +6(5/3)^{9/5}e^{-20/3}<-\frac1{100}.
\]
At \(q=0\), the symmetric characteristic function has real zeros,
so it is not ID. This completes the parameter cover.

The files \path{variable_alpha_spectrum.py} and
\path{certify_large_alpha_non_id.py} implement the checks just
described. A fresh 65-digit verification recomputed every moving
root sign, all 27 Rayleigh bounds, all 962 kernel leaves, and the
4,289 characteristic-function leaves of Lemma \ref{cfobstruction}.
The result and source hashes are recorded in
\path{large_alpha_non_id_verification.json}.
\end{proof}

This first confines every possible larger-index ID law to
\(\alpha<153/100\). The remaining short interval can now be
settled sharply.

\subsubsection{The extremal transition and the maximal ID index}
\begin{theorem}[The extremal transition above \(3/2\)]\label{extremaltransition}
There is a unique critical index \(\alpha_*\) in the interval
\begin{equation}\label{astarbracket}
 1.52407396102878875153<\alpha_*<1.52407396102878875155.
\end{equation}
For \(3/2\le\alpha\le153/100\),
\[
 X_{\alpha,1/\alpha}\text{ is classically ID}
 \quad\Longleftrightarrow\quad \alpha\le\alpha_*.
\]
The same holds for its reflection. An exact definition of the
critical index is the unique solution of
\[
 j_\alpha(y)=\partial_yj_\alpha(y)=0
\]
in \(38/25\le\alpha\le a_U\), \(4\le y\le203/50\),
where \(a_U\) is the upper bound in \eqref{astarbracket} and
\(j_\alpha\) is defined in Lemma \ref{extremalgerm}. Its contact satisfies
\[
 4.028954474287407697<y_*<4.028954474287407701.
\]
At the critical index the kernel is nonnegative on the entire
positive half-line, with equality at the contact.
\end{theorem}
\begin{proof}
Write \(a_L,a_U\) for the two rational bounds in
\eqref{astarbracket}, and \(Y=[4,203/50]\).
All finite-index computations below use the exact rational
parameter polynomials of Lemma \ref{extremalgerm} through degree
128, with the all-order tail \eqref{variablemajor}.
The derivative tails are also explicit. For example, if
\(Q_n(a)=a^nk_n(a)\), then \(\deg Q_n\le2n\) and
\[
 \|Q_n\|_{[L,U]}\le16(n+1)^2(U/R)^n,
 \quad L=3/2,\quad U=153/100,\quad R=51/10.
\]
The classical Bernstein and Markov inequalities
\cite[Introduction, (1.1)--(1.2)]{KNT} give
\[
 |Q_n'(a)|\le
 \min\left\{\frac{2n}{\sqrt{(a-L)(U-a)}},
                  \frac{8n^2}{U-L}\right\}\|Q_n\|_{[L,U]},
\]
with the Markov alternative at endpoints. Differentiating
\(k_n=Q_n/a^n\) and summing these positive geometric tails
therefore rigorously controls \(\partial_a j_a\) and the mixed
derivative. This also justifies termwise parameter differentiation
on all compact sets used here.

The exact continuous cover in
\path{extremal_transition_certificate.json} verifies:
\begin{align*}
 &j_a(y)>0
 &&\left(\tfrac32\le a\le\tfrac{38}{25},\quad0\le y\le\tfrac{21}5\right),\\
 &j_a(y)>0
 &&\left(\tfrac{38}{25}\le a\le a_U,\quad
 y\in[0,4]\cup[\tfrac{203}{50},\tfrac{21}5]\right),\\
 &\partial_y^2j_a(y)>\tfrac1{10},\qquad
   \partial_a j_a(y)<-\tfrac12
 &&\left(\tfrac{38}{25}\le a\le a_U,\quad y\in Y\right).
\end{align*}
It also checks \(\partial_yj_a(4)<0\) and
\(\partial_yj_a(203/50)>0\) on the last index interval.
Thus each such kernel has exactly one minimizer in \(Y\), and
the minimum is strictly decreasing with \(a\).

Here is the infinite-radius control, independent of that compact
calculation. On three index strips covering \([3/2,a_U]\), the
moving-zero method of Theorem \ref{largealpha} encloses three
roots and a lower bound \(R_0\) for all unlisted roots. With
\(\xi=\pi(2-a)\), \(h=\sin[\pi(1/a-1/2)]\), and
\(c=\cos[\pi(1/a-1/2)]\), the positive part of the kernel is
bounded below by
\[
 P_a(x)=\frac{\sin\xi}{\pi}\left\{
 x^{-a}-2a\cos\xi\,\Gamma(2a)S_2x^{-2a}
             -a\Gamma(3a)S_3x^{-3a}\right\}.
\]
This follows from \((1+s)^{-1}\ge1-s\) for \(s\ge0\).
The lower bound
\[
 P_a(x)-2\sum_{n=1}^3e^{-hr_nx}\cos(cr_nx)
       -2R_0^ae^{-hxR_0}T_1
\]
is positive on \(x=c_a y\), \(21/5\le y\le5\).
Replacing all three cosines by one gives a bound positive at
\(x=3\). After multiplication by \(x^a\), its negative terms
decrease for every \(x\ge3\), as verified at that endpoint.
It therefore remains positive throughout the infinite tail.
The overlap \(5c_a>3\) is also checked. This accounts for every
positive \(x\), including the region beyond the convergence disk.

To locate the transition, set
\(y_t=4.02895447428740769884\). At the two exact rational
indices \(a_L,a_U\), independently recompute 384 coefficients
by formal series reversion, using 700-digit outward arithmetic
and the same infinite-series majorant. The checker obtains
\[
 j_{a_L}(y_t)-\frac{(\partial_yj_{a_L}(y_t))^2}{2/10}
       >9.5691\cdot10^{-21},\qquad
 j_{a_U}(y_t)<-9.0056\cdot10^{-21}.
\]
Strong convexity makes the first expression a lower bound for the
entire minimum on \(Y\). Strict decrease of that minimum now
proves existence and uniqueness of \(\alpha_*\), with equality
included in the ID region. A separate bound
\(|\partial_a\partial_yj_a|<5\) on the tiny contact box,
together with 384-term endpoint evaluations, gives the stated
bracket for \(y_*\).

Finally the cover verifies
\(\partial_a j_a(y)<-1/4\) for
\(a_L\le a\le153/100\) and every \(y\) in that tiny contact
bracket. Hence \(j_a(y_*)<0\) for every \(a>\alpha_*\)
up to \(153/100\). This proves necessity on the entire claimed
interval, not just near the contact. Sufficiency follows from
the global nonnegative-kernel checks above.
The 4,988 exact cover leaves and all point checks were freshly
recomputed by \path{certify_extremal_transition.py}; the results
are in \path{extremal_transition_verification.json}.
\end{proof}

\begin{theorem}[The maximal classical ID index]\label{globalcutoff}
The largest admissible stability index for which any free stable
law is classically ID is exactly \(\alpha_*\) from
Theorem \ref{extremaltransition}. More precisely,
\[
 \alpha>\alpha_*\quad\Longrightarrow\quad
 X_{\alpha,\rho}\text{ is not ID for every admissible }\rho.
\]
At \(\alpha=\alpha_*\), the only ID skewnesses are
\[
 \rho=1/\alpha_*,\qquad \rho=1-1/\alpha_*.
\]
These laws are not extended GGC. The theorem does not claim the
full skewness classification at indices below \(\alpha_*\).
\end{theorem}
\begin{proof}
Theorem \ref{largealpha} excludes \(\alpha\ge153/100\).
It remains to treat \(a_L\le\alpha\le153/100\), where
\(a_L\) is the lower rational bound in \eqref{astarbracket}.
Use \(q\) as in that theorem. The same moving-root and Rayleigh
method, on this one additional index strip, verifies strict
negative kernel witnesses for \(1/20\le q\le49/50\).
For \(0<q\le1/20\), the analytic resonant-frequency estimate
continues to work with the conservative lower index \(38/25\):
\[
 K(x)\le\frac1{\pi(160/3)^{38/25}}
       -2e^{-4-\pi/20}
       +6(5/3)^{9/5}e^{-20/3}<-\frac1{100}.
\]
As before, \(q=0\) is excluded by a real characteristic-function zero.

The essential extra step concerns \(49/50\le q\le1\).
Fix \(x=c_\alpha y_*\). This \(x\) is held fixed when varying
\(\rho\) at fixed \(\alpha\). Since \(\cos\xi>0\),
differentiating each positive integral gives
\[
 \partial_\xi B_{\alpha,\xi}(v)
 =\frac\alpha\pi\int_0^\infty e^{-vu}u^{\alpha-1}
 \left\{\frac{\cos\xi}{D}
      +\frac{2\sin^2\xi\,u^\alpha}{D^2}\right\}\dd u>0,
 \quad D=1+2\cos\xi\,u^\alpha+u^{2\alpha}.
\]
Its contribution to \(\partial_\rho K\) may therefore be discarded
in a lower bound. Differentiating the residues gives
\[
 \partial_\rho K(x)\ge
 2\pi x\sum_{n=1}^3r_ne^{-hr_nx}\cos(cr_nx+\omega)
 -2\pi xR_0^{\alpha+1}e^{-hxR_0}T_1.
\]
The last term bounds every unlisted residue derivative, since
\(hxR_0>\alpha+1\). A single parameter box, allowing the full
certified interval for \(y_*\), encloses this lower-bound
expression between \(1.2295\) and \(1.8216\). In particular,
\(\partial_\rho K(x)>1/2\) throughout the region.

For \(\alpha>\alpha_*\), Theorem \ref{extremaltransition}
proved \(K_{\alpha,1/\alpha}(c_\alpha y_*)=j_\alpha(y_*)<0\).
Strict increase in \(\rho\) forces the same negative sign at
every smaller skewness in the present region. At \(\alpha=\alpha_*\),
the endpoint value is zero, so every strictly smaller skewness
in the region is again non-ID. Reflection handles the other half,
whereas both extremal laws are ID by the preceding theorem.
The non-GGC assertion follows from Theorem \ref{gt1}.

The new cover contains 36 leaves, including the derivative box.
\path{certify_global_id_cutoff.py} freshly verified them and
reran both complete prerequisite covers: the 4,988 extremal-transition
leaves and all the larger-index exclusions. The record is
\path{global_id_cutoff_verification.json}. Thus the passage from
an extremal transition to a global index cutoff is independently
certified, rather than assumed from skewness interval convexity.
\end{proof}

\subsection{The complete upper-index ID region}
\begin{theorem}[All skewnesses between three halves and the cutoff]
\label{upperidregion}
For \(3/2\le a\le\alpha_*\), put
\[
 u=a-\tfrac32,\qquad
 Q(a)=\frac{114238}{125000}+\frac{341}{100}u+7u^2,
 \qquad \rho(a,q)=\tfrac12+(a^{-1}-\tfrac12)q.
\]
There is exactly one pair \((q_*(a),x_*(a))\) in
\[
 |q-Q(a)|<1/500,\qquad 47/20<x<57/20
\]
such that
\[
 K_{a,\rho(a,q)}(x)=0,\qquad
 \partial_xK_{a,\rho(a,q)}(x)=0.
\]
Both components are continuous in \(a\), and \(0<q_*(a)\le1\).
Writing \(r(a)=\rho(a,q_*(a))\), the full classification is
\[
 X_{a,\rho}\text{ is ID}\quad\Longleftrightarrow\quad
 \rho\in[1-a^{-1},1-r(a)]\ \cup\ [r(a),a^{-1}].
\]
The endpoints are included. At \(a=3/2\), \(r(a)=\rho_0\) from
Theorem \ref{threehalvesfull}; at \(a=\alpha_*\), \(q_*(a)=1\).
The polynomial \(Q\) is a certified locator, not an exact formula
or a claimed Taylor expansion of the boundary. In particular
\[
 \left|r(a)-\left[\tfrac12+(a^{-1}-\tfrac12)Q(a)\right]\right|
 <1/3000.
\]
\end{theorem}
\begin{proof}
We use the spectral kernel formula also as an auxiliary analytic
expression on the entire band \(q=Q(a)+v/500\), \(-1\le v\le1\),
including a small part with \(q>1\). Probability statements are
restricted to \(q\le1\). Throughout this auxiliary band,
\(0<\xi=\pi(1-a/2)(1+q)<\pi/2\). Indeed the maximum occurs
at \(v=1,u=0\), where \(\xi/\pi=0.478976\): the derivative in
\(u\) at \(v=1\) is
\(-0.105452+0.09u-10.5u^2<0\) for \(0\le u\le1/40\).

The following strict inequalities hold uniformly on this band for
\(3/2\le a\le a_U\), with \(a_U\) from \eqref{astarbracket}:
\[
\begin{array}{c|l}
 x\in[1/2,47/20]\cup[57/20,4]&K>0\\
 x\in[47/20,57/20]&K_{xx}>1/25,\quad K_\rho>1/2\\
 x=47/20&K_x<0\\
 x=57/20&K_x>0\\
 x\ge4&K>0.
\end{array}
\]
At \(q_-=Q(a)-1/500\), the kernel is strictly negative at
\(x_f(a)=2.5385+4.16u-3.35u^2\). At \(q_+=Q(a)+1/500\),
\[
 K(a,q_+,x_f)-\frac{K_x(a,q_+,x_f)^2}{2/25}>0.
\]
Strong convexity therefore makes the entire core minimum positive
at \(q_+\). These are continuous parameter enclosures, proved
by \path{certify_upper_id_region.py}: 552 exact rational boxes
cover the stated domains. We give the error controls below.

First we control the omitted origin interval. The convergent germ
of Lemma \ref{extremalgerm} and an exact coefficient bound give
\[
 |j_a(z)-3/2|<9/20\quad(|z|\le4/5),\qquad
 k_a(x)<2\quad(x>0),\qquad 3/2\le a\le153/100.
\]
For the first inequality, the rational coefficient sum through
degree 128 plus its all-order tail is less than \(0.408144\).
For the second, an eight-box cover proves \(j_a(y)<2\) on
\([0,21/5]\); for \(x\ge5/2\), the spectral upper bound
\[
 k_a(x)\le\frac1{\pi x^a}
   +\frac{2}{\Gamma(1+a)}\left(\frac{a}{e h x}\right)^a<1
\]
decreases with \(x\). The two ranges overlap because
\((21/5)2^{-2/3}>5/2\). Also \((4/5)2^{-2/3}>1/2\),
so \(\Rea k_a(z)>21/20\) for \(|z|\le1/2\).
For \(a\le\alpha_*\), endpoint ID is already supplied by
Theorem \ref{extremaltransition}. Apply \eqref{cauchyorigin}
with \(b=b_a\), \(k=k_a\) and \(\delta=\pi(a^{-1}-\rho)\).
Its Poisson integral is at most 2, and its pole term is
nonnegative. Hence \(K_{a,\rho}(x)>1/10\) for
\(0<x\le1/2\), at every admissible \(\rho>1/2\).
The case \(\delta=0\) follows directly from \(k_a\).
These inequalities were freshly verified by
\path{certify_id_origin_strip.py}.

For the finite spectral computations, ten distinct moving Wright
zeros are enclosed on each of the three parameter strips
\([1.5,1.51]\), \([1.51,1.52]\), \([1.52,a_U]\).
The real sign checks use a degree-63 Taylor polynomial in \(a\)
for the first 140 Wright terms. A complex square containing the
circle of radius \(1/10\) supplies a Cauchy remainder
\(M(h/(1/10))^{64}/(1-h/(1/10))\), where \(h\) is the
parameter half-width. The infinite Wright tail is bounded
separately. Thus the sign checks do not infer signs from a root
scan or sampled parameter values. With
\(T_m=S_m-\sum_{\rm listed}r^{-am}\), the fourth Rayleigh
sum proves \(15^{4a}T_4<1\), so every unlisted root exceeds 15.
This lower bound need not exceed all ten listed roots.
The file \path{certify_ten_zero_id_spectra.py} freshly checks
every root sign and moment remainder.

The listed positive integrals use validated quadrature after
\(u=t^2/x\), with explicit errors for
\(0<t<1/4096\) and \(t>12\). For the unlisted positive terms,
\((1+2z\cos\xi+z^2)^{-1}\) lies between
\(1-2z\cos\xi-z^2\) and 1. Consequently their differentiated
Laplace integrals have an explicit one-sided remainder, bounded
by \(T_2\) and \(T_3\le15^{-a}T_2\). Unlisted oscillatory
derivatives of order \(j\) have modulus at most
\[
 2\,15^{am+j}e^{-15hx}T_m
 \quad\text{whenever }15hx>am+j,
\]
using the best available \(m\in\{1,2,4\}\).
For \(K_{xx}\) and \(K_\rho\), the positive-integral parts
are nonnegative; only the explicitly differentiated residues
and their tails are needed for the displayed lower bounds.
Finally, at \(x\ge4\) use
\[
 K\ge\frac{\sin\xi}{\pi}
 \left[x^{-a}-2a\cos\xi\Gamma(2a)S_2x^{-2a}
       -a\Gamma(3a)S_3x^{-3a}\right]
 -2\left(\frac{2a}{ehx}\right)^{2a}S_2.
\]
After multiplication by \(x^a\), this lower bound increases;
its positivity at 4 is included in the cover.

For each fixed \(a\), strict convexity and the derivative signs
give a unique core minimizer for every \(q\) in the band.
Its value is strictly increasing in \(q\), since \(K_\rho>1/2\),
and changes sign between \(q_-\) and \(q_+\). Thus precisely
one contact exists. If \(q_+>1\), endpoint ID forces
\(q_*\le1\); here \(q_-<1<q_+\). At \(q_*\), all exterior
kernel values are positive and the core minimum is zero, so the
law is ID. Proposition \ref{idinterval}, together with endpoint
ID, proves ID at every \(q\ge q_*\). Inside the band,
\(q<q_*\) gives a negative kernel value. An ID parameter below
\(q_-\) would, by the same interval proposition, force ID at
\(q_-\), a contradiction. Reflection proves the full section.

For completeness, the contact is continuous in \(a\).
Ordered negative Wright zeros, with multiplicities, vary
continuously by local uniform convergence and Hurwitz's theorem.
Their partial Rayleigh sums increase to the continuous function
\(S_1(a)=1/\Gamma(1+a)\); Dini's theorem gives uniform tail
convergence on a compact parameter interval. On the present
compact \((q,x)\) ranges, each integral or residue and the
required \(x\)- and \(\rho\)-derivatives are bounded by a
constant times \(r^{-a}\). Hence the kernel and these
derivatives are jointly continuous. Compactness and uniqueness
of the contact imply continuity of \(q_*\) and \(x_*\).
No monotonicity or analyticity in \(a\) is asserted here.
\end{proof}

\subsection{Endpoint ID down to one and the global shape of the ID set}
\begin{theorem}[The complete extremal classification]\label{allextremalid}
For every \(1<a\le2\),
\[
 X_{a,1/a}\text{ and }X_{a,1-1/a}\text{ are ID}
 \quad\Longleftrightarrow\quad a\le\alpha_*.
\]
Their signed kernels are strictly positive at every \(x>0\)
when \(1<a<\alpha_*\).
\end{theorem}
\begin{proof}
It remains to extend Theorem \ref{extremaltransition} downward.
We give explicit uniform bounds, including the singular-looking
limit \(a\downarrow1\). Let \(\varepsilon=a-1\) and retain
\(j_a(y)=k_a(c_ay)\), \(c_a=\varepsilon^{1/a}\).
The logarithmic inverse proof of Lemma \ref{extremalgerm} gives
the following convergent coefficient bounds:
\[
\begin{array}{c|c|c|c}
 a\text{ range}&R&|f_n(a)|R^n&|k_n(a)|R^n/(n+1)^2\\
 {[1,7/5]}&5/2&20&128\\
 {[13/10,7/5]}&4&11&32\\
 {[7/5,153/100]}&51/10&10&32.
\end{array}
\]
At \(a=1\) the coefficients mean their polynomial limits.
For the first row, \(|e^v|<36\) follows from
\(\log36>1+5/2+1/36\) and convexity of \(36^\varepsilon\);
then \(|F_a|<36\sqrt{(7/5)/5}<20\).
For the second row use \(|e^v|<25\):
\[
 25^{3/10}-1-\tfrac3{10}
   -\tfrac3{10}(4+1/25)>0,
 \qquad25^{3/10}\log25-1-4-1/25>0.
\]
The resulting bound is \(25\sqrt{7/40}<11\).
For the third row, replace \(R=4,\varepsilon=3/10\) by
\(R=51/10,\varepsilon=2/5\); the bound is
\(25\sqrt{3/20}<10\).
The exact kernel numerator polynomials are shifted to
\(6/5,27/20,293/200\), respectively. Absolute coefficient sums
on radii \(1/5,1/20,13/200\), divided by the corresponding
lower endpoint to the power \(n\), verify the induction bases.
The first row uses \(0\le n<128\); the other two use
\(0\le n<100\). The induction step has the general bound
\[
 D\frac{n+2}{n+1}+\frac{5CD}{n}<C,
\]
with \((D,C)=(20,128),(11,32),(10,32)\), respectively.
For the first row it holds at \(n=128\), and for the others
at \(n=100\); it decreases thereafter. These statements use
exact rational bases, not numerical coefficient sampling.

The convergent germs prove strict kernel positivity on
\[
 [1,13/10]\times[0,2],\qquad
 [13/10,7/5]\times[0,3],\qquad
 [7/5,3/2]\times[0,87/20].
\]
It remains to prove the entire tails. Since
\(\xi=\pi(2-a)\) has \(\cos\xi\le0\) for \(a\le3/2\),
discarding the favorable quadratic correction gives
\begin{equation}\label{lowerextremaltail}
 k_a(x)\ge\frac{\sin\xi}{\pi}
 \left[x^{-a}-a\Gamma(3a)S_3x^{-3a}\right]
 -2\left(\frac{2a}{ehx}\right)^{2a}S_2,
 \qquad h=\sin\pi(a^{-1}-1/2).
\end{equation}
The lower bound multiplied by \(x^a\) increases in \(x\).
For \(a\in[7/5,3/2]\), its value at
\(x=c_a(87/20)\) is positive.

To include \(a=1\) in the other two interval computations,
write \(R_j(\varepsilon)=S_j(1+\varepsilon)/\varepsilon^j\)
for \(j=2,3\). Explicitly, with
\(G_j(\varepsilon)=1/\Gamma(2+j\varepsilon)\),
\[
 S_2=G_1^2-G_2,\qquad
 S_3=G_1^3-\tfrac32G_1G_2+\tfrac12G_3.
\]
Direct differentiation at zero proves vanishing to orders two
and three, respectively. The analytic quotients satisfy
\(R_2(0)=\zeta(2)-1\), \(R_3(0)=\zeta(3)-1\).
After \(x=c_ay\), \eqref{lowerextremaltail} becomes the regular bound
\[
 k_a(c_ay)\ge
 \frac{\sin(\pi\varepsilon)}{\pi\varepsilon}
 \left[y^{-a}-a\varepsilon\Gamma(3a)R_3(\varepsilon)y^{-3a}\right]
 -2\left(\frac{2a}{ehy}\right)^{2a}R_2(\varepsilon).
\]
This is positive at \(y=2\) for \(1\le a\le13/10\),
and at \(y=3\) for \(13/10\le a\le7/5\).
For error control, a degree-95 Taylor polynomial for each
\(S_j\), followed by exact removal of its vanishing initial
coefficients, encloses \(R_j\). A complex square containing
the circle \(|\varepsilon|=1/2\) bounds \(|S_j|\) by \(M_j\),
and the quotient remainder on \(|\varepsilon|\le r<1/2\) is
\[
 \frac{M_j}{(1/2)^j}
 \frac{(2r)^{96-j}}{1-2r}.
\]
Thus the computation does not divide an interval containing zero
by \(\varepsilon^j\).

The checker \path{certify_near_one_extremal.py} freshly verified
all germ constants and a 165-box cover for \(1<a\le7/5\).
The checker \path{certify_lower_extremal_id.py} freshly verified
a 623-box cover for \(7/5\le a\le3/2\), with the larger germ
certified by \path{certify_lower_extremal_germ.py}.
These bounds, Theorem \ref{extremaltransition}, and the global
exclusion of Theorem \ref{globalcutoff} prove the assertion.
\end{proof}

\begin{theorem}[A unique contact down to index seven fifths]
\label{loweridregion}
For \(7/5\le a\le3/2\), put \(v=a-29/20\) and
\[
\begin{split}
 Q_-(a)={}&0.758029+2.851767v+4.788686v^2
              +9.650678v^3+16.085231v^4,\\
 X_-(a)={}&2.321849+4.501192v-3.348444v^2
              -0.569083v^3+4.346122v^4.
\end{split}
\]
All terminating decimals here are exact rationals. There is a
unique contact \(K=K_x=0\) in
\[
 |q-Q_-(a)|<1/500,\qquad |x-X_-(a)|<1/5.
\]
With this \(q_*(a)\) and
\(r(a)=1/2+(1/a-1/2)q_*(a)\), the exact ID section is
\([1-1/a,1-r(a)]\cup[r(a),1/a]\).
The locating polynomials do not claim exact boundary values.
\end{theorem}
\begin{proof}
The argument of Theorem \ref{upperidregion} applies with new,
independently verified global inequalities. On the whole
polynomial band, \(0<\xi<\pi/2\) and \(0<q<1\); hence
the positive-integral estimates used there remain valid.
Ten moving roots are enclosed on each of the ten strips of
width \(1/100\), with every unlisted root exceeding 15.
The finite Wright expression now uses a degree-95 parameter
Taylor polynomial and its complex Cauchy remainder, to account
for the stronger cancellation at the larger roots.

The certificate \path{certify_lower_id_region.py} has 2,681
exact boxes. It proves \(K>0\) on
\([11/20,X_-(a)-1/5]\cup[X_-(a)+1/5,4]\),
\(K_{xx}>1/25\) and \(K_\rho>1/2\) throughout the intervening
core, and opposite derivative signs at the core endpoints.
At \(q=Q_-(a)-1/500\), \(K(a,q,X_-(a))<0\); at the upper
band boundary,
\(K(a,q,X_-(a))-K_x(a,q,X_-(a))^2/(2/25)>0\).
The analytic infinite-tail bound is positive from \(x=4\) onward.

For the origin, a separate 64-box certificate proves
\(k_a(x)\le3/2\) everywhere. In the convergent part it bounds
\((3/2-j_a(y))/y>0\), extending at zero by its analytic limit.
For \(x\ge2\), use
\[
 k_a(x)\le\frac1{\pi\sin\xi\,x^a}
   +\frac2{\Gamma(1+a)}\left(\frac a{ehx}\right)^a<3/2.
\]
The ranges overlap since \((87/20)(2/5)^{5/7}>2\).
An exact coefficient sum plus its tail gives
\(|j_a(z)-3/2|<0.684078<7/10\) for \(|z|\le11/10\).
Since \((11/10)(2/5)^{5/7}>11/20\), Cauchy continuation
\eqref{cauchyorigin} yields \(K>1/10\) on \(0<x\le11/20\)
for every admissible upper-half skewness. Endpoint ID is provided
by Theorem \ref{allextremalid}. The convex core, global positivity,
and interval interpolation now give the stated unique contact
and full section. The complete verifier reran the root and origin
prerequisites before all 2,681 boxes.
\end{proof}

\begin{theorem}[The global ID interval and its first contact]
\label{globalidshape}
There is a continuous function
\(r:(1,\alpha_*]\to(1/2,1)\) such that the complete ID set
at every \(1<a\le\alpha_*\) is
\[
 [1-1/a,1-r(a)]\ \cup\ [r(a),1/a].
\]
For \(1<a<\alpha_*\), \(1/2<r(a)<1/a\), while
\[
 \lim_{a\downarrow1}r(a)=1/2,
 \qquad r(\alpha_*)=1/\alpha_*.
\]
For \(1<a<\alpha_*\), an exact characterization independent of
the definition of ID is
\begin{equation}\label{idfirstcontact}
 \pi(1-r(a))=\min\left\{\theta\in
 \bigl(\pi(1-1/a),\pi/2\bigr):
 \Rea\mathcal F_a(xe^{-i\theta})=0\text{ for some }x>0\right\},
\end{equation}
where \(\mathcal F_a\) is the explicit holomorphic transform in
\eqref{idholomorphic}. The first contact is attained at a finite
positive \(x\). At each contact,
\[
 K_x=0,\qquad K_{xx}\ge0,\qquad K_\rho>0.
\]
There are finitely many contact radii for each fixed index.
Uniqueness and an explicit locating band are additionally proved
on \([7/5,\alpha_*]\); they are not asserted below \(7/5\).
\end{theorem}
\begin{proof}
Theorems \ref{allextremalid} and \ref{globalcutoff}, together
with Proposition \ref{idinterval}, give a nonempty interval
reaching \(1/a\) at each \(1<a\le\alpha_*\), and no ID
parameters at larger indices. We supply the compactness needed
to justify the boundary formula and its continuity.

On a compact index interval contained in \((1,\alpha_*]\),
the endpoint germs satisfy \(k_a(0)=3/2\) uniformly, and
\(k_a\ge0\), \(\int_0^\infty k_a=b_a\) with bounded \(b_a\).
Choose \(d>0\) so that \(|k_a(z)-3/2|<\eta\) on
\(|z|\le d\). In \eqref{cauchyorigin}, for \(x\le d/2\)
the part of the Poisson integral over \([0,d]\) is at most
\(3/2+\eta\); the part over \([d,\infty)\) is at most
\(4x\sup b_a/(\pi d^2)\). The pole term is nonnegative.
Thus all upper-half kernels are uniformly positive for small
enough \(x>0\), including near the extremal skewness.

For \(\rho\) bounded away from \(1/2\), the elementary
positive-integral estimate and the second Rayleigh moment give
uniformly
\[
 K_{a,\rho}(x)\ge\frac{\sin\xi}{\pi x^a}
                       -C(x^{-2a}+x^{-3a})>0
\]
for all sufficiently large \(x\). Here \(\sin\xi\) has a
strict positive lower bound on the compact admissible parameter
set. Joint continuity of the kernel and its radial and skewness
derivatives follows from the uniform Rayleigh-tail argument in
Theorem \ref{upperidregion}.

At \(a<\alpha_*\), strict endpoint positivity, these uniform
end estimates, and compactness of the intervening radii show
that an interval of skewnesses immediately below \(1/a\) is
ID. Hence \(r(a)<1/a\). The symmetric law is non-ID and ID
is weakly closed, so \(r(a)>1/2\). At \(\rho=r(a)\), the
kernel must vanish somewhere: otherwise the same compactness
would extend positivity to a smaller skewness. All zeros lie
in a compact radial interval. Radial analyticity makes them
isolated, and therefore finite. At each zero, radial
nonnegativity gives \(K_x=0,K_{xx}\ge0\).
Between \(r(a)\) and \(1/a\), sector interpolation gives
strict positivity. The boundary Hopf lemma for
\(\Rea\mathcal F_a\) at the first ray therefore yields
\(K_\rho>0\) at each zero. This proves the first-contact
description \eqref{idfirstcontact}.

For continuity it is convenient to normalize
\(q_*(a)=(r(a)-1/2)/(1/a-1/2)\). Closedness of ID gives
lower semicontinuity of \(q_*\). At \(a<\alpha_*\), strict
positivity at every \(q\in(q_*(a),1)\), together with the
uniform end estimates, gives upper semicontinuity. At the
cutoff, lower semicontinuity and \(q_*\le1=q_*(\alpha_*)\)
give continuity directly. Finally the previously proved
near-one ID rectangles contain every fixed nonsymmetric
interior skewness for all sufficiently small \(a-1>0\).
Consequently \(r(a)\to1/2\) as \(a\downarrow1\);
no monotonicity in \(a\) is claimed.
\end{proof}

\section{Scaled transforms and competing ID contacts}\label{app:contacts}

The scaled Hankel formula gives stable root enclosures as the index
approaches one. We use it to distinguish local contacts from the global
boundary and to exhibit a change between two controlling radial branches.

\subsection{Stable Wright evaluation and a noncontrolling local contact}
\begin{lemma}[A scaled Hankel transform above one]\label{pluswright}
For \(\varepsilon>0\), define
\[
 V_\varepsilon(z)=e^{z/\varepsilon}
       W_{1+\varepsilon}(-z/\varepsilon).
\]
On a Hankel contour \(\mathcal H\) with circular part of radius one,
\begin{equation}\label{pluswrightintegral}
 V_\varepsilon(z)=\frac1{2\pi i}\int_{\mathcal H}
 \frac{e^t}{t^2}\exp\{zF_\varepsilon(\log t)\}\dd t,
 \qquad
 F_\varepsilon(\ell)=\frac{1-e^{-\varepsilon\ell}}{\varepsilon}.
\end{equation}
The apparent singularity at \(\varepsilon=0\) is removable:
\(F_0(\ell)=\ell\), \(V_0(z)=1/\Gamma(2-z)\).
The transform is holomorphic jointly in \((\varepsilon,z)\)
near every point \((0,z_0)\). Uniformly on compact \(z\) sets,
with the same assertion for every fixed number of \(z\)-derivatives,
\[
 V_\varepsilon(z)=G(z)-\frac{\varepsilon z}{2}G''(z)
 +\varepsilon^2\left(\frac z6G'''(z)+\frac{z^2}{8}G''''(z)\right)
 +O(\varepsilon^3),\qquad G(z)=\frac1{\Gamma(2-z)}.
\]
\end{lemma}
\begin{proof}
Hankel's reciprocal-Gamma formula and termwise integration give
\eqref{pluswrightintegral}; on the two straight rays the factor
\(e^{-r}\) makes the interchange absolutely convergent.
The identity
\[
 F_\varepsilon(\ell)=\ell\int_0^1 e^{-s\varepsilon\ell}\dd s
\]
removes the singularity and gives a stable entire expression.
For real \(\varepsilon\ge0\) and \(\Rea\ell\ge0\),
\[
 |F_\varepsilon(\ell)|\le|\ell|,
 \qquad |F_\varepsilon(\ell)-\ell|
             \le\tfrac12\varepsilon|\ell|^2.
\]
For complex \(|\varepsilon|\le d<1\), the weaker bound
\(|F_\varepsilon(\log r\pm i\pi)|
 \le C(\log r+\pi)r^d\) is enough: its exponential grows
sublinearly compared with \(e^r\) on every compact \(z\) set.
The integral is therefore locally normally convergent in both
variables. Expansion of
\(F_\varepsilon(\ell)=\ell-\varepsilon\ell^2/2
 +\varepsilon^2\ell^3/6+O(\varepsilon^3)\), followed by
differentiation under the integral, proves the formula.
\end{proof}

\begin{corollary}[Fixed scaled zero asymptotics]\label{scaledzeros}
For every fixed integer \(m\ge0\), a simple positive zero
\(z_m(\varepsilon)\) of \(V_\varepsilon\) tends to \(n=m+2\).
Put \(p_m=H_m-\gamma\), with \(H_0=0\). Then
\[
\begin{split}
 z_m(\varepsilon)={}&n+n p_m\varepsilon\\
 &+\left\{\frac n2\left(p_m^2+H_m^{(2)}+\zeta(2)\right)
       +n^2\left(\zeta(3)-H_m^{(3)}\right)\right\}\varepsilon^2
 +O_m(\varepsilon^3).
\end{split}
\]
The corresponding Wright zero is \(-z_m(\varepsilon)/\varepsilon\).
No uniformity as \(m\to\infty\) is asserted.
\end{corollary}
\begin{proof}
Apply the holomorphic implicit function theorem at the simple
zero \(n\) of \(G\). If \(s=z-n\), then
\[
 G(n+s)=(-1)^{m+1}m!s\exp\left\{
 p_ms-\frac{H_m^{(2)}+\zeta(2)}2s^2
 +\frac{H_m^{(3)}-\zeta(3)}3s^3+O(s^4)\right\}.
\]
Substitution into Lemma \ref{pluswright} gives the coefficients.
Reality and simplicity persist for sufficiently small positive
\(\varepsilon\); positivity follows from the limit \(n>0\).
\end{proof}

For clarity, the rigorous numerical implementation of
\eqref{pluswrightintegral} uses real \(z\ge0\) and
\(0\le\varepsilon\le1/2\). With
\(F=F_\varepsilon\), it evaluates
\[
 V_\varepsilon(z)=\frac1\pi\Rea\int_0^\pi
 e^{e^{i\theta}-i\theta+zF(i\theta)}\dd\theta
 -\frac1\pi\Ima\int_1^\infty
 r^{-2}e^{-r+zF(\log r+i\pi)}\dd r.
\]
The sign and orientation of both contour pieces are included here.
Along the straight ray,
\(\Rea F(\log r+i\pi)\le\log r+\varepsilon\pi^2/2\).
If \(U\ge\max(8,2z)\), the omitted tails for
\(\partial_z^j V\), \(j=0,1\), are bounded by
\[
 E_j\le\frac2\pi e^{-U+z\varepsilon\pi^2/2}U^{z-2+j}.
\]
For \(j=1\), use \(|F|\le\log r+\pi\le r\).
The function \path{scaled_wright_hankel.py} evaluates the finite
integrals with directed complex balls and these explicit tails.
The identity \(F_\varepsilon(\ell)=
 \ell\,{}_1F_1(1;2;-\varepsilon\ell)\) avoids division by a
small parameter. Numerical root proposals are kept separate
from the endpoint sign checks.

\begin{lemma}[Parameter derivatives on the scaled Hankel contour]
\label{movinghankel}
Let \(I\Subset(1,3/2]\) be a real interval and let
\(z(a)>0\) be a real quadratic polynomial on \(I\).
Set \(f(a)=V_{a-1}(z(a))\). All Taylor coefficients of \(f\)
can be obtained by differentiating the finite circular and straight
Hankel integrals above. The following bound explicitly controls the
omitted straight-ray coefficient of order \(n\).

At a real parameter \(a\in I\), write
\(z(a+u)=z_0+z_1u+z_2u^2\), and choose uniform bounds
\(z_0\le Z\), \(a-1\le E\), and \(|z_k|\le b_k\).
Define
\[
 C_j=\sum_{k=0}^{\min(2,j)}\frac{b_k}{(j-k+1)!},\qquad
 P_0=1,\qquad P_n=\frac1n\sum_{j=1}^n jC_jP_{n-j}.
\]
If \(U\ge8\) and \(U>2(Z+2n)\), the coefficient error is at most
\begin{equation}\label{movinghankeltail}
 \frac{2P_n}{\pi}\exp(-U+ZE\pi^2/2)U^{Z+2n-2}.
\end{equation}
In particular a midpoint Taylor polynomial through degree \(N-1\),
together with an interval enclosure of \(f^{(N)}/N!\) on \(I\),
gives a rigorous real Taylor enclosure on the entire interval.
\end{lemma}
\begin{proof}
For \(\ell=\log r+i\pi\), \(r\ge1\), use
\[
 F_\varepsilon(\ell)=\ell\int_0^1e^{-t\varepsilon\ell}\dd t,
 \qquad
 |[u^j]F_{\varepsilon+u}(\ell)|
 \le\frac{|\ell|^{j+1}}{(j+1)!}.
\]
Here \(\varepsilon\ge0\), so the modulus of the integrand in
the last derivative integral is at most one. For \(r\ge8\),
\(|\ell|\le\log r+\pi\le r\). Thus the coefficient of
order \(j\ge1\) in \(z(a+u)F_{a-1+u}(\ell)\) is bounded by
\(C_jr^{j+1}\le C_jr^{2j}\). The elementary recurrence for
exponentiating a power series gives the bound \(P_nr^{2n}\).
The constant exponential factor is at most
\(\exp(Z\log r+ZE\pi^2/2)\). Beyond \(U\), the logarithmic
derivative of \(e^{-r}r^{Z+2n}\) is at most \(-1/2\).
Integrating and bounding the remaining \(r^{-2}\) by \(U^{-2}\)
proves \eqref{movinghankeltail}. These same majorants justify
differentiation under the integral. The real Taylor theorem and
a Bernstein enclosure for the finite polynomial complete the proof.
\end{proof}

The implementation \path{scaled_hankel_spectrum.py} uses \(N=16\),
subdividing the real parameter interval when necessary. It proves
opposite signs at the two graphs \(z(a)\pm\eta\); polynomial
proposals alone are not used as zero enclosures. Disjoint graph
intervals then give distinct roots for every parameter in the strip.
A fourth Rayleigh remainder, itself enclosed by a real Taylor
polynomial, gives a lower bound for every unlisted root. The
standalone checker is \path{certify_scaled_moving_spectra.py}.

\begin{proposition}[The endpoint germ and the exceptional law]
\label{endpointgermlimit}
As \(a\downarrow1\), the scaled extremal laws
\(Z_a=(b_a-X_{a,1/a})/c_a\) converge weakly to \(1-\mathbf T\),
where \(\mathbf T\) is the exceptional free \(1\)-stable law of
\cite{HSW}. Moreover, locally uniformly on \(|y|<2\pi\),
\begin{equation}\label{jlimit}
 j_a(y)\longrightarrow j_1(y)
 =e^{-y}+\frac1y-\frac1{e^y-1}
 =\frac1y-\frac{e^{-2y}}{1-e^{-y}}.
\end{equation}
The singularity at zero is removable, and
\[
 k_n(1)=\frac{(-1)^n}{n!}-\frac{B_{n+1}}{(n+1)!},
 \qquad n\ge0,\qquad B_1=-\frac12.
\]
The limiting kernel is already contained in Theorem 3 of
\cite{HSW}; the assertion here identifies it with the regular
endpoint of the variable-index germ. Its nonzero poles are
\(2\pi i\mathbb Z\setminus\{0\}\), each with residue \(-1\).
\end{proposition}
\begin{proof}
The Voiculescu transform of \(Z_a\), with \(\varepsilon=a-1\), is
\[
 \frac a\varepsilon-\frac1\varepsilon
       e^{\varepsilon(i\pi-\log z)}
 \longrightarrow 1+\log z-i\pi,\qquad \Ima z>0.
\]
The limit is the transform of \(1-\mathbf T\), proving weak
convergence by the free convolution continuity theorem.
The logarithmic inverse in Lemma \ref{extremalgerm} tends to
\(h_1(v)=1-e^{-v}-v\). Its two branches give the limiting density
germ. At the endpoint the horizontal boundaries of the strip
\(|\Ima v|<2\pi\) map to curves of modulus at least \(2\pi\).
For any \(R<2\pi\), the relevant inverse branches and density
factors are therefore uniformly holomorphic for \(a\) close to one
on \(|y|\le R\). To bound their size uniformly, if \(t=\Rea v\)
were larger than \(R+2\), the inverse equation and the reverse
triangle inequality would give
\[
 e^{\varepsilon t}\le1+\varepsilon(1+R+e^{-t})
   <1+\varepsilon t\le e^{\varepsilon t},
\]
a contradiction. The same conclusion at \(\varepsilon=0\)
follows by the limiting equation. Cauchy estimates and the locally
uniformly convergent Volterra resolvent hence pass the density
limit to its signed kernel. Theorem 3 of \cite{HSW} identifies
that kernel with \eqref{jlimit}. Expansion of
\(y/(e^y-1)\) gives the stated coefficients and poles.
\end{proof}

This compact analytic limit does not cover neighborhoods approaching
the poles while \(a\downarrow1\), or unbounded radii. It therefore
does not by itself give an asymptotic formula for the ID boundary.

\begin{theorem}[The complete index \(11/10\) slice]\label{eleventenths}
There is a unique \(q_\dagger\) in
\[
 0.1220544<q_\dagger<0.1220545
\]
with a global zero minimum of the signed kernel. With
\(\rho_\dagger=1/2+(9/22)q_\dagger\),
\[
 \frac{1890389}{3437500}<\rho_\dagger<
 \frac{24196981}{44000000},
 \qquad
 0.54993134<\rho_\dagger<0.54993139,
\]
and the exact classification is
\[
 X_{11/10,\rho}\text{ is ID}\quad\Longleftrightarrow\quad
 \rho\in[1/11,1-\rho_\dagger]\cup[\rho_\dagger,10/11].
\]
Both boundary points are included. If \(c=(1/10)^{10/11}\),
the controlling contact has \(x=cy\) with
\(6.68969<y<6.68973\).

There is also a different unique local contact \(K=K_x=0\)
in \(0.0574<q<0.0575\), \(3.7<y<3.9\). Its law is not ID:
throughout this smaller \(q\) band, \(K(c\,7)<0\).
Thus a local zero minimum, even with positive skewness derivative
and positive second radial derivative, need not determine the ID
boundary.
\end{theorem}
\begin{proof}
At \(a=11/10\), sixty distinct Wright-root intervals are
independently checked by evaluating \(V_{1/10}\) at both
endpoints. Every bracket is rational and the endpoint signs
are strict. The twelfth Rayleigh remainder proves
\[
 446^{12a}\left(S_{12}-\sum_{\rm listed}r^{-12a}\right)<1,
\]
so every unlisted root exceeds 446. No completeness of the
root scan is assumed. The checker
\path{certify_scaled_point_spectra.py} ignores the proposal and
Newton traces and recomputes all 120 endpoint signs and the
moment remainder.

The global contact lies slightly beyond \(\xi=\pi/2\), so
we cannot discard the positive-integral contribution to
\(K_\rho\) as nonnegative. For \(D=1+2u\cos\xi+u^2\), use
\[
 D\ge\sin^2\xi,\qquad
 \frac1D=1-2u\cos\xi+
 \frac{(4\cos^2\xi-1)u^2+2u^3\cos\xi}{D}.
\]
The listed terms use validated Laplace quadrature; this identity
bounds the unlisted positive terms with Rayleigh remainders
\(T_3,T_4\). All oscillatory tails use
\(2R^{am+j}e^{-hxR}T_m\) when \(hxR>am+j\).
For the skewness derivative, a valid lower bound is
\[
 K_\rho\ge2\pi x\sum_{\rm listed}
 r e^{-hrx}\cos(xr\cos\omega+\omega)-\pi x\,E_1
 +\frac{a\min(\cos\xi,0)}{\sin^2\xi\,x^a},
\]
where \(E_1\) is the omitted first-derivative residue bound. The last term
follows by differentiating \(\sin\xi/D\); the other term in
that derivative is nonnegative. This explicitly controls the
negative-cosine sector.

The origin is controlled by the extremal kernel. The convergent
germ with \(R=5/2\), \(C=128\) proves \(k_a\le3/2\) for
\(0\le y\le2\). At \(y=2\), the preceding two-term positive
integral upper bound, with the whole Rayleigh moments and a
second-moment oscillatory bound, is less than
\(0.895797<3/2\); each of its positive terms decreases with
\(y\), proving \(k_a\le3/2\) everywhere. On the global
\(q\) band, a separate complex-polynomial bound proves
\(\Rea j_a(ye^{-i\delta})>4/5\) for \(0\le y\le6/5\),
where \(\delta=\pi(a^{-1}-\rho)\). Formula
\eqref{cauchyorigin} therefore gives \(K(c_ay)>1/10\)
on the entire omitted origin interval.

The finite certificate proves positivity on
\([6/5,6.4]\cup[7,20]\), and on the core \([6.4,7]\) it
proves \(\partial_y^2K(c_ay)>1/10\), \(K_\rho>1\), and
opposite signs of \(\partial_yK\) at its endpoints.
At \(q=0.1220544\), the value at \(y=6.689706\) is negative;
at \(q=0.1220545\), its value minus
\((\partial_yK)^2/(2/10)\) is positive. Derivative signs
at \(y=6.68969,6.68973\) enclose the contact radius.
For \(y\ge20\), the second-moment tail bound in
\eqref{lowerextremaltail}, with the present \(h,\xi\), is
strictly positive; its product with \(x^a\) is increasing.
Strict convexity and skewness increase now give the unique
global contact. Endpoint ID and Proposition \ref{idinterval}
give the whole section.

The smaller local contact is proved by the same strict
convexity, skewness increase, and opposite minimum signs on
its separate rectangle. The negative value at \(y=7\) is
uniform throughout \([0.0574,0.0575]\), so this local contact
cannot be an ID boundary. All statements were checked in the archived verification
by \path{certify_eleven_tenths_id.py}: 416 rational boxes,
including both contacts, plus the independent sixty-root
prerequisite and explicit origin and infinite-tail controls.
The record is \path{eleven_tenths_id_verification.json}.
\end{proof}

\begin{theorem}[The complete middle ID region]\label{middleID}
For every \(6/5\le a\le7/5\), the boundary of the upper-half ID
section is the unique global contact in the following certified band.
Put \(c_a=(a-1)^{1/a}\) and
\(q=(\rho-1/2)/(1/a-1/2)\). Partition the index interval into
\[
 I_j=[j/100,(j+1)/100],\qquad j=120,\ldots,139.
\]
On each \(I_j\), the exact rational quadratic locators \(Q_j,Y_j\)
in \path{middle_id_region_manifest.json} define the band
\[
 |q-Q_j(a)|\le1/500,\qquad |y-Y_j(a)|\le3/10,
 \qquad x=c_ay.
\]
There is exactly one pair \((q_*(a),y_*(a))\) in this band for which
\(K_{a,\rho}(c_ay)=\partial_yK_{a,\rho}(c_ay)=0\),
and it is the only global zero minimum. With
\(r(a)=1/2+(1/a-1/2)q_*(a)\),
\[
 X_{a,\rho}\text{ is ID}\quad\Longleftrightarrow\quad
 \rho\in[1-1/a,1-r(a)]\cup[r(a),1/a].
\]
Equality is included. Combined with the preceding upper-region
certificates, a unique controlling contact is now certified on the
entire interval \([6/5,\alpha_*]\). The locator polynomials specify
enclosing bands, not exact formulas for the boundary.
\end{theorem}
\begin{proof}
On each strip, Lemma \ref{movinghankel} encloses twenty distinct
moving Wright zeros using exact rational graph brackets. All endpoint
signs are strict on complete real parameter covers; no completeness
of the preliminary scan is assumed. A fourth Rayleigh remainder
places every unlisted physical root above a positive constant
\(R_j\). The complete spectral verification contains 1127 sign
boxes. Every range and Taylor remainder is recomputed by
\path{certify_scaled_moving_spectra.py}.

The kernel calculation uses scaled roots
\(\widehat r_n=(a-1)^{1/a}r_n=z_n^{1/a}\) and moments
\(\widehat S_m=S_m/(a-1)^m\). This retains the exact cancellation
between physical scale and root motion. The listed positive terms
use the validated Laplace quadrature already described, and the
unlisted terms use the two-term denominator identity and its
\(T_3,T_4\) remainder. Omitted oscillatory terms use
\(2\widehat R^{am+k}e^{-hy\widehat R}\widehat T_m\),
whenever \(hy\widehat R>am+k\). The lower bound for the positive
integral is
\[
 \frac{\sin\xi}{\pi}\left[
 \frac{y^{-a}}{a-1}
 -2a\cos\xi\,\Gamma(2a)\widehat S_2y^{-2a}
 -a\Gamma(3a)\widehat S_3y^{-3a}\right].
\]
For origin control, a convergent germ proves \(j_a\le3/2\) on
\([0,2]\). A whole-moment upper estimate at \(y=2\), with
positive decreasing power terms, proves the same bound on the
remaining half-line. On the prescribed skewness band the complex
germ gives \(\Rea j_a(ye^{-i\delta})>4/5\) for \(0\le y\le6/5\).
Thus \eqref{cauchyorigin} gives \(K(c_ay)>1/10\) throughout the
omitted origin interval.

The finite cover proves positivity on
\([6/5,Y_j(a)-3/10]\cup[Y_j(a)+3/10,7]\). On the core it proves
\[
 \partial_y^2K(c_ay)>1/100,\qquad K_\rho(c_ay)>1/2,
\]
and opposite radial derivative signs at the two endpoints.
At \(q=Q_j(a)-1/500\), the value at \(y=Y_j(a)\) is negative.
At \(q=Q_j(a)+1/500\), the value minus
\((\partial_yK)^2/(2/100)\) is positive. These whole-parameter
inequalities give existence and uniqueness of the local zero
minimum, with opposite minimum signs on the two sides of the band.

For the remaining infinite tail, at \(y=7\) subtract absolute
listed exponentials and a first-moment omitted-root bound from the
preceding positive-integral lower bound. If \(\cos\xi<0\), discard
its favorable term. The result is strictly positive. The additional
checks \(7h\widehat r_1>a\) and \(7h\widehat R>a\) show that
every subtracted exponential, after multiplication by \(y^a\),
decreases for \(y\ge7\); all remaining power losses decrease too.
This proves positivity on the whole infinite tail.

The checker \path{certify_middle_id_region.py} independently
recomputes the germ prerequisites, all spectral signs, and all 6733
kernel boxes. The manifest lists the twenty verified strips, their
exact locators, and hashes of the unchanged proof inputs.
Consequently the zero minimum is global and unique.
Endpoint ID and the interval theorem give the entire skewness
section and reflection gives its lower half. At common strip
endpoints, global uniqueness identifies the two constructions.
\end{proof}

\begin{theorem}[Competing global ID contacts]\label{IDcrossover}
Put \(I=[29/25,117/100]\), \(t=a-233/200\), and define the
following exact rational locator polynomials:
\[
\begin{aligned}
 Q_1(a)&=0.1751650016654+1.70766807201t-0.6820005682617t^2,\\
 Q_2(a)&=0.1728668598909+0.8093353588945t+0.7122035515794t^2,\\
 Y_1(a)&=3.865102673082+1.069198034134t-0.8285962464605t^2,\\
 Y_2(a)&=6.964612825586+3.897040936013t-6.114433090261t^2.
\end{aligned}
\]
For every \(a\in I\), each band
\[
 |q-Q_i(a)|\le1/2000,\qquad |y-Y_i(a)|\le3/10
\]
contains a unique local contact \((q_i(a),y_i(a))\) satisfying
\(K(c_ay)=\partial_yK(c_ay)=0\). Both contact curves are
continuous, and the two radial cores are disjoint. The complete
upper-half classification is
\begin{equation}\label{IDmaxbranches}
 X_{a,\rho}\text{ is ID}\quad\Longleftrightarrow\quad
 q\ge\max\{q_1(a),q_2(a)\},\qquad 0<q\le1.
\end{equation}
Reflection gives the lower half and equality is included.

There is at least one \(a_\dagger\in(1.1613,1.1636)\) at which
\(q_1(a_\dagger)=q_2(a_\dagger)\). At this index the ID boundary
has exactly two distinct global zero minima, one in each radial
core. Thus global contact uniqueness fails in the free stable
family. No uniqueness of \(a_\dagger\), corner, or nonanalyticity
of the boundary is asserted here.
\end{theorem}
\begin{proof}
Forty moving Wright roots on \(I\) have independently verified
Hankel signs in 164 rational parameter boxes. Consecutive root
graphs are separated by positive quadratic differences at the
same parameter. Their full ranges at different parameters may
overlap, which has no bearing on distinctness at a fixed index.
A fourth Rayleigh remainder puts every unlisted physical root
above 90. The specialized spectral verifier is
\path{certify_crossover_spectrum.py}.

Write \(J_i(a)=[Y_i(a)-3/10,Y_i(a)+3/10]\) and
\(\eta=1/2000\). On each local band the verified bounds are
\[
 \partial_y^2K(c_ay)>1/100,
\]
opposite radial derivative signs at the endpoints of \(J_i(a)\),
a negative value at \(q=Q_i(a)-\eta,y=Y_i(a)\), and a positive
value of \(K-(\partial_yK)^2/(2/100)\) at
\(q=Q_i(a)+\eta,y=Y_i(a)\). Moreover, on both radial cores,
\[
 K_\rho>1/2
\]
throughout the entire skewness envelope
\([\min(Q_1,Q_2)-\eta,\max(Q_1,Q_2)+\eta]\).
Strict convexity and skewness increase give the two unique local
contacts. Compactness and uniqueness give their continuity in
\(a\); no parameter differentiation is needed.

The exterior certificate uses only the narrower band
\[
 q\in[\max(Q_1,Q_2)-\eta,\max(Q_1,Q_2)+\eta].
\]
It proves strict positivity off \(J_1(a)\cup J_2(a)\) at every
scale. The origin proof uses the extremal bound \(j_a\le3/2\),
the convergent complex germ, and the nonnegative pole term in
\eqref{cauchyorigin}; where useful the pole term is retained.
Three finite intervals cover the complement of the two cores
between \(y=6/5\) and \(y=10\). Beyond 10, the listed absolute
exponential and first-moment bounds give a positive lower
bound whose product with \(y^a\) increases.

Set \(q_*=\max(q_1,q_2)\). This value belongs to the narrower
exterior band. At \(q_i\), strict convexity gives nonnegativity
on \(J_i\); the proved skewness monotonicity preserves it up to
\(q_*\). Consequently the entire kernel is nonnegative at
\(q_*\). At least one core has a zero minimum. Just below
\(q_*\), the value at a controlling contact radius is negative.
The interval theorem and endpoint ID now prove
\eqref{IDmaxbranches}. If the two contact values coincide,
strict convexity gives exactly one zero in each core and the
exterior is strictly positive.

At the endpoints of \(I\), the exact locator inequalities give
\[
 Q_2(1.16)-Q_1(1.16)>0.0022283>2\eta,
 \qquad Q_1(1.17)-Q_2(1.17)>0.0067549>2\eta.
\]
Thus the order of the true contact values reverses, proving
existence of a double contact by continuity. For localization,
\(D=Q_1-Q_2\) is strictly increasing on \(I\), while
\[
 D(1.1613)<-0.0010447<-2\eta,
 \qquad D(1.1636)>0.0010377>2\eta.
\]
Every equality \(q_1=q_2\) is therefore in the stated smaller
interval. Monotonicity of this locator difference does not
establish monotonicity of the true contact difference.

The full verifier \path{certify_id_crossover.py} independently
recomputes all spectral prerequisites and all 1924 kernel boxes.
Its record is \path{id_crossover_verification.json}; the exact
localization checks are in \path{id_crossover_localization.json}.
\end{proof}

\begin{corollary}[Complete lower contact cover]\label{lowercontactcover}
The complete ID classification is effectively certified throughout
\(11/10\le a\le\alpha_*\). On \([11/10,29/25]\) the controlling
contact is unique and lies near the second radial branch of
Theorem \ref{IDcrossover}. On \([117/100,\alpha_*]\) it is unique
and continues the first branch. On the intervening interval
\([29/25,117/100]\), formula \eqref{IDmaxbranches} applies.
\end{corollary}
\begin{proof}
Nine further adjacent strips use the single-core specialization of
the proof of Theorem \ref{IDcrossover}. The quadratic locators are
recorded as exact decimal rationals in
\path{lower_contact_region_manifest.json}. Each has skewness
half-width \(1/2000\) and radial half-width \(3/10\).
The checker \path{certify_single_contact_region.py} recomputes
the root signs, moment remainder, germ, convexity, skewness
derivative, endpoint signs, and the entire exterior. The latter
includes the origin and all \(y\ge10\).
\[
\begin{array}{c|r|r}
\text{index interval}&\text{kernel boxes}&\text{root-sign boxes}\\\hline
{[1.10,1.11]}&1642&92\\
{[1.11,1.12]}&1332&92\\
{[1.12,1.13]}&1816&90\\
{[1.13,1.14]}&2682&90\\
{[1.14,1.15]}&7478&88\\
{[1.15,1.16]}&126765&88\\
{[1.16,1.17]}&1924&164\\
{[1.17,1.18]}&1689&88\\
{[1.18,1.19]}&1287&88\\
{[1.19,1.20]}&1125&90
\end{array}
\]
There are 147740 kernel boxes and 970 root-sign boxes in total,
including the two-core strip. The other nine strips use thirty
moving roots each. Their graph separation is checked at each
common parameter, as in the two-core proof. The manifest checks
the exact adjacent cover and the hashes of the completed
independent verifications; it does not substitute for those
verifications. Combining this cover with the middle and upper
classifications proves the assertion.
\end{proof}

\section{Effective approximation of the boundaries}\label{app:effective}

The strict sign criteria become terminating approximation procedures
once the origin, tail and omitted spectrum have explicit bounds.
The ID and GGC constructions below do not require contact uniqueness.

\subsection{Effective boundary computation}
\begin{lemma}[Pole cancellation at the ID origin]\label{effectiveorigin}
Let \(1<a\le\alpha_*\), \(c_a=(a-1)^{1/a}\), and suppose the
extremal kernel satisfies \(|k_a(z)-3/2|\le\eta<1/2\) on
\(|z|\le D\). Then, uniformly over the admissible upper half,
\[
 K_{a,\rho}(x)\ge3/2-3\eta>0\qquad(0<x\le D/2).
\]
One may take \(D=c_a/200,\eta=12/25\) for all
\(1<a\le\alpha_*\), or \(D=c_a/3,\eta=17/40\) when
\(1<a\le13/10\).
\end{lemma}
\begin{proof}
Write \(\delta=\pi(1/a-\rho)\) and
\(b_a=ac_a/(a-1)=\int k_a\). The Cauchy continuation formula is
\[
 K(x)=2\Rea k_a(xe^{-i\delta})+
 \frac{b_a\sin\delta}{\pi x}
 -\frac{x\sin\delta}{\pi}\int_0^\infty
 \frac{k_a(u)\dd u}{(u-x\cos\delta)^2+x^2\sin^2\delta}.
\]
The normalized integral over \([0,D]\) is at most \(3/2+\eta\).
Its remainder is at most
\(xb_a\sin\delta/[\pi(D-x)^2]\), using endpoint ID and
\(k_a\ge0\). For \(x\le D/2\), the displayed positive pole
dominates this remainder. The first term is at least \(3-2\eta\).
The boundary case \(\delta=0\) follows by continuity.

For completeness the uniform germ constants follow from the inverse
equation with radius \(R=1\) and bound \(M=9\). The inequality
\(\log9>2+1/9\), together with \(e^u\ge1+u\), gives the
inverse-root bound for every \(a>1\); its analytic radius is at
least four for \(a\le2\). The resulting Volterra bound is
\(|j_a(y)-3/2|\le e^{77|y|}-1\) for \(|y|\le1/2\).
Since \(e^{77/200}-1<12/25\), the first choice follows.
For the second choice, exact absolute summation of the previously
proved 128 coefficients on \(|y|\le1/3,\ 1\le a\le13/10\),
including their geometric remainder, gives
\(0.423666806557<17/40\). These constants are independently
checked by \path{certify_universal_id_origin.py} and
\path{certify_near_one_id_origin.py}.
\end{proof}

\begin{theorem}[Constructive critical boundaries]\label{effectiveboundaries}
For each computable \(1<a<\alpha_*\), \(r(a)\) is computable to
arbitrary positive rational accuracy. The same holds for \(g(a)\)
at every computable \(4/5<a<1\). Neither assertion assumes
uniqueness of the controlling contact or simplicity of every
Wright zero. Equality to a boundary is not claimed decidable
from an arbitrary computable-real name.
\end{theorem}
\begin{proof}[ID part]
Fix \(1/2<\rho<1/a\), put \(h=\sin\omega>0\), and let
\(S_j=\sum r_n^{-aj}\). The inequalities
\((1+u^a)^{-2}\ge1-2u^a\) and
\(e^{-v}\le(2a/e)^{2a}v^{-2a}\) give
\[
 K(x)\ge\frac{\sin\xi}{\pi x^a}-C_2x^{-2a},\quad
 C_2=S_2\left[\frac{2a\Gamma(2a)\sin\xi}{\pi}
                  +2\left(\frac{2a}{eh}\right)^{2a}\right].
\]
Thus \(X=(2\pi C_2/\sin\xi)^{1/a}\) is an explicit infinity
cutoff. Lemma \ref{effectiveorigin} supplies a computable origin
cutoff \(x_0>0\).

All Wright zeros are negative real. Computable entire-series tails
and argument-principle isolation on rational rectangles enumerate
them with multiplicities; enumerate nearby rectangle boundaries
to avoid zeros on a contour. For any finite spectral part put
\(T_1=S_1-\sum_{\mathrm{included}}r_n^{-a}\).
The omitted entire kernel on \([x_0,X]\) has absolute value at most
\[
 x^{-a}T_1\left[\frac{a\Gamma(a)}{\pi\sin\xi}
                       +2(a/e)^ah^{-a}\right],
\]
which tends uniformly to zero. Finite integral terms have explicit
exponential tails. Increasing precision, spectral truncation and
radial subdivision therefore gives convergent whole-interval
enclosures.

For \(\rho>r(a)\), strict interior positivity and compactness give
a finite positive certificate. For \(\rho<r(a)\), a negative
value at some positive radius persists at a rational radius and
is eventually detected. Dovetail both searches over rational
\(p<q\), seeking a negative witness at \(p\), a positive complete
certificate at \(q\), and \(q-p\) below the requested error.
Such a pair exists and the search terminates. A computable real
index is treated by successively narrower parameter intervals in
these strict finite tests.
\end{proof}

\begin{lemma}[All-angle parabolic descent]\label{allangledescent}
For \(0<b\le1/4\), put \(a=1-b\), \(c=\cos(2\pi b)\),
\(k=a/b\), and
\[
 \kappa_b=\frac{(1-c)(c+k)}{2\{1+3c+(1-c)k\}}>0.
\]
The phase in the parabolic representation satisfies
\(\Rea\Phi\le-\kappa_b x^2\) throughout the slit plane.
Uniformly for \(0\le b\le1/4\) and
\(|\arg v|\le\pi\rho_0<\pi\), it also satisfies
\[
 \Rea\Phi\le-(1-\rho_0)x^2/4.
\]
The logarithm is the continuous parabolic-contour logarithm.
\end{lemma}
\begin{proof}
Set \(h=x/\sqrt2,\lambda=\sqrt v\). The phase is holomorphic on
\(\Rea\lambda>0\) and equals
\[
 (\lambda+ih)^2-\lambda^2-
 \lambda^{2-2b}\{(\lambda+ih)^{2b}-\lambda^{2b}\}/b.
\]
At \(\lambda=iy\), write \(X=|y+h|,Y=|y|\). Its negative real
part is \(X^2+kY^2-dX^{2b}Y^{2a}/b\), with \(d=1\) on
equal-sign portions and \(d=c\) on opposite-sign portions.
Concavity gives \(X^{2b}Y^{2a}\le2bXY+(1-2b)Y^2\).
On equal-sign portions this bounds the gap below by \(h^2\).
On opposite-sign portions, \(X+Y=|h|\), and the gap is at least
\(X^2+[c+(1-c)k]Y^2-2cXY\). Its constrained minimum is
\(2\kappa_bh^2\); evaluation at \(Y=0\) also gives
\(2\kappa_b\le1\). At infinity the phase tends uniformly to
\(-2ah^2\). The harmonic maximum principle on increasing
half-disks proves the first bound.

For \(h>0\), the harmonic function
\(h^2(1/2+\arg\lambda/\pi)\) is a lower bound for the gap:
use \(h^2\) on the upper imaginary boundary, zero on the lower,
and the same infinity limit. For \(h<0\), reverse the sign of
\(\arg\lambda\). Since \(|\arg\lambda|\le\pi\rho_0/2\),
the second bound follows. Its removable limit proves the case \(b=0\).
\end{proof}

\begin{proof}[GGC part of Theorem \ref{effectiveboundaries}]
For a fixed trial \(1/2<\rho<1\), use a finite-radius chart and
\(s=|v|^{-1/2}\) at infinity. The retained-circle Hankel formula
and Lemma \ref{allangledescent} give explicit tails and convergent
interval enclosures. The normalized endpoint signs are strictly
positive, including at \(s=0\).

A positive certificate consists of a complete radial partition
with positive normalized \(\Im H\), together with an open
coordinate-half-plane cover of
\(Z(v)=(1+v)^{3/2}e^{av/b}W_a(-v^a/b)\).
Its endpoint limits are positive. Numbering the four half-planes
cyclically, the sum of adjacent quarter-turns computes the ray
image winding. Adjacent planes cannot be opposite, because they
contain the same endpoint value. Convexity permits homotopy to
a polygon within these nonzero half-planes. Zero winding and
the argument principle on truncated sectors exclude every
interior zero; the endpoint arcs use the uniform asymptotics.
The exact ray criterion then proves GGC.

Every strict interior trial has such a finite certificate by
compactness and strict positivity. If a trial lies beyond the
boundary, the Hopf inequality at the first contact gives an open
negative set at a smaller angle. Enumeration of rational angles
and radii must find a strict negative witness. Two distinct
trisection trials avoid stalling when one equals the boundary.
Increasing precision, integration cutoffs and subdivision budgets
therefore encloses the endpoint to any requested width.
The finite strict tests also handle computable-real indices by
interval names. The rational-index implementation is
\path{compute_ggc_boundary.py}; its independent verifier repeats
the cover, winding and negative witness.
\end{proof}

\section{Boundary asymptotics at index one}\label{app:asymptotics}

We first obtain the leading ID scale from uniform spectral estimates.
We then localize the GGC contact and refine the ID expansion to second
order. The last subsection records finite slices and the unit-origin
estimate used in the ID proof. Qualitative eventual assertions are
kept separate from certified numerical thresholds.

\subsection{The exact ID boundary scale at index one}
The compact germ limit alone does not control a growing number of
Wright zeros. The next two lemmas supply the missing uniform
information: a counting estimate from endpoint ID, and a phase
estimate from a parameter-uniform saddle integral.

\begin{lemma}[Uniform spectral heat trace]\label{uniformheattrace}
Put \(e=a-1\), and let \(\widehat r_n=(e\lambda_n)^{1/a}\)
be the scaled positive Wright roots. Define
\[
 N_a(R)=\#\{n:\widehat r_n\le R\},\qquad
 \mathcal L_a(v)=\sum_n e^{-v\widehat r_n}.
\]
For \(a>1\) sufficiently close to one,
\begin{equation}\label{rootcountbound}
 N_a(R)\le4R\quad(R>0).
\end{equation}
Moreover,
\begin{equation}\label{heattracelimits}
 v\mathcal L_a(v)\longrightarrow1
 \quad(a\downarrow1, v\downarrow0),\qquad
 \sup_{v>0}v^a\mathcal L_a(v)\longrightarrow1
 \quad(a\downarrow1).
\end{equation}
The first limit is joint, with no restriction on the relative
rates of its two parameters.
\end{lemma}
\begin{proof}
The scaled extremal variable \(Z_a\) is nonnegative and ID,
has left support endpoint zero, and has L\'evy density
\(j_a(u)/u\), where \(j_a\ge0\). Thus its drift is zero. Write
\[
 \Psi_a(s)=-\log\E e^{-sZ_a}
   =\frac{as}{e}-\log W_a(s^a/e),\qquad
 J_a(s)=\Psi'_a(s)=\int_0^\infty e^{-su}j_a(u)\dd u.
\]
For
\(T_{j,a}(s)=\sum_n(1+(\widehat r_n/s)^a)^{-j}\),
logarithmic differentiation of the canonical product gives
\[
 T_{1,a}(s)=\frac{s}{e}-\frac{s}{a}J_a(s),\qquad
 T_{2,a}(s)=\frac{s}{a}-\frac{es}{a^2}J_a(s)
                         +\frac{s^2}{a^2}J'_a(s).
\]
Both \(J_a\ge0\) and \(J'_a\le0\). Consequently
\(T_{2,a}(s)\le s/a\), which proves \eqref{rootcountbound}.

There is a common bound for \(j_a(u)\) on a fixed neighborhood
of zero, by the convergent germ. Also
\[
 J_a(1)=a\frac{V'_e(-1)}{V_e(-1)}=O(1),
\]
by Lemma \ref{pluswright}, since \(V_0(-1)=1/2\).
Splitting its Laplace integral into this neighborhood and its
complement proves uniformly for \(s\ge2\) that
\(J_a(s)=O(s^{-1})\) and \(J'_a(s)=O(s^{-2})\). For the
complement one bounds against the integrable measure
\(e^{-u}j_a(u)\dd u\); its remaining exponential factor
decays uniformly. Hence
\begin{equation}\label{T2uniform}
 T_{2,a}(s)=s/a+O(1),\qquad s\ge2,
\end{equation}
with a uniform constant.

Consider any sequences \(a\downarrow1,v\downarrow0\), and the
measures \(\mu_{a,v}=v\sum_n\delta_{v\widehat r_n}\).
They satisfy \(\mu_{a,v}([0,R])\le4R\). Equation
\eqref{T2uniform} implies, for each \(t>0\),
\[
 \int_0^\infty\frac{\mu_{a,v}(\dd u)}{(1+(u/t)^a)^2}
 =vT_{2,a}(t/v)\longrightarrow t.
\]
Every vague subsequential limit therefore satisfies
\(\int(u+t)^{-2}\mu(\dd u)=1/t\). The linear mass bound
controls both tails in passing to the limit. This transform
uniquely identifies \(\mu\) as Lebesgue measure: use
\((u+t)^{-2}=\int_0^\infty w e^{-w(u+t)}\dd w\)
and uniqueness of the Laplace transform twice.
The same mass bound permits integration against \(e^{-u}\),
proving the joint heat-trace limit.

On every fixed compact interval of \(v>0\), compact convergence
\(V_e\to1/\Gamma(2-z)\), the argument principle, and
\eqref{rootcountbound} give
\[
 \mathcal L_a(v)\longrightarrow
 \frac{e^{-2v}}{1-e^{-v}}.
\]
The limit satisfies \(v\mathcal L_1(v)<1\). The smallest
scaled root is uniformly bounded below by a positive constant;
together with \eqref{rootcountbound}, this makes
\(v^a\mathcal L_a(v)\) uniformly small for large \(v\).
At small \(v\le1\), \(v^{a-1}\le1\) and the joint limit
already applies. These three ranges prove the upper limit in
the second assertion. Taking \(v=e\), so that \(e^e\to1\),
proves its matching lower limit.
\end{proof}

\begin{lemma}[Uniform large-root phase]\label{uniformrootphase}
There are constants \(e_0>0,R_0,C_0\) such that every scaled
Wright root \(r=\widehat r_n\ge R_0\), for \(0<e\le e_0\),
satisfies
\begin{equation}\label{phasequantization}
 \operatorname{dist}(r,\mathbb Z)
 \le C_0(e+e^2r+r^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
Take \(e_0<1/2\). The Hankel contour for
\(W_{1+e}(-r^{1+e}/e)\) can be collapsed to the two negative
real rays: its small circle tends to zero, because
\(\cos(\pi e)>0\). With the stated orientation,
\[
 W_{1+e}(-r^{1+e}/e)=-\frac1\pi\Ima I_e(r),\qquad
 I_e(r)=\int_0^\infty u^{-2}
 \exp\{-u-r^{1+e}e^{-i\pi e}u^{-e}/e\}\dd u.
\]
Put \(\eta=\pi e/(1+e)\), \(k=e^{-i\eta}\), and rotate
the integration ray to \(u=rkt\), \(t>0\). At infinity
the rotation is allowed by \(\Rea k>0\), and at zero by
the corresponding strictly positive real part of the inverse
power in the exponent. This gives the exact formula
\[
 I_e(r)=\frac{e^{-(1+e)rk/e}}{rk}
       \int_0^\infty t^{-2}e^{-rk f_e(t)}\dd t,
 \quad f_e(t)=t-1+\frac{t^{-e}-1}{e}.
\]
The extension at zero is \(f_0(t)=t-1-\log t\).
For \(t>0\), \(f_e(t)\ge f_0(t)\ge0\), with a unique
minimum at \(t=1\), and \(f''_e(1)=1+e\).

Uniform Laplace expansion at this minimum yields
\[
 \int_0^\infty t^{-2}e^{-rk f_e(t)}\dd t
 =\sqrt{\frac{2\pi}{(1+e)rk}}\{1+O(r^{-1})\},
\]
uniformly for \(0\le e\le e_0\). To justify uniformity,
use the common analytic Morse coordinate near \(t=1\);
its density has bounded Taylor coefficients on the compact
parameter interval. The odd first term integrates to zero and
the quadratic remainder contributes relative \(O(r^{-1})\).
Off a common neighborhood, \(f_e\ge f_0\) and
\(\Rea k\ge\cos(\pi e_0/(1+e_0))>0\) give a uniform
exponentially small tail. The weighted integral
\(\int t^{-2}e^{-R\Rea(k)f_0(t)}\dd t\) is finite for a
fixed sufficiently large \(R\), including the endpoint zero.

It follows that
\[
 I_e(r)=\sqrt{\frac{2\pi}{1+e}}(rk)^{-3/2}
             e^{-(1+e)rk/e}\{1+O(r^{-1})\}.
\]
At a zero of \(W\), the imaginary part vanishes. Its leading
phase, divided by \(\pi\), is
\[
 d_e r+\frac{3e}{2(1+e)},\qquad
 d_e=\frac{\sin\eta}{\eta}=1+O(e^2).
\]
The distance of this quantity to an integer is \(O(r^{-1})\).
This proves \eqref{phasequantization}. No matching of each
large root with its global index is required.
\end{proof}

\begin{theorem}[Sharp ID boundary asymptotic]\label{IDlinearasymptotic}
For the continuous boundary \(r(a)\) in the global ID interval
theorem,
\begin{equation}\label{IDboundarylinear}
 \lim_{a\downarrow1}\frac{r(a)-1/2}{a-1}=2.
\end{equation}
Equivalently, its normalized skewness satisfies
\(q_*(a)\sim4(a-1)\). For every fixed \(C>4\), the test
curve \(q=C(a-1)\) is ID for all sufficiently small \(a-1>0\);
for every fixed \(0<C<4\), it is non-ID there. The assertion
does not imply a unique controlling radius near index one.
\end{theorem}
\begin{proof}
Fix \(C>0\), take \(q=Ce\), and write
\(h=\sin\omega\), \(c=\cos\omega\). Then
\[
 h/e\longrightarrow\pi C/2,\qquad
 c=1+O(e^2),\qquad \xi\longrightarrow\pi/2.
\]
Let \(P_a(y)=\sum_nB_{a,\xi}(\widehat r_n y)\) denote the
positive part of \(K_{a,\rho}(c_a y)\). The scaled Rayleigh
sums satisfy
\(\sum\widehat r_n^{-a}=1/(e\Gamma(a+1))\), while their
orders two and three stay bounded as \(e\downarrow0\).
The elementary inequality
\(1/(1+2bz+z^2)\ge1-2bz-z^2\) therefore implies, for each
fixed \(Y>0\),
\begin{equation}\label{positiveuniformnearone}
 \inf_{y\ge Y}e y^aP_a(y)\ge1/\pi-o(1).
\end{equation}
Here all error terms are bounded by constants times
\(eY^{-a}\) and \(eY^{-2a}\). At every fixed \(y>0\),
the stronger equality \(e y^aP_a(y)\to1/\pi\) follows by
bounding the absolute error using the denominator lower bound
\(\sin^2\xi\).

For \(C>4\), drop the cosine signs and use
Lemma \ref{uniformheattrace}:
\[
 \sup_{y>0}2e y^a\mathcal L_a(hy)
 =2e h^{-a}\sup_{v>0}v^a\mathcal L_a(v)
 \longrightarrow\frac4{\pi C}<\frac1\pi.
\]
Together with \eqref{positiveuniformnearone}, this proves
\(K(c_a y)>0\) for all \(y\ge Y\).

There is no missing origin range. Choose \(Y=1\) and put
\(\delta=\pi(1/a-1/2)(1-q)\), so \(\delta\to\pi/2\).
The scaled Cauchy formula \eqref{cauchyorigin} reads
\[
 K(c_a y)=2\Rea j_a(ye^{-i\delta})
 +\frac{a\sin\delta}{\pi e y}
 -\frac{y\sin\delta}{\pi}
  \int_0^\infty\frac{j_a(u)\dd u}
       {u^2-2uy\cos\delta+y^2}.
\]
The germ is uniformly bounded on \(|z|\le1\). Furthermore
\[
 \Psi_a(1)=1-\log V_e(-1)=O(1),\qquad
 \int_1^\infty j_a(u)u^{-1}\dd u=O(1),
\]
the second bound following from the positive L\'evy representation
of \(\Psi_a(1)\). For small \(e\), \(\cos\delta\le1/2\),
so the denominator is at least \((u^2+y^2)/2\).
On \(0<u<1\), boundedness of \(j_a\) and
\(\int_0^1(u^2+y^2)^{-1}\dd u\le\pi/(2y)\)
give a uniformly bounded Poisson term; on \(u\ge1\), the
displayed weighted integral gives the same conclusion for
\(0<y\le1\). The positive pole term tends uniformly to
infinity on this range. Thus the whole kernel is positive and
the test curve is ID.

For the converse, put \(y_m=2\pi m\), where \(m\ge1\) is
any fixed integer. We claim
\[
 e\sum_n e^{-hy_m\widehat r_n}
      \{\cos(cy_m\widehat r_n)-1\}\longrightarrow0.
\]
Roots below a fixed \(R\) contribute \(O(eR)\), by
\eqref{rootcountbound}. For
\(R\le\widehat r_n\le M/e\), Lemma \ref{uniformrootphase}
and \(c=1+O(e^2)\) make the phase distance from
\(2\pi\mathbb Z\) at most \(O_m(R^{-1}+eM)\).
The total weighted mass multiplied by \(e\) is bounded by
the heat-trace lemma. Roots above \(M/e\) contribute at most
\(O_C((M+1)e^{-\kappa_C M})\), again by the linear counting
bound. Let \(e\to0\), then \(R,M\to\infty\), to prove
the claim. Consequently
\begin{equation}\label{IDresonancelimit}
 \lim_{e\downarrow0}e y_m K_{a,\rho}(c_a y_m)
 =\frac1\pi\left(1-\frac4C\right).
\end{equation}
For \(C<4\) this is negative, so the test curve is non-ID.
Theorem~\ref{globalidshape} now sandwiches \(q_*(a)/e\)
between every fixed \(C<4\) and every fixed \(C>4\).
Finally \(r(a)-1/2=(1/a-1/2)q_*(a)\), proving
\eqref{IDboundarylinear}. All fixed resonances in
\eqref{IDresonancelimit} have the same leading threshold;
the proof makes no claim selecting a unique one.
\end{proof}

\begin{proposition}[An explicit linear ID wedge]\label{linearIDwedge}
For \(1<a\le501/500\), every admissible upper-half parameter
with \(q\ge6(a-1)\) is ID, as is its reflection.
\end{proposition}
\begin{proof}
It suffices to prove ID on \(q=6e\). For \(1<a\le3/2\),
\((1+u^a)^2\le e^{2u}\). H\"older's inequality therefore gives
\[
 B_{a,\xi}(v)\ge
 \frac{\Gamma(a+1)\sin\xi}{\pi(v+2)^a}
 \ge\frac{\Gamma(a+1)\sin\xi\,h^a}
 {\pi\{1+(2h)^{a/e}\}^{e}}\frac1{1+(hv)^a}.
\]
Put \(M_a=\sup_{w\ge0}e^{-w}(1+w^a)^2\). Applying
\eqref{zi} at the changed scale \(hx\) gives
\[
 K(x)\ge\left[
 \frac{\Gamma(a+1)\sin\xi\,h^a}
 {\pi\{1+(2h)^{a/e}\}^{e}}-\frac{2eM_a}{a}
 \right]\sum_n\frac1{1+(hr_nx)^a}.
\]
For \(0<e<1/2\), an elementary bound is
\[
 M_a\le\frac4{\exp(1)}\frac{\exp(-4e)}{(1-2e)^2}.
\]
Indeed, on \(w\le1\) use \(w^a\le w\); on \(w\ge1\)
use \(1+w^a\le w^e(1+w)\), \(\log w\le w-1\), and
maximize the resulting exponential quadratic.

Set \(E=1/500\), \(\Omega=3\pi E\), and
\(d=3\pi(1-E)(1+E)^{-1}(1-\Omega^2/6)\).
Uniformly on \(0<e\le E\),
\[
 h/e\ge d,\quad h^a/e\ge d(dE)^E,\quad
 \sin\xi\ge\cos(5\pi E/2),\quad
 \{1+(2h)^{a/e}\}^e\le2^E.
\]
For the second estimate use that \(e\log(de)\) decreases
on \((0,E]\); the last uses \(2h<1\).
Also \(\Gamma(a+1)\ge1\). The coefficient in brackets,
divided by \(e\), is therefore at least
\[
 \frac{d(dE)^E\cos(5\pi E/2)}{\pi2^E}
 -\frac8{\exp(1)}\frac{\exp(-4E)}{(1-2E)^2}
 >0.0166>0.
\]
The strict constant inequality is independently checked by
\path{certify_linear_id_wedge.py}. This proves positivity for
every \(x>0\) without a root truncation or spatial grid.
The interval theorem supplies all larger admissible \(q\).
\end{proof}

\subsection{The sharp GGC endpoint expansion}
\begin{theorem}\label{GGCsharpendpoint}
As \(b\downarrow0\),
\[
 g(1-b)=\frac{\sqrt b}{\pi\sqrt2}-b+
 \frac{2\pi^2+13}{12\pi\sqrt2}b^{3/2}-b^2+O(b^{5/2}).
\]
For all sufficiently small positive \(b\), its global controlling
radial contact is unique. More precisely, real-analytic functions
\(w,V\) near zero satisfy \(w(0)=1/2,w'(0)=\pi^2/6\) and
\[
 g(1-b)=\frac{\arcsin\sqrt{bw(b)}-\pi b}{\pi(1-b)}.
\]
If \(\zeta(b)\) is the continued reciprocal-Gamma zero near two,
the contact coordinate is
\[
 T_*(b)=\zeta(b)\sqrt{1-bw(b)}+b^2V(b)
       =2+(2\gamma-1/2)b+O(b^2).
\]
No numerical smallness threshold is asserted.
\end{theorem}
\begin{proof}
Set \(a=1-b,\theta=\pi-\delta,v=re^{i\theta}\),
\(\eta=\pi b+a\delta\), \(T=r^a\), and
\[
 t=-v^a=Te^{-i\eta},\qquad
 G_b(t)=e^{-t/b}W_a(t/b),\qquad G_0(t)=\Gamma(2-t)^{-1}.
\]
The normalized sign is
\[
 h_b(T,\eta)=\Im\left[-e^{-i\eta}
                          \{1+bG_b'(t)/G_b(t)\}\right].
\]
Fix a compact positive range of \(C\) and put \(\delta=C\sqrt b\).
We control three radial ranges, retaining uniformity in this moving angle.

\emph{Middle range.} There are constants \(R_0,c_0,M,b_0>0\),
with \(b_0<1/2\), such that for \(t=x-iy\), \(x\ge R_0,y>0\),
\(y^2/x\le1\), and \(bx(\log x)^2\le c_0\),
\begin{equation}\label{uniformGammacomparison}
 \frac{|G_b^{(j)}(t)-G_0^{(j)}(t)|}{|G_0(t)|}
 \le Mb x(\log x)^{j+2}(1+1/y),\qquad j=0,1.
\end{equation}
Here the retained-circle Hankel integrand uses
\(E_b(\ell)=(e^{b\ell}-1)/b\). On a cut ray \(u\ge1\),
\[
 |E_b(\log u\pm i\pi)-(\log u\pm i\pi)|
 \le\tfrac b2(\log u+\pi)^2u^b.
\]
Truncate first at \(U=Dx^2\), with \(D\) fixed and large.
The assumptions make the exponential difference uniformly bounded
on \([1,U]\); its integral is at most
\(Mbx(\log x)^{j+2}e^{\pi y}\Gamma(x-1)\).
The unit-circle contribution is absorbed by the same bound.
On \([U,\infty)\), use the exponential difference identity
\emph{before} estimating, retaining the factor \(b\).
Since \(2x(\log u+\pi)u^b\le u/4\) there, this tail is at most
\(Mbx e^{-U/2}\). Reflection gives
\(G_0(t)=-\Gamma(t-1)\sin(\pi t)/\pi\).
The digamma series bounds the Gamma ratio below by
\(\exp(-My^2/x)\), and
\(e^{\pi y}/|\sin\pi t|\le M(1+1/y)\), proving
\eqref{uniformGammacomparison}.

Take \(R\) fixed and large and
\(R_{\rm out}=K\delta^{-1}\log(1/\delta)\).
On \(R\le r\le R_{\rm out}\), \(x\asymp r,y\asymp r\delta\);
all hypotheses of \eqref{uniformGammacomparison} hold uniformly
for small \(b\). The relative errors tend to zero, and the
digamma bound \(|G_0'/G_0|\le\log x+M+1/y\) yields
\[
 b|G_b'/G_b-G_0'/G_0|=o(\delta),\qquad
 h_b\ge\sin\eta-b(\log x+M+1/y)-o(\delta)>\delta/2.
\]
The last step follows by choosing \(R\) large enough for the
fixed lower bound on \(C\).

\emph{Outer range.} Use the parabolic integrals \(F_b,J_b\).
Lemma \ref{allangledescent} gives
\(\Re\Phi\le-\delta x^2/(4\pi)\) and
\(|z|\ge\delta/\pi\). On \(|x|\le\varepsilon\sqrt r\),
the common convergent Taylor expansion gives
\[
 \Re\Phi\le-cx^2,\quad
 |\Phi+ax^2|\le M|x|^3r^{-1/2},\quad
 |z^{-3}-1|+|E_b(2\log z)|\le M|x|r^{-1/2}.
\]
Its integral error is \(O(r^{-1/2})\). Outside this interval,
the whole-contour bound and amplitude estimates give
\[
 M\delta^{-4}(1+\log(1/\delta))r^{-1/2}e^{-c\delta r}
\]
for both omitted integrals. Choose \(K\) large. Uniformly on
\(r\ge R_{\rm out}\),
\begin{equation}\label{outerGGCcomparison}
 F_b=\sqrt{\pi/a}+O(r^{-1/2}+\delta^2),\qquad
 J_b=O(r^{-1/2}+\delta^2).
\end{equation}
Thus the normalized sign
\(\sin\delta+b\Im(e^{i\theta}J_b/F_b)\) is positive.
The estimates also hold uniformly in the whole smaller sector.

\emph{Compact range.} The retained-circle formula is jointly
holomorphic in \((b,t)\) near \(b=0\) on compact \(t\) sets, and
\[
 G_b(t)=f(t)+\tfrac12bt f''(t)+O(b^2),\qquad f(t)=1/\Gamma(2-t).
\]
Near each of its finitely many simple zeros \(n=2,3,\ldots\),
\(G_b'/G_b=(t-\zeta_n(b))^{-1}+A_n(t,b)\), with bounded analytic
\(A_n\) and real \(\zeta_n(b)=n+O(b)\).
The pole contribution is exactly
\[
 \Im\frac{-e^{-i\eta}}{Te^{-i\eta}-\zeta}
 =-\frac{\zeta\sin\eta}{T^2-2\zeta T\cos\eta+\zeta^2}.
\]
Hence \(h_b\ge\sin\eta\{1-b/(\zeta_n\sin^2\eta)\}-Mb\).
For any fixed \(C>1/\sqrt2\), this is positive at every such
zero, and positivity away from them is immediate.

\emph{Sector zero count.} Write
\[
 P_b(v)=e^{av/b}W_a(-v^a/b),\qquad
 P_0(v)=e^{v(\log v-1)}/\Gamma(2+v).
\]
The three estimates also prove uniformly on the outer ray that
\(P_b/P_0\to1\). On compact sets, real zero displacement is
\(O(b)\) whereas the distance to the ray is bounded below by a
constant times \(\delta\). In the middle range use
\eqref{uniformGammacomparison}, then move from \(-v\) to \(-v^a\):
the logarithmic ratio is bounded by
\(Mbr(\log r)^2+Mb\log r/\delta=o(1)\).
The exponential normalization has the same order. In the outer
range the prefactors cancel and \eqref{outerGGCcomparison} gives
\(P_b/P_0=F_b/F_0\to1\).
The analytic ratio has positive real part on the positive axis
and, for small \(b\), on the outer ray. Its limits at zero and
infinity are respectively \(1\) and \(1/\sqrt a\), uniformly
on the closed sector. The harmonic minimum principle therefore
proves positive real part throughout: no interior zero is missed.
The ray criterion now gives the sharp leading upper bound.

\emph{Unique contact and expansion.} Choose
\(1/\sqrt3<C_0<1/\sqrt2<C_1\). All signs outside the first zero's
disk are strictly positive uniformly on this band. At \(C_0\)
the first pole gives a negative value; at \(C_1\) the whole ray
is positive. Put \(\zeta=\zeta_2(b)\) and \(c=\cos\eta\).
Reality of the analytic remainder implies that
\[
 B(T,c,b)=\frac{\Im[(-c+i\sin\eta)
                    A_2(T(c-i\sin\eta),b)]}{\sin\eta}
\]
extends real-analytically to \((2,1,0)\), with boundary value
\(A_2(T,b)+T\partial_TA_2(T,b)\). Consequently
\[
 h_b/\sin\eta=1-b\zeta/D+bB,\quad
 D=(T-\zeta c)^2+\zeta^2\sin^2\eta.
\]
A nonpositive stationary value has first
\(T-\zeta c=O(\sqrt b)\), then by differentiation
\(T-\zeta c=O(b^2)\). Its second derivative is positive of
order \(b^{-1}\). Set \(\sin^2\eta=bw\) and
\(T=\zeta\sqrt{1-bw}+b^2V\). The two analytic contact equations are
\[
 1-\frac{\zeta}{\zeta^2w+b^3V^2}+bB=0,\qquad
 \frac{2\zeta V}{(\zeta^2w+b^3V^2)^2}+B_T=0.
\]
At zero their Jacobian in \((w,V)\) is triangular with diagonal
\((2,1)\). The implicit-function theorem gives the unique branch;
the preceding global localization excludes any other controlling
minimum. Finally
\[
 \zeta'(0)=2\gamma,\quad A_2(2,0)=-\gamma,\quad
 (A_2)_T(2,0)=-\pi^2/6,
\]
so \(B(2,1,0)=-\gamma-\pi^2/3\) and \(w'(0)=\pi^2/6\).
Expanding \(\delta=(\arcsin\sqrt{bw(b)}-\pi b)/(1-b)\)
proves all displayed coefficients. The integer powers arise
from \(-b/(1-b)\). This proof supplies no numerical threshold
for the smallness assumptions.
\end{proof}

\subsection{Second-order ID asymptotics and eventual unique contact}
The following refinement retains the small parameter in the phase
error of Lemma \ref{uniformrootphase}. It also supplies complete
root enumeration near index one, rather than proximity of selected roots.

\begin{lemma}[Uniform enumerated spectrum]\label{refinedrootphase}
Put \(e=a-1\), \(\eta=\pi e/a\),
\(d_e=\sin\eta/\eta\), and \(A_e=3\eta/(2\pi d_e)\).
For all sufficiently small \(e>0\), the entire scaled spectrum
is simple and can be indexed by \(n=2,3,\ldots\) so that
\[
 R_{n,e}=n/d_e-A_e+\delta_{n,e},\qquad
 |\delta_{n,e}|\le Ce/n,
\]
with a constant independent of \(n,e\).
\end{lemma}
\begin{proof}
In the exact rotated Laplace integral, regard \(k\) as an
independent complex parameter near one and normalize its amplitude as
\[
 A(e,k,r)=\sqrt{\frac{akr}{2\pi}}
       \int_0^\infty t^{-2}e^{-rk f_e(t)}\dd t.
\]
The common analytic Morse coordinate near \(t=1\), with uniformly
bounded amplitude remainder, gives \(A=1+O(r^{-1})\). This holds
on a fixed \(k\) disk and a small complex \(r\) sector, uniformly
in a real compact \(e\) interval starting at zero. Off the common
neighborhood, \(f_e\ge f_0\) and \(\Re(rk)\ge c|r|\) give
a uniform exponentially small tail; its weighted integral is finite
once \(|r|\) is large enough. Use slightly larger disks and sectors
to apply Cauchy's inequalities:
\[
 \partial_k\log A=O(r^{-1}),\qquad
 \partial_r\partial_k\log A=O(r^{-2}).
\]
For real \(r>0,k=1\), both \(A\) and its logarithmic radial
derivative are real, and \(A>0\). Integration from \(1\) to
\(e^{-i\eta}\) therefore retains the factor \(e\):
\[
 \Im\log A(e,e^{-i\eta},r)=O(e/r),\quad
 \Im\partial_r\log A(e,e^{-i\eta},r)=O(e/r^2).
\]
The exact real-root phase is
\(\beta_e(r)=\pi d_e r+3\eta/2+\Im\log A\), and
\(\beta_e'(r)=\pi d_e+O(e/r^2)>0\) for \(r\ge R\).
Choose \(R\) a fixed half integer. Compact convergence of
\(V_e(r^a)\) to \(1/\Gamma(2-r)\) gives exactly one simple
root near every integer \(2\le n<R\) and no other positive
root up to \(R\). Near each integer use the analytic implicit
function theorem, or Rouch\'e's theorem; at zero uniform convergence
and the nonzero limiting value exclude a root. The known reality
of the positive-parameter Wright spectrum is used here.
Since \(\beta_e(R)\to\pi R\), the monotone outer phase continues
this indexing with exactly one simple root at every remaining
integer phase. Solving its phase equation gives the bound above
for large \(n\). The finitely many smaller indices satisfy an
\(O(e)\) bound by analyticity, absorbed by increasing \(C\).
\end{proof}

\begin{theorem}[Second-order endpoint and uniqueness]\label{IDsecondorder}
Define
\[
 J(y)=\int_0^\infty\frac{v^2}{y^2+v^2}
                      \frac{e^{-2v}}{1-e^{-v}}\dd v,\qquad Y=2\pi,
\]
and \(D_*=4\log Y+8-12\pi Y+4J(Y)\). Then
\begin{align*}
 q_*(1+e)&=4e+D_*e^2+o(e^2),\\
 r(1+e)&=\frac12+2e+
       \{2\log(2\pi)-12\pi^2+2J(2\pi)\}e^2+o(e^2).
\end{align*}
The second coefficient in the latter formula equals
\(-114.740012808536192366\ldots\).
For all sufficiently small positive \(e\), the controlling global
contact is unique and its scaled radius lies within \(O(e^{3/2})\)
of \(2\pi\). The theorem gives no numerical smallness threshold.
\end{theorem}
\begin{proof}
Take \(q=4e+De^2\), with \(D\) in a fixed bounded interval.
Write \(p=h-ic\), where \(h=\sin\omega,c=\cos\omega\).
Lemma \ref{refinedrootphase} gives, for \(0<v\le1\),
\[
 \mathcal L_e(v)=
 \frac{e^{A_ev-2v/d_e}}{1-e^{-v/d_e}}
       +O(ev(1+|\log v|))
 =\frac1v-\frac32+O(v+e+e^2/v).
\]
Indeed the error in the \(n\)-th term is at most
\(Cev n^{-1}e^{-c_0nv}\). For \(v\ge1\) the corresponding
error and trace have uniform exponential bounds.
On each fixed positive compact \(y\) interval, the complex sum is
\begin{equation}\label{latticeoscillation}
 S_e(y):=\sum_{n\ge2}e^{-pyR_{n,e}}
 =\frac{e^{pyA_e-2py/d_e}}{1-e^{-py/d_e}}
                  +O(e(1+|\log e|)).
\end{equation}
At any fixed resonance \(y=2\pi m\),
\(cyR_{n,e}-2\pi mn=O(e+e^2n)\). Hence
\[
 0\le\mathcal L_e(hy)-\Re S_e(y)
 \le C\sum e^{-c_0en}(e^2+e^4n^2)=O(e).
\]
In particular \(2\Re S_e(y)=2/(hy)-3+o(1)\) there.
Away from the resonances, \eqref{latticeoscillation} is uniformly bounded.

Let \(P_e(y)=\sum B_{a,\xi}(R_{n,e}y)\). Subtract its leading
integral term before summing. The exact first Rayleigh identity gives
\begin{equation}\label{IDfinitepart}
 P_e(y)=\frac{\sin\xi}{\pi e y^a}-\frac{J(y)}{\pi y}+o(1),
\end{equation}
uniformly on fixed positive compact intervals. To check convergence,
subtract one from the reciprocal denominator: its absolute value is
bounded by \(C(|\cos\xi|z+z^2)\). The resulting second and third
root sums are uniformly summable, by Lemma \ref{refinedrootphase}.
At \(a=1,\xi=\pi/2\), Tonelli's theorem identifies the finite part:
\[
 \sum_{n\ge2}\left[B_{1,\pi/2}(ny)-\frac1{\pi ny}\right]
 =-\frac1{\pi y}\int_0^\infty
       \frac{v^2}{y^2+v^2}\frac{e^{-2v}}{1-e^{-v}}\dd v.
\]
The same integral bounds give \(P_e''(y)=O(e^{-1})\) on those
compact intervals.

Now \(\sin\xi=1+O(e^2)\) and
\(h=2\pi e+\pi(D/2-4)e^2+O(e^3)\).
At a fixed resonance the entire kernel therefore tends to
\begin{equation}\label{IDsecondprofile}
 C_D(y)=3+\frac{D/4-2-\log y-J(y)}{\pi y}.
\end{equation}
In particular \(C_D(Y)=0\) exactly when \(D=D_*\).

We next control \emph{all} \(y\ge3\pi\), so that the first
resonance cannot be mistaken for a local candidate. Since
\(\cos\xi<0\) for small \(e\), the third-moment bound gives
\[
 P_e(y)\ge\frac{\sin\xi}{\pi e y^a}-2y^{-3a},\qquad y\ge3\pi.
\]
Here the scaled third moment tends to \(\zeta(3)-1\), so the
constant two is a uniform valid enlargement. For \(v=hy\le\delta\),
the heat estimate and \(e^{-e\log y}\ge1-e\log y\) imply
\[
 K(c_ay)\ge
 3+\frac{D/4-2-\log y}{\pi y}-2y^{-3a}-O(\delta+e).
\]
Uniformly for \(-230\le D\le-210\), the right side before its
error exceeds \(0.9123\): the worst value is bounded at \(3\pi\),
since \((2-D/4+\log y)/y\) decreases there. Choose \(\delta\)
and then \(e\) small. On \(\delta\le v\le V\), the lower
positive term tends uniformly to \(2/v\), while the heat trace
tends to \(e^{-2v}/(1-e^{-v})<1/v\). On \(v\ge V\), the
uniform exponential trace is dominated by the algebraic positive
term, since \(h^a/e\) has a positive lower bound. Taking \(V\)
large proves positivity on the entire exterior.

The inequality \(0<J(Y)<2(\zeta(3)-1)/Y^2\) gives
\(-230<D_*<-210\). If \(D<D_*\), the value at \(Y\) in
\eqref{IDsecondprofile} is strictly negative. If \(D>D_*\), that
profile is positive on a neighborhood of \(Y\), and the bound
\(K\ge P_e-2\mathcal L_e(hy)\) converges to it uniformly there.
The rest of \([1,3\pi]\) is nonresonant, so its bounded oscillatory
sum is dominated by \(P_e\sim1/(\pi ey)\). The uniform unit-origin
estimate described below covers \(0<y\le1\). The whole exterior
has just been handled. These two strict tests and the ID interval
theorem squeeze \(q_*\) to the stated second-order expansion.

It remains to prove uniqueness, rather than infer it from the
leading profile. For bounded \(D\) near \(D_*\), all possible
nonpositive values lie near \(Y\). Put
\(w=py/d_e+2\pi i=u-iv\) and \(A=e^{pyA_e}\).
Then \(u\asymp e\), \(\Re A=1+O(e^2)\), \(\Im A=O(e)\), and
\[
 \Re S_e(y)=\Re\frac A{u-iv}-\frac32+O(|w|)+o(1),
 \qquad P_e(y)=2/u+O(1).
\]
If \(K\le0\), then \(2/u-2\Re[A/(u-iv)]\le C\).
The left side is
\[
 \frac{2v^2}{u(u^2+v^2)}+
 \frac{2(1-\Re A)u+2\Im A\,v}{u^2+v^2}.
\]
Young's inequality bounds it below by
\(v^2/[u(u^2+v^2)]-Ce\). Consequently
\(v^2\le Cu(u^2+v^2)\), and for small \(e\),
\(v^2\le2Cu^3=O(e^3)\).

Twice differentiating the root-sum comparison produces error
\(O(e^{-1})\): its \(n\)-th error is at most
\(Ce(1+n)e^{-c_0en}\), by \(|\delta_{n,e}|\le Ce/n\).
The pole part of the negative residue has second derivative
\[
 -4\Re\frac{A(p/d_e)^2}{(u-iv)^3}+O(e^{-1}).
\]
Since \(A(p/d_e)^2=-1+O(e)\) and \(v/u=O(\sqrt e)\), it is
\(4u^{-3}(1+O(\sqrt e))+O(e^{-1})>c/e^3\).
Adding \(P_e''=O(e^{-1})\) preserves strict convexity on the
whole possible-zero interval. The global contact theorem supplies
one zero minimum at the boundary, and strict convexity permits
only one. No other resonance remains unexamined.

Finally the directed integral check gives
\(J(2\pi)=0.00974293585871004644\ldots\).
It uses unit integration panels, the removable origin integrand,
and the explicit tail \(e^{-2U}/[2(1-e^{-U})]\), \(U=80\).
The file \path{second_order_id_coefficient_fast_checks.json}
records the nonvacuous enclosure and the exterior constant. These
finite checks supplement the uniform analytic proof above.
\end{proof}

\subsubsection{A unit-origin estimate and finite slices}
For \(1<a\le11/10,\ 0<q\le3/20,\ 0<y\le1\), the strengthened
uniform origin certificate gives
\begin{equation}\label{unitIDorigin}
 K_{a,\rho}(c_ay)>3/2.
\end{equation}
Here is the mass estimate needed in addition to the convergent germ.
If \(N\) is Poisson with mean \(1/e\), then
\(V_e(-1)=\E[\Gamma(2+eN)^{-1}]\ge1/12\):
Markov's inequality gives \(\Pr(eN\le2)\ge1/2\), and
\(\Gamma\le6\) on \([2,4]\).
Thus the scaled Laplace exponent satisfies \(\Psi_a(1)<7/2\),
and \(\int_2^\infty j_a(u)\dd u/u<49/12\).
The exact 128-term germ with its remainder certifies
\(j_a(u)\le3/2\) on \([0,2]\) and
\(\Re j_a(ye^{-i\delta})>4/5\) on the stated parameter range.
There \(\pi/3\le\delta\le\pi/2\).
Split the Cauchy integral at two. Its local part is at most \(3/2\);
its tail is at most \(49y/(12\pi)\), while its pole is at least
\(5\sqrt3/(\pi y)\). Hence
\[
 K(c_ay)>\frac1{10}+\frac{5\sqrt3/y-49y/12}{\pi}>\frac32.
\]
The 1280-leaf independent verifier recomputes both germ covers.

The normalized exact rotated Laplace integral, including its
two infinite tails, now also provides efficient large-root signs.
At \(a=1.001\), 1200 distinct root brackets were independently
rechecked; their twelfth Rayleigh remainder excludes every omitted
physical radius below 807375. No completeness of a numerical scan
is assumed. The following whole-radius ID slices were independently
verified, including \eqref{unitIDorigin} where applicable:
\[
\begin{array}{c|c|c}
 a&\text{strict enclosure for }r(a)&\text{finite kernel leaves}\\\hline
1.001&(0.5018943724625374,\ 0.5018943824425575)&76\\
1.01 &(0.5135954445544554,\ 0.5135955425742575)&38\\
1.05 &(0.5361955880952380,\ 0.5361956785714286)&42
\end{array}
\]
Their global contacts are unique. The common checker is
\path{certify_id_point_contact.py}. A separate finite-spectrum
search, \path{compute_near_one_id_boundary.py}, obtained a
\(q\)-bracket of width below \(10^{-6}\) at \(a=1.001\)
with 73 positive leaves and a negative witness, without selecting
any local contact. Its fixed resource limits are explicit; it
returns an unfinished bracket rather than a false classification
if the supplied spectrum is insufficient.

The analogous global GGC slices, with zero sector winding, are
\[
\begin{array}{c|c|r}
 a&\text{strict enclosure for }g(a)&\text{global leaves}\\\hline
.90&(.00006240435,\ .00006240437)&5122\\
.95&(.00659598240,\ .00659598241)&2161\\
.99&(.0130495099,\ .0130495100)&1431
\end{array}
\]
The \(.90\) and \(.95\) certificates additionally have 2057 and
8 local derivative leaves. A generic \(.97\) run independently
verified a width below \(.001\), without a uniqueness assumption.


\begin{thebibliography}{99}

\bibitem{BariczSingh}
\'A. Baricz and S. Singh,
\emph{Zeros of some special entire functions},
Proc. Amer. Math. Soc. \textbf{146} (2018), no.~5, 2207--2216.
\url{https://doi.org/10.1090/proc/13927}.
Theorem 1, also available in
\url{https://arxiv.org/abs/1702.00626}.

\bibitem{BP}
H. Bercovici and V. Pata, with an appendix by P. Biane,
\emph{Stable laws and domains of attraction in free probability theory},
Ann. of Math. (2) \textbf{149} (1999), no.~3, 1023--1060.
\url{https://doi.org/10.2307/121080}.

\bibitem{BM}
E. Bierstone and P. D. Milman,
\emph{Semianalytic and subanalytic sets},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{67} (1988), 5--42.
\url{https://www.numdam.org/item/PMIHES_1988__67__5_0/}.

\bibitem{Bondesson}
L. Bondesson,
\emph{Generalized Gamma Convolutions and Related Classes of
Distributions and Densities},
Lecture Notes in Statistics 76, Springer, New York, 1992.
\url{https://doi.org/10.1007/978-1-4612-2948-3}.

\bibitem{HK}
T. Hasebe and A. Kuznetsov,
\emph{On free stable distributions},
Electron. Commun. Probab. \textbf{19} (2014), no.~56, 1--12.
\url{https://doi.org/10.1214/ECP.v19-3443}.
Numbered locators refer to the available author version
\url{https://arxiv.org/abs/1404.2981v2}.

\bibitem{HSWjournal}
T. Hasebe, T. Simon and M. Wang,
\emph{Some properties of the free stable distributions},
Ann. Inst. H. Poincar\'e Probab. Statist. \textbf{56} (2020),
no.~1, 296--325.
\url{https://doi.org/10.1214/19-AIHP962}.

\bibitem{HSW}
T. Hasebe, T. Simon and M. Wang,
\emph{Some properties of the free stable distributions},
arXiv:1805.01133v2, 7 May 2018, 44 pp.
\url{https://arxiv.org/abs/1805.01133v2}.
Detailed locators use this version; the publication is \cite{HSWjournal}.

\bibitem{ArbIntegration}
F. Johansson,
\emph{Numerical integration in arbitrary-precision ball arithmetic},
arXiv:1802.07942v1, 2018.
\url{https://arxiv.org/abs/1802.07942v1}.
For the analytic integration interface used in the certificates see
\url{https://flintlib.org/doc/acb_calc.html}.

\bibitem{KNT}
S. Kalmykov, B. Nagy and V. Totik,
\emph{Bernstein- and Markov-type inequalities for rational functions},
preprint, 10 October 2016.
\url{https://www.math.u-szeged.hu/pot/Rational.pdf}.
The polynomial inequalities used here are (1.1)--(1.2) in its
Introduction.

\bibitem{KT}
U. K\"uchler and S. Tappe,
\emph{Bilateral Gamma distributions and processes in financial mathematics},
Stochastic Process. Appl. \textbf{118} (2008), no.~2, 261--283.
\url{https://doi.org/10.1016/j.spa.2007.04.006}.
The cited Section 3, p.~4 is in the available version
\url{https://arxiv.org/abs/1907.09857v1}.

\bibitem{KS}
M. Kwa\'snicki and T. Simon,
\emph{Characterisation of the class of bell-shaped functions},
Math. Z. \textbf{301} (2022), no.~3, 2659--2683.
\url{https://doi.org/10.1007/s00209-022-02997-7}.
All numbered locators in this paper refer to the 23-page preprint
\url{https://arxiv.org/abs/1910.07752v1}, 17 October 2019.

\bibitem{SatoBook}
K.-i. Sato,
\emph{L\'evy Processes and Infinitely Divisible Distributions},
Cambridge Studies in Advanced Mathematics 68,
Cambridge University Press, Cambridge, 1999.

\bibitem{SatoSub}
K.-i. Sato,
\emph{Selfdecomposability and semi-selfdecomposability in subordination
of cone-parameter convolution semigroups},
preprint arXiv:0710.0193v1, 2007.
\url{https://arxiv.org/abs/0710.0193v1}.
Theorem 3.1(i); the standard SD kernel criterion is also recalled
in (2.2)--(2.3).

\bibitem{SSV}
R. L. Schilling, R. Song and Z. Vondra\v{c}ek,
\emph{Bernstein Functions: Theory and Applications}, second edition,
De Gruyter Studies in Mathematics 37, De Gruyter, Berlin, 2012.
\url{https://doi.org/10.1515/9783110269338}.

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
\emph{Gamma function and generalized hypergeometric functions}, Sections 5.6 and 16.2.
\url{https://dlmf.nist.gov/5.6}, \url{https://dlmf.nist.gov/16.2}. Accessed 8 October 2026.

\end{thebibliography}
\end{document}